\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[hmargin=1.04in,top=0.94in,bottom=1in]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{184D63}
\definecolor{pluscol}{HTML}{184D63}
\definecolor{minuscol}{HTML}{B4552D}
\usepackage{tikz}
\usetikzlibrary{calc,arrows.meta,decorations.pathmorphing}
\usepackage{booktabs,array}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,pdftitle={The compact boson limit of the critical six-vertex model on the torus},pdfauthor={Yan Ru Pei},pdfkeywords={six-vertex model, height function, Gaussian free field, compactified free field, transfer matrix, Bethe ansatz, finite-size corrections}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}

\newcommand{\dd}{\mathrm d}
\newcommand{\ii}{\mathrm i}
\newcommand{\ee}{\mathrm e}
\newcommand{\one}{\mathbf 1}
\newcommand{\Tr}{\operatorname{Tr}}

\newcommand{\dist}{\operatorname{dist}}

\newcommand{\sgn}{\operatorname{sgn}}

\newcommand{\rank}{\operatorname{rank}}

\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\PP}{\mathbb P}
\newcommand{\EE}{\mathbb E}
\newcommand{\Ppl}{\mathbb P_{\mathrm{pl}}}
\newcommand{\Epl}{\mathbb E_{\mathrm{pl}}}

\newcommand{\cG}{\mathcal G}
\newcommand{\cK}{\mathcal K}
\newcommand{\cA}{\mathcal A}
\newcommand{\cC}{\mathcal C}
\newcommand{\cD}{\mathcal D}

\newcommand{\cS}{\mathcal S}
\newcommand{\cX}{\mathcal X}
\newcommand{\TT}{\mathbb T}
\newcommand{\ev}{\mathbb E^{\circ}}
\newcommand{\od}{\mathbb E^{\bullet}}
\newcommand{\inp}[1]{\textup{(#1)}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\numberwithin{equation}{section}
\newtheorem{main}{Theorem}
\newtheorem{maincor}[main]{Corollary}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}
\title{\bfseries The compact boson limit of the critical\\six-vertex model on the torus}
\author{Yan Ru Pei\\[2pt]\small Independent researcher, USA}
\date{December 2026\\[2pt]\normalsize\href{https://doi.org/10.5281/zenodo.25565886}{doi:10.5281/zenodo.25565886}}
\begin{document}
\maketitle
\begin{abstract}
We study the six-vertex model with weights \(a=b=1\) and one fixed \(c\in[\sqrt3,2)\), that is \(\Delta=1-c^2/2\in(-1,-\frac12]\), on tori of even width \(N\) and height \(M\) with \(M/N\to\tau\). We prove that the partition function, divided by \(\ee^{fNM}\), converges to the partition function of the compactified free field in which the height is defined modulo two and has stiffness \(\theta=\arccos\Delta\). For even \(M\) the two periods of the height converge to a discrete Gaussian law. Given the periods, the height converges to a free field with covariance \((2/\theta)(-\Delta)^{-1}\) and an independent uniform additive constant modulo two. In each arrow sector the low eigenvalues of the row transfer matrix, with their signs and their translation characters, converge to the levels of the same theory. As an application we obtain the lowest energies in the sectors of fixed magnetization and the Gaussian fluctuations of the magnetization of the XXZ chain with anisotropy in \([\frac12,1)\). The same constant appears in both, as Haldane's theory of one-dimensional quantum fluids predicts. The proof combines circuit estimates for level lines, the Gaussian limit of the height in the plane, Bethe roots at a fixed magnetization, and reflection positivity. Several of the inputs come from recent preprints that have not been refereed. The limit of the partition function was predicted by di Francesco, Saleur and Zuber. The variance \(2/\theta\) of the plane limit is known. We do not use it as an input, and the comparison of the two directions of the torus gives a second derivation of it.
\end{abstract}

\section{Introduction}\label{sec:intro}

\subsection{The model and the results}\label{ssec:results}

Let \(N,M\ge4\) be integers with \(N\) even, and let \(\TT_{N,M}=(\Z/N\Z)\times(\Z/M\Z)\) be the square grid on the torus, with \(N\) vertices in each row. An arrow configuration orients every edge so that each vertex has two incoming and two outgoing edges. We take the weights \(a=b=1\). So a vertex has weight \(c\) if its two horizontal arrows both point towards it or both point away from it, and weight \(1\) otherwise. The partition function \(Z_{N,M}\) is the sum over arrow configurations of the product of the vertex weights. Throughout,
\begin{equation}\label{eq:angles}
 \sqrt3\le c<2\ \text{is fixed},\qquad \Delta=1-\frac{c^2}2\in(-1,-\tfrac12],\qquad \theta=\arccos\Delta\in[\tfrac{2\pi}3,\pi),\qquad \zeta=\pi-\theta .
\end{equation}
All constants and all rates of convergence may depend on \(c\). We claim nothing at \(c=2\), and nothing uniform in \(c\).

The free energy per vertex is
\begin{equation}\label{eq:f}
 f=\int_{\R}\frac{1}{2\zeta\cosh(\pi x/\zeta)}\,\log\left|\frac{\sinh(x+\ii\zeta)}{\sinh x}\right|\dd x .
\end{equation}
Let \(\eta(\ii\tau)=\ee^{-\pi\tau/12}\prod_{n\ge1}(1-\ee^{-2\pi n\tau})\) be Dedekind's function.

\begin{main}[Partition function]\label{thm:Z}
Let \(N\) be even, let \(N,M\to\infty\) with \(M/N\to\tau\in(0,\infty)\), and let \(\varepsilon=(-1)^M\) be constant along the sequence. Then
\begin{equation}\label{eq:mainZ}
 \ee^{-fNM}Z_{N,M}\longrightarrow\frac1{\eta(\ii\tau)^2}\ \sum_{j\in\Z}\varepsilon^{\,j}\ee^{-\pi^2\tau j^2/\theta}\ \sum_{k\in\Z}\ee^{-\theta\tau k^2}.
\end{equation}
\end{main}

For even \(M\) this limit was predicted by di Francesco, Saleur and Zuber \cite[(2.19)--(2.21)]{DFSZ}. They consider the same weights and tori with even sides, and they obtain the partition function of a free field with values in a circle from the Coulomb gas. Their coupling constant is \(g=\frac8\pi\arcsin\frac c2=\frac{4\theta}\pi\), and their formula is \eqref{eq:mainZ} with \(\varepsilon=1\). Theorem~\ref{thm:Z} is a proof of this prediction for \(c\in[\sqrt3,2)\), and it adds the sign for odd \(M\).

Next we describe the height. The face to the left of an arrow is one unit higher than the face to its right. By the ice rule this defines a height \(h\) on the faces of the covering grid \(\Z^2\), up to an additive constant. We fix one face \(o\) and require \(h(o)\) to be even, so the constant is fixed up to \(2\Z\). Let \(M\) also be even. The height has two periods, one for each direction, and we write them as
\begin{equation}\label{eq:periods}
 h(\cdot+(N,0))-h=2k,\qquad h(\cdot+(0,M))-h=2m,\qquad k=\tfrac N2-\#\text{up},\quad m=\#\text{right}-\tfrac M2 .
\end{equation}
Here \(\#\text{up}\) is the number of up arrows cut by a horizontal line and \(\#\text{right}\) is the number of right arrows cut by a vertical line. Let \(\TT_\tau=\R^2/(\Z\times\tau\Z)\). We extend \(h\) to \(\R^2\) as a function that is constant on faces, and we rescale \(\TT_{N,M}\) to \(\TT_\tau\) by the linear map \((x_1,x_2)\mapsto(x_1/N,\tau x_2/M)\). In these coordinates let
\begin{equation}\label{eq:VX}
 V(x)=h(x)-2kx_1-2mx_2/\tau,\qquad \langle V\rangle=\frac1\tau\int_{\TT_\tau}V(x)\,\dd x,\qquad X=V-\langle V\rangle .
\end{equation}
The function \(V\) is periodic. The field \(X\) does not depend on the additive constant of \(h\), and \(\langle V\rangle\) is well defined modulo two. For \(s>0\) let \(H^{-s}(\TT_\tau)\) be the usual Sobolev space. The free field \(\Phi\) on \(\TT_\tau\) with constant \(2/\theta\) is the centred Gaussian field with
\begin{equation}\label{eq:GFF}
 \langle\Phi,1\rangle=0,\qquad \EE\bigl[\langle\Phi,g\rangle^2\bigr]=\frac2\theta\int_{\TT_\tau}g\,(-\Delta)^{-1}g\quad\text{for smooth }g\text{ with }\int g=0 .
\end{equation}

\begin{main}[Height field]\label{thm:field}
Let \(N,M\) be even, \(N,M\to\infty\) and \(M/N\to\tau\in(0,\infty)\). Then
\begin{equation*}
 \bigl((k,m),\ X,\ \langle V\rangle\bmod2\bigr)
\end{equation*}
converges in law in \(\Z^2\times H^{-s}(\TT_\tau)\times\R/2\Z\), for every \(s>0\), to three independent variables. The first has the law
\begin{equation}\label{eq:windinglaw}
 P(k,m)=\frac{\exp[-\theta(\tau k^2+m^2/\tau)]}{\sum_{a,b\in\Z}\exp[-\theta(\tau a^2+b^2/\tau)]},
\end{equation}
and the convergence to it is in total variation. The second is the free field with constant \(2/\theta\). The third is uniform on \(\R/2\Z\).
\end{main}

Let \(T_k\) be the row-to-row transfer matrix on rows of \(N\) vertical arrows with \(N/2-k\) up arrows. Its entry is the sum, over the horizontal arrows of one row, of the product of the \(N\) weights. It is symmetric with nonnegative entries. Let \(\Lambda_k=\Lambda_k(N)\) be its largest eigenvalue. Let \(R_N\) be the translation of a row by one site, \((R_N\psi)(\xi)=\psi(\xi(\cdot+1))\). It commutes with \(T_k\).

\begin{main}[Low spectrum]\label{thm:spec}
Fix \(k\in\Z\) and let \(N\to\infty\) through even numbers. Then \(N\log(\Lambda_0/\Lambda_k)\to\theta k^2\). To each eigenvalue \(\lambda\ne0\) of \(T_k\), counted with multiplicity, assign the energy \(-N\log(|\lambda|/\Lambda_k)\). These energies converge with multiplicity, in every bounded interval, to the list
\begin{equation}\label{eq:list}
 E_{j,\mathbf n}=\frac{\pi^2j^2}\theta+2\pi\sum_{r\ge1}r\,(n_r^++n_r^-),\qquad j\in\Z,\quad n_r^\pm\in\Z_{\ge0}\ \text{with finitely many nonzero}.
\end{equation}
Moreover, let \(E\) be a value of this list and let \(I\) be a compact interval with \(E\) in its interior that contains no other value of the list. For large \(N\) the pairs
\begin{equation}\label{eq:chars}
 \bigl(\sgn\lambda,\ \text{eigenvalue of }R_N\bigr)=\Bigl((-1)^j,\ (-1)^j\ee^{2\pi\ii(jk+\ell)/N}\Bigr),\qquad \ell=\sum_{r\ge1}r\,(n_r^+-n_r^-),
\end{equation}
over the labels \((j,\mathbf n)\) with \(E_{j,\mathbf n}=E\), are exactly the joint eigenvalues of \(\sgn T_k\) and \(R_N\) on the span of the eigenvectors with energy in \(I\), with multiplicity.
\end{main}

These are the partition function, the winding law, the correlations and the spectrum of the free field with values in \(\R/2\Z\) and action \(\frac\theta4\int|\nabla\varphi|^2\). Indeed the affine function with periods \(2k\) and \(2m\) has action \(\theta(\tau k^2+m^2/\tau)\). In conformal field theory it is called the compact boson.

The three theorems use a Gaussian limit in the plane, stated as input \inp P in Section~\ref{ssec:inputs}. That input is used with an unknown constant.

\begin{maincor}[The variance]\label{cor:variance}
Suppose the increments of the height in the plane converge to those of a free field with covariance \(-\frac{\sigma^2}{2\pi}\log|x-y|\), as in input \inp P, with some constant \(\sigma^2\in(0,\infty)\). Then \(\sigma^2=2/\arccos\Delta\).
\end{maincor}

The statement itself is known. The value was predicted in the Coulomb gas literature, see \cite[(2.19)]{DFSZ}. For all \(1\le c\le2\), \cite[Theorems~4.3 and~4.4, p.~16]{DKLM} show that a scaling limit of the height that is a multiple of the free field must have this variance, and \cite[Theorem~1.1]{OAI225} quotes the value from there. The proof in \cite{DKLM} uses the second derivative of the free energy with respect to the slope. Ours is independent of it and compares the two directions of a torus. So in this paper the value of the variance is a conclusion and not an input. For \(c=\sqrt3\) the value \(3/\pi\) can also be derived from the one-arm and two-arm exponents of critical percolation \cite{PeiE}.

In Section~\ref{sec:xxz} we apply these results to the XXZ chain. Theorem~\ref{thm:xxz} gives the lowest energy of finite rings at fixed magnetization up to \(o(1/N)\) and the Gaussian limit of the sums of \(S^z\) in the infinite chain, for anisotropies \(\frac12\le\Delta'<1\). Both contain the same constant \(K=\pi/(2\theta)\). The second statement is a consequence of the plane limit in \cite{DKLM,OAI225}.

\subsection{Background}\label{ssec:background}

Lieb \cite{Lieb} computed the free energy of square ice with the Bethe ansatz, and Baxter's book \cite{Baxter} treats the general model. Finite-size corrections of the largest eigenvalues were derived in the physics literature by de Vega and Woynarovich \cite{dVW}, Woynarovich and Eckle \cite{WE}, Alcaraz, Barber and Batchelor \cite{ABB} and Destri and de Vega \cite{DdV,DdV95}. The reading of the leading term as a central charge is due to Bl\"ote, Cardy and Nightingale \cite{BCN} and Affleck \cite{Aff}. Kozlowski \cite{Koz} proved existence, uniqueness and condensation of the Bethe roots of the XXZ chain, for the ground state and for particle-hole states in every sector. For Fermi densities strictly between \(0\) and \(\frac12\), that is in a nonzero magnetic field, he also proved the \(1/N\) corrections to the energies of these states \cite[Theorem~4.4]{Koz}. Faulmann, G\"ohmann and Kozlowski \cite{FGK} proved that a class of eigenvalues of the quantum transfer matrix of the chain, again in a nonzero field, has the spectrum of the free boson at low temperature. The balanced sector at zero field, which we need here, is not covered by these results. The Bethe roots of the six-vertex transfer matrix and its free energy were studied rigorously in \cite{DKKMT}. The identification of the long-distance theory of the XXZ chain with a free field in one dimension goes back to Luther and Peschel \cite{LP}.

Dub\'edat \cite[Section~5, p.~22]{Dub} stated the convergence of the six-vertex height on a torus to a compactified free field as the main conjecture on the fluctuations of the model, for \(a=b=1\) and \(0<c<2\). In our normalization his conjectured action is \(\frac14\cdot2\arcsin(c/2)\int|\nabla\varphi|^2\) for a field in \(\R/2\Z\). This is the action above, because \(2\arcsin(c/2)=\theta\). 

At the free-fermion point \(\Delta=0\) the model is a dimer model, and for dimers such limits are known. Boutillier and de Tili\`ere \cite{BdT} proved that the winding numbers on honeycomb tori converge to a discrete Gaussian law. Kenyon, Sun and Wilson \cite[Theorems~2 and~3]{KSW} proved this, together with the limit of the partition function, for bipartite periodic graphs. Dub\'edat \cite[Theorem~7, p.~38]{Dim} proved that the current on the torus converges to the current of the compactified free field for a class of isoradial graphs, and Dub\'edat and Gheissari \cite{DG} obtained the law of the periods for general Temperleyan graphs. Basok \cite{Bas} treats surfaces of higher genus. For interacting models we know of one rigorous result on finite-size corrections of this kind: Giuliani and Mastropietro \cite{GM} proved that the central charge of weakly perturbed Ising models is \(\frac12\).

In the plane, delocalization with circuit estimates was proved for \(1\le c\le2\) in \cite{DKMO}. The Gaussian limit in the plane is due to Duminil-Copin, Kozlowski, Lammers and Manolescu \cite{DKLM} for \(-1\le\Delta\le-\frac12\). The manuscript \cite{OAI225} treats all \(0<c\le2\) in a different way. Averous, Duminil-Copin, He, Lammers and Manolescu \cite{ADHLM} deduce convergence in domains with boundary values from the plane limit. They remark that an extension to the torus appears within reach, and that it requires an estimate of the leading eigenvalues of the first blocks of the transfer matrix \cite[Section~1.5.1, pp.~8--9]{ADHLM}. In the present paper this estimate is Proposition~\ref{prop:perron}. Our proof relies on the works named in this paragraph. What the plane limit does not see is the weight of the different periods. The periods are global, and a local limit theorem says nothing about \(Z_{N,M}\) or about the spectrum of the transfer matrix. The work below consists in the control of these global quantities.

\paragraph{Status of the inputs.} We use three recent preprints that have not been refereed. They are \cite{DKLM} (arXiv:2603.06268), \cite{ADHLM} (arXiv:2610.07454) and the OpenAI manuscript \cite{OAI225}. We also use the author's earlier preprint \cite{Pei}, which has not been refereed either. It shows that the plane laws in the three preprints are the same. The statements that we use are listed in Section~\ref{ssec:inputs}. We checked the proofs of these statements with AI assistance. No human referee has checked them, or this paper. Where a printed proof needs an additional argument, we give that argument in full in Appendices~\ref{app:dklm}--\ref{app:oai}. The theorems above are stated without conditions on this basis. The same holds for Theorem~\ref{thm:xxz}. Its part (a) rests on Section~\ref{sec:bethe} and uses none of these preprints.

\subsection{Outline of the proof}\label{ssec:outline}

Let \(Z_{km}(N,M)\) be the part of \(Z_{N,M}\) with periods \(2(k,m)\). Then \(\Tr T_k^M=\sum_mZ_{km}(N,M)\). Everything reduces to one statement.

\begin{main}[Sectors]\label{thm:sew}
Let \(N,M\) be even, \(N,M\to\infty\) and \(M/N\to\tau\in(0,\infty)\). Then
\begin{equation}\label{eq:sewlimit}
 \ee^{-fNM}Z_{km}(N,M)\longrightarrow\frac{\sqrt{\theta/(\pi\tau)}}{\eta(\ii\tau)^2}\ \ee^{-\theta(\tau k^2+m^2/\tau)}\qquad\text{in }\ell^1(\Z^2).
\end{equation}
\end{main}

The proof has four parts.

\emph{Level lines} (Section~\ref{sec:levels}). At each scale there is a positive probability that a level line of the height surrounds a given square. So two long paths in a square rarely have very different heights. This gives exponential tails for the periods, uniformly in the size. It also gives a trace bound (Section~\ref{sec:trace}). With \(T=\bigoplus_kT_k\) there are constants \(C,b,T_0\), which depend only on \(c\), such that
\begin{equation}\label{eq:introtrace}
 1\le\Lambda_0^{-M}\Tr T^M\le1+C\ee^{-bM/N}\qquad\text{for }N\text{ large and even }M\ge T_0N .
\end{equation}
So a long torus has one vacuum, and it is balanced. No asymptotic formula is used for this.

\emph{The field in one sector} (Sections~\ref{sec:local} and \ref{sec:gff}). Fix periods \(w=2(k,m)\) that have a positive limiting probability along a subsequence. We compare the height on the torus, given these periods, with the height in the plane. The comparison is local, up to a constant factor in probabilities. This is enough to transport statements of the form ``a certain random variable is small''. In this way we show that the field in the sector is Gaussian with the constant \(\sigma^2=2/\theta'\) of the plane. We do not know at this point that \(\theta'=\theta\).

\emph{The largest eigenvalues} (Section~\ref{sec:bethe}). For each fixed \(k\) the Bethe equations give
\begin{equation}\label{eq:introbethe}
 \log\Lambda_k=Nf+\frac{\pi/6-\theta k^2}N+o(1/N) .
\end{equation}
Here the constant is \(\theta\).

\emph{Sewing} (Section~\ref{sec:sewing}). Divide the limit of \(\ee^{-fNM}Z_{km}\) on an \(x\times y\) torus by the expected answer, with \(\theta\) multiplying \(k^2\) and \(\theta'\) multiplying \(m^2\). Call the quotient \(C_{km}(x,y)\). Cutting the torus along horizontal lines gives Gram matrices. They show that \(m\mapsto C_{km}\) is the sequence of Fourier coefficients of a positive measure on the circle. This measure decreases when the torus gets longer, and it is at least \(\delta_0\) because every trace is at least its largest term. A rotation by a right angle exchanges \(k\) and \(m\), and exchanges the roles of \(\theta\) and \(\theta'\). If \(\theta'\ne\theta\), the two descriptions of one torus contradict each other when the torus is very wide. So \(\theta'=\theta\). Then \eqref{eq:introtrace} forces \(C_{00}\to1\) for long tori, and monotonicity in both sides gives \(C_{km}=1\) for all tori.

Theorem~\ref{thm:Z} for even \(M\) and the winding law of Theorem~\ref{thm:field} follow from Theorem~\ref{thm:sew} by summation. Section~\ref{sec:spectrum} proves the uniform law of the additive constant, Theorem~\ref{thm:spec}, and Theorem~\ref{thm:Z} for odd \(M\). The appendices contain the proofs of facts about the inputs that are not in print.

\section{Conventions and inputs}\label{sec:inputs}

\subsection{Heights, marks and spins}\label{ssec:marks}

We identify a face of the square grid with its centre. Two faces are \emph{adjacent} if they share an edge. A set of faces is \emph{connected} if any two of its members are joined by a path of adjacent faces in the set. It is \emph{8-connected} if the path may also step between faces that share only a corner. Distances and diameters are in the sup norm, in lattice units. We write \(Q_r(x)=x+[-r,r]^2\).

A face is even or odd according to the parity of its height. The even faces form the vertices of a graph \(\ev\), whose edges join the two even faces that meet at a vertex of the grid. The odd faces form the graph \(\od\) in the same way. Each vertex \(v\) of the grid is the midpoint of one edge \(e\) of \(\ev\) and of one edge \(e^*\) of \(\od\). These two edges cross at \(v\). We regard edges as closed straight segments in the plane or on the torus.

Let \(x,y\) be the ends of \(e\) and \(u,u'\) the ends of \(e^*\). Heights of adjacent faces differ by one. So the heights of \(x,y\) are equal or differ by two, the same holds for \(u,u'\), and at least one of the two pairs is equal. The weight of the vertex is \(c\) if both pairs are equal and \(1\) if only one is. In formulas it is
\begin{equation}\label{eq:absweight}
 c\cdot c^{-|h(x)-h(y)|/2}\cdot c^{-|h(u)-h(u')|/2} .
\end{equation}

\emph{Marks.} Given the heights, we declare each edge \(e\) of \(\ev\) open or closed. It is closed if \(h(x)\ne h(y)\). It is open if \(h(x)=h(y)\) and \(h(u)\ne h(u')\). If both pairs are equal, it is open with probability \(1/c\), independently for different edges. The joint weight of heights and marks at one vertex is then
\begin{equation}\label{eq:markweights}
\begin{aligned}
 &1&&\text{if \(e\) is open and }h(x)=h(y),\text{ for either relation between }h(u),h(u');\\
 &1&&\text{if \(e\) is closed, }h(x)\ne h(y)\text{ and }h(u)=h(u');\\
 &c-1&&\text{if \(e\) is closed, }h(x)=h(y)\text{ and }h(u)=h(u');
\end{aligned}
\end{equation}
and \(0\) in all other cases. The first line is the reason for introducing the marks. An open edge has weight one whatever happens on its two sides, so a circuit of open edges cuts the model into two independent parts. We write \(\omega\) for the set of open edges. A connected component of \(\omega\) is called a \emph{level line} because the height of the even faces on it is constant.

\begin{lemma}[Intermediate values]\label{lem:ivt}
Let \(h\) be a height with marks on the plane, or on the universal cover of a torus. Let \(\kappa\) be an even integer, and let two faces have heights \(<\kappa\) and \(>\kappa\). Then every continuous path between them meets an open edge of height \(\kappa\).
\end{lemma}

\begin{proof}
A closed edge \(e\) forces \(h(u)=h(u')\). So the odd faces in one component of the complement of \(\omega\) have the same height, and we give this height to the component. Suppose that the path meets no open edge of height \(\kappa\). When it passes through a point of an open edge of height \(j\ne\kappa\), the components that touch this point have heights in \(\{j-1,j+1\}\). As \(j\) and \(\kappa\) are even, these heights lie on the same side of \(\kappa\) as \(j\). So the side of \(\kappa\) does not change along the path. It is also the side of the first and of the last face. For an odd face this is clear. An even face of height \(j\ne\kappa\) either has open edges, or lies in a component that contains its odd neighbours, whose heights are \(j\pm1\).
\end{proof}

\emph{Spins.} Let \(W=(2k,2m)\) be the pair of periods. If \(W\in(4\Z)^2\), then \(h\) modulo \(4\) is a function on the torus. We encode it by spins
\begin{equation}\label{eq:spins}
 \sigma(x)=(-1)^{h(x)/2}\quad(x\text{ even}),\qquad s(u)=(-1)^{(h(u)-1)/2}\quad(u\text{ odd}).
\end{equation}
Then \(h(u)-h(x)=\sigma(x)s(u)\) for adjacent \(x\) and \(u\). An arrow configuration determines \(\sigma\) and \(s\) up to a common sign, because \(h(o)\) is determined modulo \(2\). We choose this sign by a fair coin. An open edge has equal spins at its ends. We write \(\omega^+\) and \(\omega^-\) for the open edges with end spins \(+\) and \(-\). No face touches both an edge of \(\omega^+\) and an edge of \(\omega^-\). By \eqref{eq:markweights}, given \((\sigma,\omega)\) the odd spins only have to be equal across every closed edge. We also note:
\begin{equation}\label{eq:positive}
\parbox{0.86\textwidth}{\emph{Every pair \((\sigma,\omega)\) in which each open edge has equal end spins has positive weight.}}
\end{equation}
Indeed \(s\equiv+1\) is compatible with it. The heights are then in \(\{0,1,2\}\), so the periods vanish. All weights in \eqref{eq:markweights} are positive because \(c>1\).

\emph{Laws.} \(\PP=\PP_{N,M}\) is the law of arrows and marks on \(\TT_{N,M}\), with probability proportional to the weight, for \(N,M\) even. We put
\begin{equation*}
 \PP_4=\PP(\,\cdot\mid W\in(4\Z)^2),\qquad \PP_8=\PP(\,\cdot\mid W\in(8\Z)^2),\qquad \PP_w=\PP(\,\cdot\mid W=w).
\end{equation*}
Under \(\PP_4\) and \(\PP_8\) the spins are defined with the fair common sign.

An \emph{even domain} \(D\) is given by a finite self-avoiding circuit \(\partial D\) in \(\ev\). It consists of all faces, and all edges of \(\ev\) and \(\od\), in the closed region bounded by \(\partial D\) (edges of \(\od\) that cross \(\partial D\) do not count). For a sign \(\pm\) let \(\mu_D^\pm\) be the law of \((\sigma,\omega,s)\) on \(D\) with weights \eqref{eq:markweights}, conditioned on \(\partial D\subset\omega^\pm\). This is the law of \cite[Definition~14.5]{DKLM}. The \emph{plane law} \(\Ppl\) is the law of \((\sigma,\omega,s)\) on \(\Z^2\) constructed in \cite[Theorem~17.1, p.~71]{DKLM}, see \inp{R4} below. It is invariant under the flip \((\sigma,s)\mapsto(-\sigma,-s)\) and defines a height up to an additive constant.

\subsection{The inputs}\label{ssec:inputs}

We list what we use from \cite{DKLM,ADHLM,OAI225,Pei}. All constants depend on \(c\). The appendices contain the additional arguments: Appendix~\ref{app:dklm} for \inp R, Appendix~\ref{app:q} for \inp Q, Appendix~\ref{app:h} for \inp H, and Appendix~\ref{app:oai} for \inp P and for the identity of the plane laws.

\paragraph{\inp R Level lines.} A \emph{lattice event} prescribes the spins on a finite set \(B\) of even faces and the states of finitely many edges of \(\ev\), all of whose ends belong to \(B\). The condition on the ends is important. A function is \emph{increasing} if it is increasing in \((\sigma,\omega^+,-\omega^-)\). Let \(\mu\) be one of the laws \(\mu_D^\pm\), \(\PP_8\), \(\Ppl\).
\begin{description}
\item[\inp{R1}] \emph{Markov property.} Let \(\partial D\) be a contractible self-avoiding circuit in \(\ev\). Under \(\mu(\,\cdot\mid\partial D\subset\omega^\pm)\), the marked spins in \(D\) have the law \(\mu_D^\pm\) and are independent of the spins and marks outside \(D\). Moreover, let \(D\) be an even domain inside another even domain \(B\). Let \(\partial D\) be split into two arcs \(\partial^+D,\partial^-D\) that are joined by two further edges. Under \(\mu_B^\pm(\,\cdot\mid\partial^+D\subset\omega^+,\partial^-D\subset\omega^-)\) the pairs \((\sigma,\omega)\) inside and outside \(D\) are independent. (\cite[Lemmas 14.12, 14.13, pp.~60--61, and Lemma 18.4, p.~73]{DKLM}.)
\item[\inp{R2}] \emph{Positive association.} Let \(E\) be a lattice event with \(\mu(E)>0\). Two increasing functions of finitely many spins and edges have nonnegative covariance under \(\mu(\,\cdot\mid E)\). As a consequence \(\mu_D^-\le\mu_B^-\le\mu_B^+\le\mu_D^+\) on increasing functions if \(D\subset B\). (\cite[Proposition 15.4, p.~62, Corollary 15.6, p.~65, Lemma 18.5, p.~73]{DKLM}.)
\item[\inp{R3}] \emph{Circuits.} There is \(p=p(c)\in(0,1)\) with the following property. Let \(r\ge4\) and let \(Q_{2r}(x)\) be surrounded by \(\partial D\) in the case \(\mu=\mu^\pm_D\), or let \(4r<\min(N,M)\) in the case \(\mu=\PP_8\). Let \(E\) be an event of positive probability that is determined by the even spins outside \(Q_{2r}(x)\) and by the edges of \(\ev\) that do not meet \(Q_{2r}(x)\). Then
\begin{equation}\label{eq:circuits}
 \mu\bigl(\omega^+\text{ contains a circuit in }Q_{2r}(x)\setminus Q_r(x)\text{ around }Q_r(x)\ \big|\ E\bigr)\ge p,
\end{equation}
and the same holds for \(\omega^-\). (\cite[Theorem 16.4, p.~68, Corollary 16.6, p.~70, Lemma 18.6, p.~74]{DKLM}.)
\item[\inp{R4}] \emph{Plane limit.} \(\mu_D^+\) and \(\mu_D^-\) converge to \(\Ppl\) on local events as \(D\uparrow\Z^2\). (\cite[Theorem 17.1, p.~71]{DKLM}.)
\end{description}
The constant \(p\) depends only on \(c\). In particular it does not depend on the aspect ratio \(M/N\), and this is essential in Section~\ref{sec:trace}.

\paragraph{\inp P The Gaussian limit in the plane.} For \(\delta>0\) let \(h_\delta(x)=h(x/\delta)\). There is a constant \(\sigma^2\in(0,\infty)\) such that, with \(K(x,y)=-\frac{\sigma^2}{2\pi}\log|x-y|\), the following holds under \(\Ppl\) as \(\delta\to0\).
\begin{description}
\item[\inp{P1}] For smooth compactly supported \(g_1,\dots,g_n\) with \(\int g_i=0\), the vector \((\int h_\delta g_i)_i\) converges in law and in all moments to the centred Gaussian vector with covariance \(\iint K(x,y)g_i(x)g_j(y)\,\dd x\dd y\). The convergence of moments is uniform if the \(g_i\) vary in a compact family of smooth functions with a common compact support. (\cite[Proposition 7.3, p.~71]{OAI225}.)
\item[\inp{P2}] For every \(n\) the moments \(\Epl\prod_{i\le n}(h_\delta(u_i')-h_\delta(u_i))\) converge to the corresponding Gaussian moments, uniformly on compact sets of tuples for which \(\{u_i,u_i'\}\cap\{u_j,u_j'\}=\emptyset\) whenever \(i\ne j\). (\cite[Proposition 7.5, p.~75]{OAI225}.)
\end{description}
We write the constant as \(\sigma^2=2/\theta'\) with \(\theta'\in(0,\infty)\). We do not use its value.

\paragraph{\inp Q Approximate independence in the plane.} A \emph{closed tube} of quality \(\vartheta\in(0,1)\) at scale \(r\) is a union of at most \(\vartheta^{-2}\) boxes \(Q_{\vartheta r}(x_i)\) with distinct centres \(x_i\in2\vartheta r\Z^2\), cyclically ordered, with consecutive centres at Euclidean distance \(2\vartheta r\). The segments between consecutive centres form a simple closed polygon. The tube separates two sets if it does not meet them, and one of them lies inside the polygon and the other one outside. For a connected set \(R\) of faces, the data \(h\bmod4\) on \(R\) determine the differences of \(h\) on \(R\). We call the maximal difference the oscillation of the data.

\emph{For all \(\vartheta\in(0,1)\) and \(B<\infty\) there are \(r_0,C<\infty\) such that for all \(r\ge r_0\) the following holds. Let \(R_1,R_2\subset Q_{r/\vartheta}(0)\) be connected sets of faces of diameter at least \(\vartheta r\), separated by a closed tube of quality \(\vartheta\) at scale \(r\). Let \(\xi_i\) be data for \(h\bmod4\) on \(R_i\) with positive probability under \(\Ppl\) and oscillation at most \(B\). Then}
\begin{equation}\label{eq:Q}
 \Ppl(h=\xi_1\text{ on }R_1,\ h=\xi_2\text{ on }R_2)\le C\ \Ppl(h=\xi_1\text{ on }R_1)\ \Ppl(h=\xi_2\text{ on }R_2)\pmod4 .
\end{equation}
(\cite[Lemma 4.4, p.~22]{ADHLM} with two sets. The lemma also gives a lower bound, which we do not use.) One pair \((r_0,C)\) serves all sets and all data with the given \(\vartheta\) and \(B\).

\paragraph{\inp H Approximate harmonicity in the plane.} For a face \(x\) and \(R\ge1\) let
\begin{equation}\label{eq:defect}
 D_Rh(x)=h(x)-\frac1{2\pi}\int_0^{2\pi}h\bigl(x+R(\cos\varphi,\sin\varphi)\bigr)\dd\varphi .
\end{equation}
Let \(Q\) be the set of faces in \(Q_{4R}(x)\), or in a box obtained from it by moving each side inwards by at most a fixed number of lattice steps. Let \(\cG\) be generated by the differences of \(h\) outside \(Q\). Then for every \(q<\infty\)
\begin{equation}\label{eq:H}
 \Epl\bigl|\Epl[D_Rh(x)\mid\cG]\bigr|^q\longrightarrow0\qquad(R\to\infty).
\end{equation}
(\cite[Theorem 2.5 and (29), p.~13]{ADHLM}.) In the notation of \cite{ADHLM} the mesh is \(\delta\) and the radius is fixed, so \(R\) is the radius divided by \(\delta\). The proof in \cite{ADHLM} assumes the plane limit \inp P. The value of \(\sigma^2\) is a prefactor there and plays no role, see Appendix~\ref{app:h}.

\paragraph{One plane law.} The plane laws in \cite{DKLM}, \cite{ADHLM} and \cite{OAI225} are the same. This is \cite[Proposition~7.3]{Pei}. We come back to it in Appendix~\ref{app:oai}.

The inputs \inp Q and \inp H concern the plane only. We never apply them on the torus.

\subsection{Notation}\label{ssec:notation}

Table~\ref{tab:notation} lists the symbols that are used in several sections. The appendices introduce their own notation.

\begin{table}[ht]
\centering
\small
\renewcommand{\arraystretch}{1.13}
\begin{tabular}{@{}p{0.2\textwidth}p{0.74\textwidth}@{}}
\toprule
Symbol & Meaning\\
\midrule
\(N,M;\ \tau\) & width (even) and height of the torus; limiting aspect ratio \(M/N\)\\
\(\theta;\ \zeta;\ \theta'\) & \(\arccos\Delta\); \(\pi-\theta\); the unknown constant of the plane, \(\sigma^2=2/\theta'\)\\
\(k,m;\ W\) & half periods \eqref{eq:periods}; \(W=(2k,2m)\)\\
\(Z_{km}(N,M)\) & part of the partition function with periods \(2(k,m)\)\\
\(T_k,\ \Lambda_k,\ v_k;\ T\) & block of the transfer matrix, its largest eigenvalue, its positive unit eigenvector; \(T=\bigoplus_kT_k\)\\
\(\PP,\PP_4,\PP_8,\PP_w,\Ppl\) & laws of Section~\ref{ssec:marks}\\
\(\omega,\omega^\pm,\sigma,s\) & open edges, open edges with spin \(\pm\), even spins, odd spins\\
\(p\) & the circuit constant in \eqref{eq:circuits}\\
\(D_Rh(x)\) & height minus its average on a circle of radius \(R\), \eqref{eq:defect}\\
\(X;\ \langle V\rangle\) & mean-free part of the height; its additive constant, modulo two, \eqref{eq:VX}\\
\(X(g)\) & \(\int Xg\)\\
\(O(t)\) & \(\prod_{n\ge1}(1-\ee^{-2\pi nt})^{-2}\)\\
\(g_t(v)\) & \(\sqrt{\theta'/(\pi t)}\ \ee^{-\theta'v^2/t}\)\\
\(C,a,b\) & positive constants, which may change from line to line and depend on \(c\)\\
\bottomrule
\end{tabular}
\caption{Notation used throughout.}\label{tab:notation}
\end{table}

\section{Level lines on the torus}\label{sec:levels}

In this section \(N\) and \(M\) are even. We prove that two long paths of faces in a common square rarely have very different heights. The bound does not depend on the aspect ratio.

\subsection{Two reflections}\label{ssec:reflections}

The circuit estimates hold for \(\PP_8\). The next lemma transfers them to \(\PP\). An event is a \emph{gradient event} in a set of faces if it is determined by the differences of the heights in this set.

\begin{lemma}\label{lem:tworefl}
Let \(A\) be a gradient event in a box of faces with side lengths at most \(N/2\) and \(M/2\). Then
\begin{equation}\label{eq:tworefl}
 \PP(A)\le16\,\PP_8(A)^{1/4},\qquad \PP\bigl(W\in(8\Z)^2\bigr)\ge\tfrac1{16}.
\end{equation}
\end{lemma}

\begin{proof}
For \(u,v\in\{0,2,4,6\}\) let \(Z_{u,v}(A)\) be the weighted sum over functions \(\varphi\) from the faces of \(\Z^2\) to \(\Z/8\Z\) such that adjacent values differ by \(\pm1\), \(\varphi(o)\) is even, \(\varphi(\cdot+(N,0))=\varphi+u\), \(\varphi(\cdot+(0,M))=\varphi+v\), and \(A\) holds. The four steps around a vertex add up to a number in \(\{0,\pm2,\pm4\}\) that is \(0\) modulo \(8\), so it is \(0\). Hence \(\varphi\) lifts to a height. Each arrow configuration with \(W\equiv(u,v)\) modulo \(8\) has four such \(\varphi\). So
\begin{equation*}
 \PP(A)=\frac{\sum_{u,v}Z_{u,v}(A)}{\sum_{u,v}Z_{u,v}},\qquad \PP_8(A)=\frac{Z_{0,0}(A)}{Z_{0,0}},
\end{equation*}
where \(Z_{u,v}\) is the sum without the condition \(A\).

We may assume that the box of \(A\) lies in the columns of faces with first coordinates \(0,\dots,N/2\). For two columns \(q,q'\) of values, with vertical period \(v\), let \(\cK(q,q')\) be the sum over all \(\varphi\) on the columns \(0,\dots,N/2\) with the values \(q\) and \(q'\) on the first and the last column. Let \(\cK_A(q,q')\) be the same sum with the condition \(A\). Each vertex lies strictly between two columns, so the weights split. Reflection in a column of faces preserves the weight \eqref{eq:absweight}. It maps the columns \(N/2,\dots,N\) to the columns \(0,\dots,N/2\). The values on the columns \(N/2\) and \(N\) are \(q'\) and \(q+u\). Therefore
\begin{equation*}
 Z_{u,v}(A)=\sum_{q,q'}\cK_A(q,q')\,\cK(q+u,q')\le\Bigl(\sum_{q,q'}\cK_A(q,q')^2\Bigr)^{1/2}\Bigl(\sum_{q,q'}\cK(q,q')^2\Bigr)^{1/2}\le\bigl[Z_{0,v}(A)\,Z_{0,v}\bigr]^{1/2}.
\end{equation*}
We used that \(q\mapsto q+u\) permutes the columns and that \(\cK_A\le\cK\). The same argument in the other direction gives \(Z_{0,v}(A)\le[Z_{0,0}(A)Z_{0,0}]^{1/2}\). Without \(A\) this says \(Z_{0,v}\le Z_{0,0}\). Together, \(Z_{u,v}(A)\le Z_{0,0}(A)^{1/4}Z_{0,0}^{3/4}\). Summing over the \(16\) pairs and dividing by \(\sum_{u,v}Z_{u,v}\ge Z_{0,0}\) gives the first bound. The second is \(\sum_{u,v}Z_{u,v}\le16Z_{0,0}\).
\end{proof}

\subsection{Alternating crossings}\label{ssec:crossings}

The graph \(\ev\) is a square lattice turned by \(45\) degrees. If the even faces are the points \((i,j)\) with \(i+j\) even, we use the coordinates \(\alpha=(i+j)/2\) and \(\beta=(j-i)/2\). They are integers, and the edges of \(\ev\) are the unit steps. An \emph{\(\ev\)-rectangle} with sides \(n\) and \(n'\) is a set \(R=[\alpha_0,\alpha_0+n]\times[\beta_0,\beta_0+n']\) in these coordinates. Its sup-norm diameter in the coordinates \((i,j)\) is at most \(n+n'\). A \emph{crossing} of \(R\) is a self-avoiding path of \(\ev\) in \(R\) from the left side to the right side that visits these two sides only at its ends. Let \(\cX(R)\) be the largest \(j\) such that \(R\) has \(j\) disjoint crossings, ordered from top to bottom, that lie alternately in \(\omega^+\) and \(\omega^-\) (with either sign first).

A \emph{plus event} is an event \(S=\{\sigma=+\text{ on }B\}\cap\{F\subset\omega^+\}\), where \(B\) is a finite set of even faces and \(F\) a finite set of edges with ends in \(B\). It is an increasing lattice event. The case \(B=F=\emptyset\) is allowed.

\begin{lemma}[Alternating crossings]\label{lem:cross}
For every \(A\ge1\) there are \(C<\infty\) and \(\varrho<1\) with the following property. Let \(R\) be an \(\ev\)-rectangle with sides \(n,n'\), where \(A^{-1}\le n'/n\le A\). Let \(S\) be a plus event of positive probability. Then
\begin{equation}\label{eq:cross}
 \PP_8(\cX(R)\ge j\mid S)\le C\varrho^{\,j}\ \text{ if }4(n+n')\le\min(N,M),\qquad\text{and}\qquad \Ppl(\cX(R)\ge j\mid S)\le C\varrho^{\,j}
\end{equation}
for all \(j\). The constants do not depend on \(S\).
\end{lemma}

\begin{proof}
If \(n\) or \(n'\) is below an absolute constant times \(A\), then \(\cX(R)\le\max(n,n')+1\) is bounded and there is nothing to prove. So let both be large. For the plane we first prove the bound for \(\mu_G^-\) with a large even domain \(G\) and then let \(G\uparrow\Z^2\), by \inp{R4}. So let \(\mu\) be \(\PP_8\) or \(\mu_G^-\).

\emph{Successive highest crossings.} Among all crossings of \(R\) contained in \(\omega^+\) there is a highest one. It is the crossing with the smallest region above it. It is unique because the upper envelope of two crossings contains a crossing. The event that \(\alpha\) is the highest crossing is determined by the spins and edges of \(R\) on and above \(\alpha\). We choose the highest crossing in \(\omega^+\), then the highest crossing in \(\omega^-\) below it, then the highest crossing in \(\omega^+\) below the second one, and so on. Let \(\gamma_1',\gamma_2',\dots\) be any alternating sequence that starts with \(\omega^+\). By induction the crossing \(\gamma_i\) chosen above exists and is weakly above \(\gamma_i'\). Indeed \(\gamma_{i+1}'\) is below \(\gamma_i'\) and does not meet \(\gamma_i\), because the two have opposite signs. So it lies below \(\gamma_i\), and the highest crossing of its sign below \(\gamma_i\) is weakly above it. We treat sequences that start with \(\omega^-\) in the same way.

It is therefore enough to prove the following. \emph{Let \(\alpha\) be a crossing in \(\omega^+\) that is reached in this procedure, and let \(\cA\) be a lattice event that prescribes all spins and edges of \(R\) on and above \(\alpha\). Then, given \(\cA\cap S\), there is no crossing in \(\omega^-\) below \(\alpha\), with probability at least a constant \(p_1>0\) that depends only on \(A\) and \(c\).} An alternating sequence of \(j\) crossings contains at least \(\lfloor(j-1)/2\rfloor\) steps from \(\omega^+\) to \(\omega^-\). So the claim gives \(\mu(\cX(R)\ge j\mid S)\le2(1-p_1)^{\lfloor(j-1)/2\rfloor}\).

\emph{A plus path to the bottom.} Let \(X_\alpha\) be the event that \(\omega^+\) contains a path in \(R\) from \(\alpha\) to the bottom side of \(R\). On \(X_\alpha\) no crossing in \(\omega^-\) lies below \(\alpha\). The event \(X_\alpha\) is increasing, and so is \(S\). By \inp{R2} for \(\mu(\,\cdot\mid\cA)\) we have \(\mu(X_\alpha\mid\cA\cap S)\ge\mu(X_\alpha\mid\cA)\). So we bound \(\mu(X_\alpha\mid\cA)\) from below.

Let \(R=[0,n]\times[0,n']\), and let \(D\) be the even domain bounded by the sides of \([-1,n+1]\times[-n,n'+n]\), see Figure~\ref{fig:cross}. It embeds in the torus because \(3n+n'+2<\min(N,M)\). The event \(\{\partial D\subset\omega^-\}\) is decreasing. It has positive probability together with \(\cA\), by \eqref{eq:positive}. So by \inp{R2} and \inp{R1}
\begin{equation}\label{eq:cross1}
 \mu(X_\alpha\mid\cA)\ge\mu(X_\alpha\mid\cA,\ \partial D\subset\omega^-)=\mu_D^-(X_\alpha\mid\cA).
\end{equation}
Let \((0,y_0)\) and \((n,y_1)\) be the ends of \(\alpha\). The path \(\alpha\), the edges from \((0,y_0)\) to \((-1,y_0)\) and from \((n,y_1)\) to \((n+1,y_1)\), and the arc of \(\partial D\) between \((-1,y_0)\) and \((n+1,y_1)\) through the bottom form a self-avoiding circuit. It bounds an even domain \(P\) with \(\partial^+P=\alpha\) and \(\partial^-P\) equal to the arc. On \(\cA\) the last part of a path from \(\alpha\) to the bottom lies in \(P\), so \(X_\alpha\) is determined inside \(P\). The rest of \(\cA\) is determined outside \(P\). By the second part of \inp{R1}, and then by \inp{R2},
\begin{equation}\label{eq:cross2}
 \mu_D^-(X_\alpha\mid\cA)=\mu_D^-(X_\alpha\mid\alpha\subset\omega^+)\ge\mu_D^-(X'\mid\alpha\subset\omega^+)\ge\mu_D^-(X'),
\end{equation}
where \(X'\) is the event that \(\omega^+\) contains a path in \(R\) from the top side to the bottom side. Such a path meets \(\alpha\), and its part after the last visit to \(\alpha\) gives \(X_\alpha\).

\emph{A chain of circuits.} It remains to bound \(\mu_D^-(X')\). A box \(Q_\rho(x)\) in the coordinates \((i,j)\) is the set \(|\alpha-\alpha_x|+|\beta-\beta_x|\le\rho\) in the coordinates \((\alpha,\beta)\). Put \(r=n/8\) and choose points \(x_1,\dots,x_l\) on the line \(\alpha=n/2\), from \(\beta=-n/4\) to \(\beta=n'+n/4\), with consecutive distance at most \(r/2\) and \(l\le C(1+A)\). The boxes \(Q_{2r}(x_i)\) lie in the strip \(n/4\le\alpha\le3n/4\) and inside \(D\). By \inp{R3} and \inp{R2} the event that \(\omega^+\) contains, for each \(i\), a circuit \(\mathcal O_i\) in \(Q_{2r}(x_i)\setminus Q_r(x_i)\) around \(Q_r(x_i)\) has probability at least \(p_1=p^{\,l}\). On this event let \(U_i\) be the closed disk bounded by \(\mathcal O_i\). Keep only the disks that are not contained in another one. The union of the disks is connected, because \(U_i\supset Q_r(x_i)\) and these boxes overlap. Two of the remaining disks that intersect have boundaries that intersect. So the union of the remaining circuits is connected. It contains a point with \(\beta\le-n/4\) and a point with \(\beta\ge n'+n/4\), namely the extreme points of the union of the disks. As it lies in the strip, it contains a path as required for \(X'\).
\end{proof}

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=0.62,>=Stealth]
 \begin{scope}
 \draw[minuscol,very thick] (-0.35,-3) rectangle (6.35,7);
 \draw[black!45] (0,0) rectangle (6,4);
 \node[black!60] at (5.55,0.42) {\(R\)};
 \fill[pluscol!9] (0,0) (-0.35,2.6) -- (0,2.6) .. controls (1,3.4) and (2,2) .. (3,2.7) .. controls (4,3.4) and (5,2.2) .. (6,2.9) -- (6.35,2.9) -- (6.35,-3) -- (-0.35,-3) -- cycle;
 \draw[black!45] (0,0) rectangle (6,4);
 \draw[pluscol,very thick] (0,2.6) .. controls (1,3.4) and (2,2) .. (3,2.7) .. controls (4,3.4) and (5,2.2) .. (6,2.9);
 \draw[black,thick,densely dotted] (-0.35,2.6)--(0,2.6) (6,2.9)--(6.35,2.9);
 \draw[pluscol,thick] (2.7,2.55) .. controls (3.5,1.7) and (2.4,0.9) .. (3.1,0);
 \node[pluscol] at (1.1,3.35) {\(\alpha\)};
 \node[pluscol] at (3.75,1.2) {\(X_\alpha\)};
 \node at (1.0,-1.6) {\(P\)};
 \node[minuscol] at (3,-3.55) {\(\partial D\subset\omega^-\)};
 \end{scope}
 \begin{scope}[xshift=10.2cm]
 \draw[minuscol,very thick] (-0.35,-3) rectangle (6.35,7);
 \draw[black!45] (0,0) rectangle (6,4);
 \foreach \y in {-1.1,0.1,1.3,2.5,3.7,4.9}{\draw[black!35] (3,\y) +(-0.75,0) -- +(0,0.75) -- +(0.75,0) -- +(0,-0.75) -- cycle;}
 \foreach \y/\a/\b in {-1.1/1.15/1.0,0.1/1.0/1.2,1.3/1.25/1.05,2.5/1.05/1.2,3.7/1.2/1.0,4.9/1.0/1.15}{\draw[pluscol,thick] (3,\y) ellipse ({\a} and {\b});}
 \draw[black!45,dashed] (1.5,-3)--(1.5,7) (4.5,-3)--(4.5,7);
 \node[pluscol] at (5.3,5.5) {\(\mathcal O_i\)};
 \end{scope}
\end{tikzpicture}
\caption{The proof of Lemma~\ref{lem:cross}, in the coordinates in which \(\ev\) is \(\Z^2\). Left: the spins and edges of \(R\) above the crossing \(\alpha\) are known. If in addition the large circuit \(\partial D\) lies in \(\omega^-\), the shaded domain \(P\) is independent of what is known. Right: circuits around overlapping boxes give a path in \(\omega^+\) from top to bottom.}
\label{fig:cross}
\end{figure}

\subsection{The height gap}\label{ssec:gap}

For a box \(Q\) of side \(s\) and \(\eta\in(0,1)\) let
\begin{equation}\label{eq:gapdef}
 \cD_\eta(Q)=\max_{A,B}\Bigl(\min_Ah-\max_Bh\Bigr),
\end{equation}
where the maximum is over all pairs of paths \(A,B\) of adjacent faces in \(Q\) with diameter at least \(\eta s\).

We use the following fact from the topology of the plane. If a compact set \(F\) separates two points of the plane, then a connected component of \(F\) separates them \cite[Chapter~V]{Newman}. The version for a quadrilateral is this. If a closed set in a closed quadrilateral meets every path between two opposite sides, then a connected component of it meets both other sides.

\begin{proposition}[Height gap]\label{prop:gap}
There is an absolute constant \(s_0\in(0,\frac1{16})\), and for every \(\eta\in(0,1)\) there are \(C_\eta,a_\eta\in(0,\infty)\), such that for every box \(Q\) of side \(s\le s_0\min(N,M)\) and every \(t\ge0\)
\begin{equation}\label{eq:gap}
 \PP(\cD_\eta(Q)\ge t)\le C_\eta\ee^{-a_\eta t}.
\end{equation}
The same bound holds for \(\PP_8\) and, for boxes of any side, for \(\Ppl\). For these two laws it also holds conditionally on any plus event \(S\), with constants that do not depend on \(S\).
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:tworefl} the bound for \(\PP_8\) implies the bound for \(\PP\). So let \(\mu\) be \(\PP_8(\,\cdot\mid S)\) or \(\Ppl(\,\cdot\mid S)\). If \(s\) is below a constant that depends on \(\eta\), then \(\cD_\eta(Q)\le2s\) is bounded. So let \(s\) be large.

Let \(A,B\) be paths as above with \(\min_Ah-\max_Bh\ge t\). Let \(\kappa\) be an even integer strictly between \(\max_Bh\) and \(\min_Ah\). There are at least \(t/2-1\) such \(\kappa\). Let \(G_\kappa\) be the intersection of the union of the open edges of height \(\kappa\) with the box \(Q'\) of side \(5s\) with the same centre as \(Q\).

\emph{Step 1. A connected subset of \(G_\kappa\) of diameter at least \(\eta s\) meets \(Q\).} By Lemma~\ref{lem:ivt} every path in \(Q'\) from \(A\) to \(B\) meets \(G_\kappa\). The paths \(A,B\) themselves do not meet \(G_\kappa\), because edges of \(\ev\) meet segments between adjacent faces only at even faces. So \(G_\kappa\cup\partial Q'\) separates \(A\) from \(B\), and a connected component \(F_0\) of this set separates \(A\) from \(B\). The segment between a point of \(A\) and a point of \(B\) lies in \(Q\) and meets \(F_0\) at some point \(z\in G_\kappa\). If \(F_0\) contains \(\partial Q'\), then the component of \(G_\kappa\) that contains \(z\) meets \(\partial Q'\), so its diameter is at least \(2s\). If not, \(F_0\) is a component of \(G_\kappa\), and one of the paths \(A,B\) lies in a bounded component of the complement of \(F_0\). So \(F_0\) has at least the diameter of this path.

\emph{Step 2. Two arms of very different heights.} For an even face \(z\) and \(\rho>0\) let \(S_z(\rho)\) be the \(\ev\)-square with centre \(z\) and sides \(2\rho\). Its diameter is at most \(4\rho\). Put \(d=\lfloor\eta s/20\rfloor\). We cover \(Q\) by \(J_0\le C\eta^{-2}\) squares \(S_z(d)\). By Step 1, for each \(\kappa\) there is a \(z\) in this family such that \(G_\kappa\) contains a path of \(\ev\) from \(S_z(d)\) to the boundary of \(S_z(3d)\). So for some \(z\) this happens for at least \((t/2-1)/J_0\) values of \(\kappa\). Let \(\kappa_-<\kappa_+\) be the smallest and the largest of these values, and let \(L_-,L_+\) be corresponding paths, cut so that they run in the annulus \(S_z(3d)\setminus S_z(d)\) from the inner to the outer boundary. Then \(\kappa_+-\kappa_-\ge2(t/2-1)/J_0-2\).

\emph{Step 3. Many alternating arms.} The disjoint paths \(L_-,L_+\) cut the annulus into two sectors. Take one of them. It is a quadrilateral with opposite sides \(L_-,L_+\). By Lemma~\ref{lem:ivt} every path in it from \(L_-\) to \(L_+\) meets the open edges of height \(\kappa_-+2\). So these contain a path \(\Gamma_1\) in the sector from the inner to the outer boundary. In the part of the sector between \(\Gamma_1\) and \(L_+\) we find in the same way a path \(\Gamma_2\) of height \(\kappa_-+4\), and so on. We get \(J=(\kappa_+-\kappa_-)/2-1\) disjoint paths \(\Gamma_1,\dots,\Gamma_J\) from the inner to the outer boundary in this cyclic order. They lie alternately in \(\omega^+\) and \(\omega^-\), because the heights in \(4\Z\) and in \(4\Z+2\) alternate.

\emph{Step 4. Crossings of a rectangle.} The end points of \(\Gamma_1,\dots,\Gamma_J\) on the boundary of \(S_z(3d)\) are in cyclic order and go around at most once. So at least \(J/5-1\) consecutive ones lie on one side of \(S_z(3d)\), say the right side. The part of such a path after its last visit to the line at distance \(2d\) from the centre is a crossing of the \(\ev\)-rectangle \([2d,3d]\times[-3d,3d]\) (coordinates relative to \(z\)). These crossings are disjoint, ordered and alternating. So \(\cX\ge J/5-1\) for one of at most \(4J_0\) rectangles with ratio of sides \(6\). Lemma~\ref{lem:cross} bounds the probability of this by \(C\ee^{-at}\). The condition on the size holds if \(s_0\) is small. For the upper and the lower side the crossings run from bottom to top, and Lemma~\ref{lem:cross} holds for them by the same proof with \(\alpha\) and \(\beta\) exchanged.
\end{proof}

\subsection{Reference heights and periods}\label{ssec:reference}

\begin{lemma}\label{lem:lowosc}
Let \(Q\) be a box of side \(s\ge16\) and let \(h\) be any height on its faces. There is a path of adjacent faces in \(Q\) with diameter at least \(s/4\) on which \(h\) takes values in an interval of length two.
\end{lemma}

\begin{proof}
Choose any marks that are compatible with \(h\). Let \(R\) be an \(\ev\)-square in \(Q\) with sides \(n\ge s/2-3\). By planar duality either \(\omega\) contains a path in \(R\) from left to right, or the edges of \(\od\) dual to closed edges contain a path from top to bottom. In the first case all even faces on the path have the same height \(\kappa\). In the second case all odd faces on the path have the same height \(\kappa\). Between two consecutive faces of the path insert a face adjacent to both. Its height is \(\kappa\pm1\). A left to right crossing changes \(\alpha=(i+j)/2\) by \(n\), so one of \(i,j\) changes by at least \(n\ge s/4\). The same holds for \(\beta\).
\end{proof}

We order the finitely many self-avoiding paths of adjacent faces in a box in a fixed way that is the same for all translates of the box. The \emph{reference height} \(T(Q)\) of a box \(Q\) is the height of the first face of the first path that satisfies the conclusion of Lemma~\ref{lem:lowosc}. It is determined by the height in \(Q\), and \(T(Q)\) changes by \(b\) if \(h\) changes by a constant \(b\).

\begin{lemma}\label{lem:ref}
Let \(Q\) be a box of side \(s\) as in Proposition~\ref{prop:gap}, and let \(Q_1,Q_2\subset Q\) be boxes of side at least \(\max(\eta s,16)\). Then
\begin{equation}\label{eq:ref}
 \PP\bigl(|T(Q_1)-T(Q_2)|\ge t\bigr)\le C_\eta\ee^{-a_\eta t}\qquad(t\ge0),
\end{equation}
and the same holds for \(\PP_8\) and \(\Ppl\).
\end{lemma}

\begin{proof}
Let \(A_i\) be the chosen path in \(Q_i\). Its diameter is at least \(\eta s/4\), and \(h\) differs from \(T(Q_i)\) by at most \(2\) on it. So \(|T(Q_1)-T(Q_2)|\le\cD_{\eta/4}(Q)+4\).
\end{proof}

\begin{proposition}[Periods]\label{prop:periods}
Let \(M/N\) stay in a compact subset of \((0,\infty)\). There are \(C,a>0\), which depend on this set and on \(c\), with \(\PP(|W|\ge t)\le C\ee^{-at}\) for all \(t\).
\end{proposition}

\begin{proof}
Let \(Q_0\) be a box of side \(\frac14s_0\min(N,M)\), and join \(Q_0\) to \(Q_0+(N,0)\) by a chain of boxes of the same side such that two consecutive ones lie in a common box of side \(s_0\min(N,M)\). The number of boxes is bounded. As \(T\) is translation covariant, the first period of \(h\) is \(T(Q_0+(N,0))-T(Q_0)\), which is the sum of the differences along the chain. Apply Lemma~\ref{lem:ref} to each of them. The second period is treated in the same way.
\end{proof}

\section{Local comparison with the plane}\label{sec:local}

From now on we fix a sequence of tori with \(N,M\) even, \(N,M\to\infty\) and \(M/N\to\tau\in(0,\infty)\), and a value \(w=2(k,m)\) of the periods such that
\begin{equation}\label{eq:positivemass}
 \PP(W=w)\longrightarrow p_w>0\qquad\text{along the sequence}.
\end{equation}
All statements about \(\PP_w\) are for large \(N\) along this sequence. An event has \(\PP_w\)-probability at most \(2/p_w\) times its \(\PP\)-probability. So Proposition~\ref{prop:gap} and Lemma~\ref{lem:ref} hold for \(\PP_w\), with constants that also depend on \(\tau\) and \(p_w\). In this section and the next one the constants \(C,a\) may depend on \(\tau,w,p_w\). We write \(N_*=\min(N,M)\) and say that a box of side at most \(s_0N_*\) is \emph{small}. A small box is contained in a planar chart of the torus. The letter \(\mathsf P\) stands for \(\PP_w\) or for \(\Ppl\), and \(\mathsf E\) for the expectation. For \(\Ppl\) every box is called small.

\subsection{Boundary data and conditional laws}\label{ssec:gibbs}

Let \(\Lambda\) be a finite set of faces in a small box. Its boundary \(\partial\Lambda\) consists of the faces outside \(\Lambda\) that share at least a corner with a face of \(\Lambda\). Given the heights outside \(\Lambda\), the conditional law of the heights in \(\Lambda\) is proportional to the product of the weights \eqref{eq:absweight} of the vertices that touch \(\Lambda\). It depends only on the heights on \(\partial\Lambda\). This is true for \(\PP_w\), because a change inside \(\Lambda\) does not change \(W\). It is true for \(\Ppl\) by \inp{R4}, because the same formula holds in every even domain. So the conditional laws of \(\PP_w\) and of \(\Ppl\) are the same functions of the data on \(\partial\Lambda\).

\begin{lemma}\label{lem:meanbound}
Given the heights outside \(\Lambda\), the conditional mean of \(h(x)\) with \(x\in\Lambda\) lies between the minimum and the maximum of \(h\) on \(\partial\Lambda\).
\end{lemma}

\begin{proof}
This is \cite[Lemma~4.2, p.~21]{ADHLM}. We recall the reason. Let \(h,h'\) be two heights with the parities of the faces fixed. The constraint for adjacent faces is \(|h(x)-h(u)|\le1\), and it is preserved by \(h\vee h'\) and \(h\wedge h'\). The function \(|a-b|\) satisfies \(|a\vee a'-b\vee b'|+|a\wedge a'-b\wedge b'|\le|a-b|+|a'-b'|\). So the weights \eqref{eq:absweight} satisfy the lattice condition of Fortuin, Kasteleyn and Ginibre, because \(c\ge1\). By Holley's inequality the conditional law is increasing in the boundary data. Let \(\xi\) be the data and \(b=\max\xi\). Then \(\xi\le2b-\xi\). Reflection \(h\mapsto2b-h\) preserves weights and parities. So the mean \(\mathsf m\) of \(h(x)\) for \(\xi\) is at most the mean for \(2b-\xi\), which is \(2b-\mathsf m\). Hence \(\mathsf m\le b\). The lower bound is similar.
\end{proof}

\begin{lemma}[Data have positive probability]\label{lem:datapos}
Let \(\cC\) be a set of faces in a small box of the torus, and let \(\xi\) be the values modulo \(4\) on \(\cC\) of some height on the box. Then \(\Ppl(h=\xi\text{ on }\cC\bmod4)>0\).
\end{lemma}

\begin{proof}
Let \(h\) be the given height on the box. For two faces \(z,z'\) of the box, \(|h(z)-h(z')|\le|z-z'|_1\), and the two sides have the same parity. We place the box in the plane, with the right parity, and choose an even domain \(D\) with \(\partial D\) far away from it. Give all even faces of \(\partial D\) one constant value \(b\in4\Z\). Then the prescribed values on \(\cC\cup\partial D\) satisfy the same inequality and parity rule. Put \(\tilde h(y)=\min_z(h(z)+|y-z|_1)\), where \(z\) runs over the faces with prescribed values. This extends the prescribed values, and adjacent faces have values that differ by at most one and have different parities. So \(\tilde h\) is a height on \(D\) that equals \(b\) on \(\partial D\).

It remains to see that \(\Ppl(\partial D\subset\omega^+)>0\). Then \inp{R1} shows that \(\tilde h\) has positive probability on \(D\). Let \(\partial D\subset Q_r\) with \(r\ge4\). In a large even domain \(G\), with probability at least \(p\) under \(\mu_G^+\), there is a circuit in \(\omega^+\) in \(Q_{2r}\setminus Q_r\) around \(Q_r\). Given the outermost such circuit \(\gamma\), the law inside is \(\mu^+_{D_\gamma}\), where \(D_\gamma\) is the domain bounded by \(\gamma\). Under this law \(\{\partial D\subset\omega^+\}\) has positive probability. There are finitely many possible \(\gamma\). So \(\mu_G^+(\partial D\subset\omega^+)\) is bounded below uniformly in \(G\), and \inp{R4} gives the claim.
\end{proof}

\subsection{Collars}\label{ssec:collars}

A collar is a connected set of faces that surrounds a square, on which the height has a bounded oscillation. We find it by an exploration that starts on one side and does not look at the other side.

Let \(x\) be a face and \(r\ge r_*\), where \(r_*\) is a large absolute constant, and let \(Q_{2r}(x)\) be a small box. We describe the exploration \emph{from outside}. Let \(U_0\) be the set of all faces outside \(Q_{7r/4}(x)\). Let \(Q_1\) be a box of side \(\lfloor r/8\rfloor\) in \(Q_{2r}(x)\setminus Q_{7r/4}(x)\), at a fixed place relative to \(Q_{2r}(x)\), and let \(T=T(Q_1)\) be its reference height. Let \(K\ge2\) be an integer. A face \(z\) in \(Q_{7r/4}(x)\setminus Q_{5r/4}(x)\) is \emph{bad} if \(|h(z)-T|>K\). Let \(U\) be the union of \(U_0\) and of all 8-connected sets of bad faces that contain a face sharing at least a corner with a face of \(U_0\). The exploration \emph{fails} if a face of \(U\) shares at least a corner with a face in \(Q_{5r/4}(x)\). If it does not fail, let \(I\) be the connected component of the complement of \(U\) that contains the faces in \(Q_{5r/4}(x)\), and let
\begin{equation}\label{eq:collardef}
 \cC=\{z\in I:\ \text{the sup-norm distance from \(z\) to a face outside \(I\) is at most }3\}.
\end{equation}
We call \(\cC\) the \emph{collar}. The exploration \emph{from inside} is defined in the same way, with \(U_0\) the set of faces in \(Q_{5r/4}(x)\), a box \(Q_1\subset Q_{5r/4}(x)\), and \(I\) the component of the complement of \(U\) that contains all faces outside \(Q_{7r/4}(x)\).

\begin{lemma}[Collars]\label{lem:collar}
Suppose that the exploration does not fail.
\begin{enumerate}
\item[\textup{(a)}] \(\cC\) is a connected set of faces that surrounds \(x\). It is contained in \(Q_{7r/4+3}(x)\) and disjoint from \(Q_{5r/4-3}(x)\). On \(\cC\) we have \(|h-T|\le K+4\).
\item[\textup{(b)}] No vertex touches both a face of \(I\setminus\cC\) and a face outside \(I\). For a given set \(I_0\), the event \(\{I=I_0\}\) is determined by the differences of the heights outside \(I_0\) and on the corresponding collar.
\end{enumerate}
The probability of failure is at most \(C\ee^{-aK}\) under \(\PP_w\) and under \(\Ppl\), with constants that do not depend on \(x\), \(r\) and \(K\).
\end{lemma}

\begin{proof}
We treat the exploration from outside. The other one is the same after exchanging the two sides.

\emph{The heights on \(\cC\).} Let \(z\in I\) share at least a corner with a face \(y\notin I\). We claim that \(|h(z)-T|\le K\). If \(y\in U\), then \(z\) is not bad, since otherwise \(z\) would belong to \(U\). If \(y\notin U\), then \(y\) lies in another connected component of the complement of \(U\). So \(y\) and \(z\) are not adjacent and share only a corner, and the two faces adjacent to both of them belong to \(U\). So \(z\) shares a corner with a face of \(U\), and again it is not bad. This proves the claim. A face \(z\in\cC\) can be joined to a face outside \(I\) by at most three steps between faces sharing at least a corner. The last face of this path in \(I\) is as in the claim. It is reached from \(z\) by at most two steps, and \(h\) changes by at most two in each step. So \(|h(z)-T|\le K+4\).

\emph{\(\cC\) is connected.} The complement \(I^c\) is 8-connected. Indeed \(U\) is 8-connected, and every other component of the complement of \(U\) is adjacent to \(U\). Also \(I\) is connected. Consider the boundary line between \(I\) and \(I^c\), a union of sides of faces. At a corner where two faces of \(I\) and two faces of \(I^c\) alternate, join the sides so that the two faces of \(I^c\) are on the same side of the line. Then the line is one closed curve, because \(I\) is connected and \(I^c\) is 8-connected. Follow this curve, and let \(\partial I\) be the set of faces of \(I\) that share at least a corner with \(I^c\). At each corner, the faces of \(I\) along the two consecutive sides are equal, or adjacent, or are both adjacent to a third face of \(I\) that also touches this corner. In the last case the third face is in \(\partial I\). All faces of \(\partial I\) are met in this way. So \(\partial I\) is connected. Now let \(z\in\cC\) and let \(y\in I^c\) be a face at the minimal distance \(j\le3\) from \(z\). Walk from \(z\) to \(y\) by adjacent faces inside the box of faces at distance at most \(j\) from \(y\). All faces of this box have distance at most \(3\) from \(I^c\). The walk stays in \(\cC\) until it enters \(I^c\), and its last face before that is in \(\partial I\). So \(\cC\) is connected. The remaining statements of (a) are clear from the definitions.

\emph{Part (b).} Two faces at a common vertex are at distance at most one. So the first statement follows from \eqref{eq:collardef}. To find \(U\) one has to look at the faces in \(U\) and at the faces that share a corner with them. The latter are outside \(I\) or in \(\partial I\subset\cC\).

\emph{Failure.} If the exploration fails, there is an 8-connected set of bad faces of diameter at least \(r/2-2\). Two faces that share a corner have heights that differ by at most two. As \(K\ge2\), the sign of \(h-T\) is constant on the set, say positive. We take a path in the set and insert faces between diagonal steps. This gives a path of adjacent faces with \(h\ge T+K\). On the path that defines \(T\) we have \(h\le T+2\), and its diameter is at least \(r/40\). So \(\cD_{1/160}(Q_{2r}(x))\ge K-2\), and Proposition~\ref{prop:gap} applies.
\end{proof}

By (b) and Section~\ref{ssec:gibbs}, given the event \(\{I=I_0\}\) and the differences of the heights outside \(I_0\setminus\cC_0\), the law of the heights in \(I_0\setminus\cC_0\) is the conditional law for the data on \(\cC_0\).

\subsection{Moments}\label{ssec:moments}

\begin{lemma}[Mean at the centre of a box]\label{lem:center}
For every \(q<\infty\) there is \(C_q\) such that the following holds for \(\mathsf P\). Let \(x\) be a face, \(s\ge1\), and let \(Q_{4s}(x)\) be a small box. Let \(Q_1\) be a box of side at least \(s/8\) in \(Q_{4s}(x)\setminus Q_{2s}(x)\), or a single face if \(s<128\), and let \(T_s=T(Q_1)\). Let \(\cG\) be generated by the differences of \(h\) outside \(Q_{2s}(x)\). Then
\begin{align}
 \bigl\|h(x)-T_s\bigr\|_q&\le C_q(1+\log s),\label{eq:pointbound}\\
 \bigl\|\mathsf E[h(x)-T_s\mid\cG]\bigr\|_q&\le C_q .\label{eq:centerbound}
\end{align}
\end{lemma}

\begin{proof}
For \eqref{eq:pointbound} choose boxes at the scales \(s2^{-j}\) near \(x\), down to a bounded scale. By Lemma~\ref{lem:ref} the reference heights at consecutive scales differ by a variable with bounded \(q\)-th moment. There are at most \(C(1+\log s)\) scales. At a bounded scale the difference to \(h(x)\) is bounded.

For \eqref{eq:centerbound} let \(s_j=s4^{-j}\) for \(j=0,\dots,J\), where \(J\) is the last index with \(s_J\ge r_*\). If there is none, \(s\) is bounded and the claim is clear. In \(Q_{2s_j}(x)\) run the exploration from outside with \(r=s_j\) and with the threshold \(K_j=K_0+j\). Let \(T^{(j)}\) be its reference height. Run these explorations for \(j=0,1,\dots\) and stop at the first one that does not fail. Let \(j_*\) be its index, and \(j_*=J+1\) if all fail. Let \(\cG'\supset\cG\) be generated by all differences of heights outside \(I\setminus\cC\) for the successful exploration, and by all differences outside \(Q_{5s_J/4}(x)\) if all fail. By Lemma~\ref{lem:collar}(b) and Lemma~\ref{lem:meanbound}, on \(\{j_*=j\}\) with \(j\le J\) the conditional mean of \(h(x)-T^{(j)}\) given \(\cG'\) is at most \(K_j+4\) in absolute value. On \(\{j_*=J+1\}\) the difference \(h(x)-T^{(J)}\) is bounded. So
\begin{equation*}
 \bigl|\mathsf E[h(x)-T_s\mid\cG']\bigr|\le\sum_{j=0}^{J+1}\one_{\{j_*=j\}}\bigl(K_0+j+C+|T^{(j\wedge J)}-T_s|\bigr).
\end{equation*}
For \(j\ge1\) the event \(\{j_*=j\}\) implies failure at \(j-1\), so its probability is at most \(C\ee^{-aj}\). Here we use only the failure at one scale, so nothing has to be said about the dependence between scales. By Lemma~\ref{lem:ref}, \(\|T^{(j)}-T_s\|_{2q}\le C_q(j+1)\). By the inequality of Cauchy and Schwarz the \(L^q\) norm of the sum is at most \(\sum_jC\ee^{-aj/(2q)}(j+1)<\infty\). The conditional expectation given \(\cG\subset\cG'\) does not increase the norm.
\end{proof}

\begin{corollary}\label{cor:defectbound}
Let \(R\ge1\), let \(Q\) be the box in input \inp H around \(x\), let \(\cG\) be generated by the differences of \(h\) outside \(Q\), and let \(Q_{8R}(x)\) be a small box. Then \(\|\mathsf E[D_Rh(x)\mid\cG]\|_q\le C_q\).
\end{corollary}

\begin{proof}
The circle in \eqref{eq:defect} meets faces \(y\) with \(|y-x|\le R+1\). For each such \(y\), and for \(y=x\), the box \(Q_{2s}(y)\) with \(s=\lfloor R\rfloor-C\) lies in \(Q\). By \eqref{eq:centerbound}, and by Lemma~\ref{lem:ref} for a change of the reference box, \(\mathsf E[h(y)-T\mid\cG_y]\) is bounded in \(L^q\), where \(\cG_y\) belongs to \(Q_{2s}(y)\) and \(T\) is a reference height for a box outside \(Q\), the same for all \(y\). As \(\cG\subset\cG_y\), the same bound holds for \(\mathsf E[h(y)-T\mid\cG]\). The height \(T\) cancels in \(D_Rh(x)\). For bounded \(R\) the claim is clear.
\end{proof}

\begin{proposition}[Moments of smooth averages]\label{prop:moments}
For every \(q<\infty\) there is \(C_q\) such that, under \(\mathsf P\), for every \(s\ge1\) for which boxes of side \(16s\) are small, and every bounded measurable \(g\) supported in a box of side \(s\) with \(\int g=0\),
\begin{equation}\label{eq:moments}
 \Bigl\|\int hg\Bigr\|_q\le C_qs^2\|g\|_\infty .
\end{equation}
\end{proposition}

\begin{proof}
Let \(q=n\) be an even integer. If \(s\) is bounded, \eqref{eq:moments} follows from the unit steps of \(h\). Let \(T\) be the reference height of a box of side \(s\) at distance between \(s\) and \(3s\) from the support of \(g\). Let \(x_1,\dots,x_n\) be faces that meet the support, and let \(d\) be the minimum of \(s\) and of their mutual distances. We claim that
\begin{equation}\label{eq:npoint}
 \Bigl|\mathsf E\prod_{i=1}^n(h(x_i)-T)\Bigr|\le C_n\bigl(1+\log(s/\max(d,1))\bigr)^n .
\end{equation}
If \(d\) is below an absolute constant, this follows from \eqref{eq:pointbound}, Lemma~\ref{lem:ref} and H\"older's inequality. Otherwise let \(r=d/10\). The boxes \(Q_{2r}(x_i)\) are disjoint, no vertex touches two of them, and they do not meet the box of \(T\). Let \(\cG\) be generated by the differences of \(h\) outside all of them. Given \(\cG\), the heights in the different boxes are independent. So the expectation in \eqref{eq:npoint} is \(\mathsf E\prod_i\mathsf E[h(x_i)-T\mid\cG]\). Let \(T_i\) be the reference height of a box of side at least \(r/8\) in \(Q_{4r}(x_i)\setminus Q_{2r}(x_i)\). This box does not meet the other boxes \(Q_{2r}(x_j)\). By \eqref{eq:centerbound} the norm \(\|\mathsf E[h(x_i)-T_i\mid\cG]\|_n\) is bounded. A chain of reference heights at the scales between \(d\) and \(s\) gives \(\|T_i-T\|_n\le C_n(1+\log(s/d))\). H\"older's inequality gives \eqref{eq:npoint}.

As \(\int g=0\), we have \(\int hg=\int(h-T)g\). We expand the \(n\)-th power. The set of \((y_1,\dots,y_n)\) in the support for which \(d<us\) has volume at most \(C_nu^2s^{2n}\) for \(u\ge1/s\). So the integral of the right side of \eqref{eq:npoint} is at most \(C_ns^{2n}\), and \(\mathsf E(\int hg)^n\le C_ns^{2n}\|g\|_\infty^n\).
\end{proof}

\subsection{Comparison of probabilities}\label{ssec:compare}

\begin{proposition}\label{prop:compare}
There are \(C,a>0\), and for each integer \(K\ge2\) there are \(D_K,R_K<\infty\), such that the following holds. Let \(R\ge R_K\), let \(Q_{8R}(x)\) be a small box, and let \(F\) be a gradient event in \(Q_R(x)\). Then
\begin{equation}\label{eq:compare}
 \PP_w(F)\le D_K\,\Ppl(F)+C\ee^{-aK}.
\end{equation}
The constants \(D_K\), \(R_K\) do not depend on \(x\) and \(F\). In particular, if \(F_N\) are such events, with \(R\to\infty\) and \(\Ppl(F_N)\to0\), then \(\PP_w(F_N)\to0\).
\end{proposition}

\begin{proof}
Run the exploration from inside with \(r=R\), and the exploration from outside with \(r=4R\), both around \(x\) and with threshold \(K\). Each of them fails with probability at most \(C\ee^{-aK}\). If both succeed, the first collar \(\cC_1\) lies in \(Q_{2R}(x)\setminus Q_R(x)\) and the second one \(\cC_2\) in \(Q_{8R}(x)\setminus Q_{4R}(x)\). On both the oscillation of \(h\) is at most \(B=2K+8\). There is a closed tube of quality \(\vartheta=1/100\) at scale \(R\) in \(Q_{4R}(x)\setminus Q_{2R}(x)\) that surrounds \(x\). It is one tube for all possible pairs of collars. So \inp Q applies to all of them with the same constants, for \(R\ge R_K\).

On the small box we define \(h\) modulo \(4\) by a fair choice between the two lifts with the right parities. The \emph{record} \(\beta\) of the exploration from outside consists of the set \(I\) and the values \(\xi_\beta\) of \(h\) modulo \(4\) on \(\cC_2\). The record \(\alpha\) of the exploration from inside is defined in the same way, with the values \(\xi_\alpha\) on \(\cC_1\). Let \(F'\) be the intersection of \(F\) with success from inside. By Lemma~\ref{lem:collar}(b), given \(\beta\), the heights on the inner side of \(\cC_2\) have under \(\PP_w\) the conditional law for the data on \(\cC_2\). Under \(\Ppl\) the same is true given only \(\{h=\xi_\beta\text{ on }\cC_2\}\), because no vertex touches both sides of \(\cC_2\). This event has positive probability by Lemma~\ref{lem:datapos}. Hence
\begin{equation}\label{eq:compare1}
 \PP_w(F'\mid\beta)=\Ppl(F'\mid\xi_\beta)=\sum_\alpha\Ppl(F\cap\{\alpha\}\mid\xi_\beta).
\end{equation}
The event \(F\cap\{\alpha\}\) is determined by the heights on \(\cC_1\) and on the inner side of \(\cC_1\). Under \(\Ppl\), given the data \(\xi_\alpha\) on \(\cC_1\), it is independent of the heights on the outer side of \(\cC_1\). So by \inp Q
\begin{align*}
 \Ppl(F\cap\{\alpha\}\cap\{\xi_\beta\})&=\Ppl(F\cap\{\alpha\}\mid\xi_\alpha)\,\Ppl(\xi_\alpha,\xi_\beta)\\
 &\le D_K\,\Ppl(F\cap\{\alpha\}\mid\xi_\alpha)\,\Ppl(\xi_\alpha)\,\Ppl(\xi_\beta)=D_K\,\Ppl(F\cap\{\alpha\})\,\Ppl(\xi_\beta).
\end{align*}
Terms with \(\Ppl(\xi_\alpha)=0\) vanish. Divide by \(\Ppl(\xi_\beta)\) and sum over \(\alpha\). The events \(F\cap\{\alpha\}\) are disjoint, so \eqref{eq:compare1} is at most \(D_K\Ppl(F)\). Averaging over \(\beta\) and adding the probabilities of failure gives \eqref{eq:compare}. For the last statement let first \(N\to\infty\) and then \(K\to\infty\).
\end{proof}

\subsection{One Laplacian against distant data}\label{ssec:onelap}

We now use the coordinates of \(\TT_\tau\), in which the height is \(h(Nx_1,Mx_2/\tau)\). Let \(\delta=1/N\). For a bounded function \(g\) on \(\TT_\tau\) with \(\int g=0\) let \(X(g)=\int_{\TT_\tau}Xg\). Proposition~\ref{prop:moments} gives, for \(\int g=0\) and \(g\) supported in a box of side \(\ell\le\ell_0(\tau)\),
\begin{equation}\label{eq:Xmoments}
 \|X(g)\|_{L^q(\PP_w)}\le C_q\,\ell^2\,\|g\|_\infty .
\end{equation}
Indeed the affine function in \eqref{eq:VX} contributes at most \(C\ell^3\|g\|_\infty\). For \(\ell<1/N\) the support of \(g\) meets a bounded number of faces, whose heights differ by a bounded amount, and \eqref{eq:Xmoments} follows from \(\int g=0\). So \eqref{eq:Xmoments} holds at all scales \(\ell\le\ell_0(\tau)\). A test function on \(\TT_\tau\) with \(\int g=0\) is a sum of boundedly many such functions. To see this, use a finite cover of \(\TT_\tau\) by small discs with a partition of unity, and move the masses along a spanning tree of the cover by smooth bumps in the overlaps. So \(X(g)\) has bounded moments for every bounded \(g\) with \(\int g=0\).

\begin{proposition}\label{prop:onelap}
Let \(\varphi\) be a smooth function on \(\TT_\tau\) supported in a disc of radius at most \(\ell_0(\tau)\), and let \(U\) be a neighbourhood of its support. Let \(Y_N\) be random variables with \(|Y_N|\le1\) that are determined by the differences of the heights outside \(U\). Then
\begin{equation}\label{eq:onelap}
 \lim_{N\to\infty}\EE_w\bigl[X(-\Delta\varphi)\,Y_N\bigr]=0 .
\end{equation}
\end{proposition}

\begin{proof}
Let \(\varphi_N(x_1,x_2)=\varphi(x_1,\tau x_2N/M)\) be the same function in the coordinates of the lattice divided by \(N\). Its derivatives converge to those of \(\varphi\), uniformly. Fix \(\rho>0\) so small that the \(8\rho\)-neighbourhood of the support of \(\varphi\) is in \(U\), and that the boxes \(Q_{40R}(z)\) with \(R=\rho N\) are small.

\emph{Step 1. One defect.} For a face \(z\) with \(\delta z\) in the \(\rho\)-neighbourhood of the support of \(\varphi_N\) let \(Q\) be the box of input \inp H around \(z\), and let \(\Psi_z=\EE_w[D_Rh(z)\mid\cG]\) with the corresponding \(\cG\). By Section~\ref{ssec:gibbs}, \(\Psi_z\) is a function \(\Psi\) of the differences of \(h\) on the boundary of \(Q\), and \(\Epl[D_Rh(z)\mid\cG]\) is the same function of them. By \inp H, \(\Psi\to0\) in \(\Ppl\)-probability as \(R\to\infty\). For \(\lambda>0\) the event \(\{|\Psi|>\lambda\}\) is a gradient event in \(Q_{5R}(z)\). By Proposition~\ref{prop:compare} with \(5R\) in place of \(R\), \(\PP_w(|\Psi_z|>\lambda)\to0\), uniformly in \(z\). By Corollary~\ref{cor:defectbound} the second moments of \(\Psi_z\) are bounded. Hence \(\EE_w|\Psi_z|\to0\) uniformly in \(z\). As \(Y_N\) is determined by the differences outside \(Q\),
\begin{equation*}
 \sup_z\bigl|\EE_w[D_Rh(z)Y_N]\bigr|=\sup_z\bigl|\EE_w[\Psi_zY_N]\bigr|\longrightarrow0 .
\end{equation*}

\emph{Step 2. The sum of the defects.} Let \(S_\rho=\sum_z\frac{4\delta^2}{\rho^2}\varphi_N(\delta z)D_Rh(z)\), with the sum over all faces. By Step 1, \(\EE_w[S_\rho Y_N]\to0\) for each fixed \(\rho\). We write \(S_\rho\) as an integral of \(h\). The point \(z+R(\cos\phi,\sin\phi)\) lies in the face \(z+o(\phi)\), where the lattice vector \(o(\phi)\) does not depend on \(z\) and differs from \(R(\cos\phi,\sin\phi)\) by at most one. After a shift of the summation variable,
\begin{equation*}
 S_\rho=\sum_z\delta^2h(z)\,\tilde g(z),\qquad\tilde g(z)=\frac4{\rho^2}\Bigl(\varphi_N(\delta z)-\frac1{2\pi}\int_0^{2\pi}\varphi_N(\delta z-\delta o(\phi))\,\dd\phi\Bigr).
\end{equation*}
Let \(g_\rho(x)=\frac4{\rho^2}\bigl(\varphi_N(x)-\frac1{2\pi}\int_0^{2\pi}\varphi_N(x-\rho(\cos\phi,\sin\phi))\dd\phi\bigr)\). The function that equals \(\tilde g(z)\) on the face \(z\) differs from \(g_\rho\) by at most \(C_\varphi\delta/\rho^2\). Both have integral zero. By Proposition~\ref{prop:moments} the difference of the two integrals against \(h\) has \(L^2\) norm at most \(C\delta/\rho^2\), which tends to \(0\) for fixed \(\rho\).

\emph{Step 3. The limit \(\rho\to0\).} By Taylor's formula \(\|g_\rho+\Delta\varphi_N\|_\infty\le C_\varphi\rho^2\). In the coordinates of \(\TT_\tau\) the function \(-\Delta\varphi_N\) differs from \(-\Delta\varphi\) by a function that tends to \(0\) uniformly and has integral zero. The change of coordinates has a constant Jacobian, which tends to one after the normalization by \(\delta^2\). The affine function in \eqref{eq:VX} is annihilated by \(-\Delta\varphi\). By \eqref{eq:Xmoments} we get \(\limsup_N|\EE_w[X(-\Delta\varphi)Y_N]|\le C_\varphi\rho^2\) for every small \(\rho\). So the limit is zero.
\end{proof}

\section{The field in one sector}\label{sec:gff}

\begin{proposition}\label{prop:sector}
Let \(N,M\) be even, \(M/N\to\tau\), and let \(\PP(W=w)\) have a positive limit along a sequence. Then along this sequence the law of \(X\) under \(\PP_w\) converges, in \(H^{-s}(\TT_\tau)\) for every \(s>0\), to the free field \(\Phi'\) on \(\TT_\tau\) with constant \(\sigma^2=2/\theta'\), that is
\begin{equation}\label{eq:sectorfield}
 \EE\bigl[\langle\Phi',g\rangle^2\bigr]=\frac2{\theta'}\int_{\TT_\tau}g\,(-\Delta)^{-1}g\qquad\text{for smooth }g\text{ with }\int g=0 .
\end{equation}
The constant \(\theta'\) is the one in input \inp P. It does not depend on \(\tau\), \(w\) and the sequence.
\end{proposition}

\begin{proof}
Let \(g\) be real and smooth with \(\int g=0\), and let \(\varphi\) be the smooth solution of \(-\Delta\varphi=g\) with \(\int\varphi=0\). We show that the characteristic function of \(X(g)\) satisfies the differential equation of a Gaussian in the limit.

\emph{Local pieces.} Let \(\epsilon>0\) be small. Take a smooth partition of unity \((\chi_i)\) on \(\TT_\tau\), where \(\chi_i\) is supported in a disc of radius \(\epsilon\) with centre \(y_i\). There are at most \(C\epsilon^{-2}\) indices, each point lies in at most \(C\) of the discs of radius \(4\epsilon\) around the \(y_i\), and the derivatives of order \(j\) of \(\chi_i\) are bounded by \(C_j\epsilon^{-j}\). Let \(\eta_i\) be smooth with values in \([0,1]\), equal to one within distance \(2\epsilon\) of \(y_i\) and zero beyond distance \(3\epsilon\). Let \(\rho_i\) be a smooth probability density supported between the distances \(3\epsilon\) and \(4\epsilon\) and bounded by \(C\epsilon^{-2}\). Put
\begin{equation*}
 \varphi_i=\chi_i\varphi,\qquad g_i=\eta_ig-\Bigl(\int\eta_ig\Bigr)\rho_i,\qquad A_i=X(-\Delta\varphi_i),\qquad B_i=X(g_i),\qquad S_\epsilon=\sum_iA_iB_i .
\end{equation*}
Then \(\sum_iA_i=X(g)\). The function \(g-g_i\) has integral zero and vanishes within distance \(2\epsilon\) of \(y_i\). The \(g_i\) are bounded by a constant independent of \(\epsilon\) and \(i\). By \eqref{eq:Xmoments}
\begin{equation}\label{eq:ABbounds}
 \|A_i\|_{L^q(\PP_w)}\le C_q,\qquad\|B_i\|_{L^q(\PP_w)}\le C_q\epsilon^2,\qquad\|S_\epsilon\|_{L^2(\PP_w)}\le C,
\end{equation}
uniformly in \(i\), \(\epsilon\) and \(N\ge N(\epsilon)\).

\emph{The contact term.} We claim that
\begin{equation}\label{eq:contact}
 \lim_{\epsilon\to0}\ \limsup_{N\to\infty}\ \EE_w\Bigl|S_\epsilon-\sigma^2\int\varphi g\Bigr|=0 .
\end{equation}
Divide the indices into a bounded number of groups, independent of \(\epsilon\), such that for each group all discs of radius \(4\epsilon\) lie in one box \(Q_R(x)\) with \(Q_{8R}(x)\) small, where \(R\) is a fixed fraction of \(N\). For one group \(\mathcal I\) consider the plane law and the same tests, transported to the plane by the coordinates of the lattice. Let \(S^{\mathcal I}=\sum_{i\in\mathcal I}A_iB_i\), with \(X\) replaced by \(h\). The transported tests depend on \(M/N\) only, and they stay in a compact family of smooth functions. By \inp{P1} the vector \((A_i,B_i)_{i\in\mathcal I}\) converges in law under \(\Ppl\) to a centred Gaussian vector \((A_i^0,B_i^0)\). Its covariances are the ones of a field \(\Gamma\) with covariance \(K\), \(-\Delta K(x,\cdot)=\sigma^2\delta_x\). So
\begin{equation*}
 \EE A_i^0B_j^0=\sigma^2\int\varphi_ig_j,\qquad\EE A_i^0A_j^0=\sigma^2\int\nabla\varphi_i\cdot\nabla\varphi_j,\qquad|\EE B_i^0B_j^0|\le C\epsilon^4 .
\end{equation*}
The last bound follows from the scaling of the logarithm and \(\int g_i=0\). In particular \(\EE A_i^0B_i^0=\sigma^2\int\varphi_ig\), because \(g_i=g\) on the support of \(\varphi_i\). By Wick's formula
\begin{equation*}
 \Cov(A_i^0B_i^0,A_j^0B_j^0)=\EE A_i^0A_j^0\ \EE B_i^0B_j^0+\EE A_i^0B_j^0\ \EE B_i^0A_j^0 .
\end{equation*}
This is \(O(\epsilon^4)\), and it vanishes if the discs of radius \(4\epsilon\) around \(y_i\) and \(y_j\) are disjoint. So the variance of \(\sum_{\mathcal I}A_i^0B_i^0\) is \(O(\epsilon^{-2}\epsilon^4)=O(\epsilon^2)\). By Chebyshev's inequality, for every \(\lambda>0\),
\begin{equation*}
 \limsup_{N\to\infty}\Ppl\Bigl(\Bigl|S^{\mathcal I}-\sigma^2\sum_{i\in\mathcal I}\int\varphi_ig\Bigr|\ge\lambda\Bigr)\le C\epsilon^2\lambda^{-2}.
\end{equation*}
The event is a gradient event in \(Q_R(x)\). By Proposition~\ref{prop:compare} its \(\PP_w\)-probability has a \(\limsup\) of at most \(D_KC\epsilon^2\lambda^{-2}+C\ee^{-aK}\). Let first \(\epsilon\to0\) and then \(K\to\infty\). On the torus we have to replace \(h\) by \(X\). The affine function does not change \(A_i\). It changes \(B_i\) by at most \(C\epsilon^3\). So it changes \(S_\epsilon\) by at most \(C\epsilon^{-2}\epsilon^3=C\epsilon\) in \(L^1\). Adding the groups, \(S_\epsilon-\sigma^2\int\varphi g\) tends to \(0\) in \(\PP_w\)-probability in the sense of \eqref{eq:contact}. The \(L^2\) bound in \eqref{eq:ABbounds} gives convergence in \(L^1\).

\emph{The equation.} Let \(t\in\R\). The variable \(\ee^{\ii tX(g-g_i)}\) is determined by the differences of the heights outside the disc of radius \(\frac32\epsilon\) around \(y_i\), because \(w\) is fixed, \(\int(g-g_i)=0\), and the complement of the disc is connected. By Proposition~\ref{prop:onelap}, applied to the real and the imaginary part, \(\EE_w[A_i\ee^{\ii tX(g-g_i)}]\to0\) as \(N\to\infty\) for each \(\epsilon\) and \(i\). So
\begin{align*}
 \EE_w\bigl[X(g)\ee^{\ii tX(g)}\bigr]&=\sum_i\EE_w\bigl[A_i\ee^{\ii tX(g)}(1-\ee^{-\ii tB_i})\bigr]+o_N(1)\\
 &=\ii t\,\EE_w\bigl[\ee^{\ii tX(g)}S_\epsilon\bigr]+O\Bigl(t^2\sum_i\EE_w|A_i|B_i^2\Bigr)+o_N(1).
\end{align*}
The error term is \(O(t^2\epsilon^2)\) by \eqref{eq:ABbounds}. The moments of \(X(g)\) are bounded. Let \(F\) be the characteristic function of a subsequential limit of \(X(g)\). It is differentiable, and by \eqref{eq:contact}, with \(\epsilon\to0\),
\begin{equation*}
 F'(t)=\ii\lim\EE_w\bigl[X(g)\ee^{\ii tX(g)}\bigr]=-t\,\sigma^2\Bigl(\int\varphi g\Bigr)F(t),\qquad F(0)=1 .
\end{equation*}
So \(X(g)\) converges to a centred Gaussian variable with variance \(\sigma^2\int g(-\Delta)^{-1}g\). Linear combinations of tests give the joint convergence.

\emph{Tightness.} Let \(\rho\) be a smooth radial probability density with small support, \(\rho_a(x)=a^{-2}\rho(x/a)\) for \(0<a\le1\), and \(u_a=(\rho_a-\rho_{2a})*X\). By \eqref{eq:Xmoments} with \(\ell=Ca\) and \(\|g\|_\infty\le Ca^{-2}\), \(\EE_w|u_a(x)|^2\le C\) for all \(x\), so \(\EE_w\|u_a\|_{L^2}^2\le C\). The Fourier transform \(\hat\rho(a\xi)-\hat\rho(2a\xi)\) is bounded away from zero for \(b\le a|\xi|\le2b\) with a suitable \(b>0\), because \(\hat\rho(\xi)=1-b_1|\xi|^2+O(|\xi|^4)\) with \(b_1>0\). So the expected sum of \(|\hat X(\xi)|^2\) over the frequencies with \(b/a\le|\xi|\le2b/a\) is bounded. Taking \(a=2^{-j}\) and summing with the weights \(|\xi|^{-2s}\) gives \(\EE_w\|X\|_{H^{-s}}^2\le C_s\) for every \(s>0\). The finitely many frequencies with \(|\xi|<b\) are covered by the bounds on \(X(g)\), and the constant mode of \(X\) is zero. The embedding of \(H^{-s/2}\) in \(H^{-s}\) is compact, so the laws are tight in \(H^{-s}\). The limits of \(X(g)\) identify every subsequential limit.
\end{proof}

\section{A trace bound from circuits}\label{sec:trace}

This section uses only input \inp R. It shows that a long torus is dominated by one eigenvalue of the transfer matrix. The constants do not depend on the size and not on the aspect ratio.

\subsection{Statement and twisted matrices}\label{ssec:tracestatement}

Let \(T_k\) be the block of the transfer matrix defined before Theorem~\ref{thm:spec}, and let \(T=\bigoplus_kT_k\), where \(|k|\le N/2\). For real \(\phi\) let \(T_k(\phi)\) be the matrix in which each configuration of horizontal arrows of a row gets the extra factor \(\ee^{\ii\phi(d-1/2)}\), where \(d=1\) if the arrow on one fixed edge of the row points to the right and \(d=0\) otherwise. The reflection of the heights in a horizontal line keeps the vertical arrows and the weights, reverses the horizontal arrows, and exchanges the two boundary rows. So \(T_k(\phi)\) is Hermitian, and \(T_k\) is real symmetric. By \eqref{eq:periods},
\begin{equation}\label{eq:twisttrace}
 \Tr T_k(\phi)^M=\sum_m\ee^{\ii\phi m}Z_{km}(N,M)\ge0\qquad(M\text{ even}).
\end{equation}
The entries of \(T_k(\phi)\) are bounded by those of \(T_k\). So its eigenvalues are at most \(\Lambda_k\) in absolute value. The matrix \(T_k\) has positive diagonal entries, and it connects two rows that differ by the exchange of two neighbouring arrows. So it is primitive. Its largest eigenvalue \(\Lambda_k\) is simple and has a positive unit eigenvector \(v_k\).

\begin{proposition}[One vacuum]\label{prop:trace}
There are \(C,b,N_0,T_0>0\), depending only on \(c\), such that for even \(N\ge N_0\) and even \(M\ge T_0N\)
\begin{equation}\label{eq:trace}
 1\le\Lambda_0^{-M}\Tr T_0^M\le\Lambda_0^{-M}\Tr T^M\le1+C\ee^{-bM/N}.
\end{equation}
In particular \(\Lambda_0\) is a simple eigenvalue of \(T\), and all other eigenvalues of \(T\) are smaller in absolute value. If \(\Pi_0\) is the orthogonal projection on \(v_0\), then in trace norm, for all integers \(l\ge T_0N+2\),
\begin{equation}\label{eq:tracenorm}
 \bigl\|(T/\Lambda_0)^l-\Pi_0\bigr\|_1\le C\ee^{-bl/N}.
\end{equation}
\end{proposition}

The proof compares two tori of height \(M\) with one torus of height \(2M\). If the two partition functions were equal, up to a small relative error, then \((\Tr T^M)^2\approx\Tr T^{2M}\), and this forces one dominant eigenvalue. We cut the two systems along horizontal circuits of open edges and reconnect the pieces.

\subsection{Periods modulo eight}\label{ssec:mod8}

The law \(\PP_4\) is the law of marked spins on the torus with the weights \eqref{eq:markweights}. Cuts factorize under \(\PP_4\). Positive association holds under \(\PP_8\). The next lemma relates the two laws.

\begin{lemma}\label{lem:mod8}
Fix \((\sigma,\omega)\) on the torus, where open edges have equal end spins. Under \(\PP_4(\,\cdot\mid\sigma,\omega)\) the odd spins are given by independent fair coins, one for each connected component of the complement of \(\omega\). Moreover there is an even integer \(L\ge0\), a function of \((\sigma,\omega)\), with the following property. If \(L=0\), then \(W=0\). If \(L>0\), there are a primitive \(\lambda\in\Z^2\) and independent fair signs \(\varepsilon_1,\dots,\varepsilon_L\) with
\begin{equation}\label{eq:Wsigns}
 W=2(\varepsilon_1+\dots+\varepsilon_L)\lambda .
\end{equation}
Consequently \(\PP_4(W\in(8\Z)^2\mid\sigma,\omega)\) is \(1\) if \(L=0\) and \(\frac12\) if \(L>0\). For every event \(E\) and every function \(F\ge0\) of \((\sigma,\omega)\)
\begin{equation}\label{eq:mod8}
 \tfrac12\EE_8[F\mid E]\le\EE_4[F\mid E]\le2\EE_8[F\mid E]
\end{equation}
if \(E\) is determined by \((\sigma,\omega)\) and has positive probability.
\end{lemma}

\begin{proof}
By \eqref{eq:markweights} the odd spins must be equal across closed edges and are otherwise free. This is the first statement.

Replace each even face by a small disc and each open edge by a thin band. Let \(\mathcal V\) be the union of the discs and bands. The components of \(\mathcal V\) correspond to the components of the graph \(\omega\), including isolated even faces. The components of the complement of \(\mathcal V\) correspond to the components of the complement of \(\omega\), each of which contains odd faces and the closed edges between them. The boundaries between the two kinds of regions are disjoint simple closed curves. Each of these curves runs between an even face and an adjacent odd face at every point.

Suppose first that all these curves are contractible. Remove the discs bounded by the outermost ones. What remains lies in one region, and this region contains closed paths in both directions of the torus. The height is constant along such paths, up to one unit. So \(W=0\), and we put \(L=0\).

Suppose now that some of the curves are not contractible. They are disjoint, so they are parallel. They cut the torus into annuli. After removing discs bounded by contractible curves, each annulus is contained in one region. The regions alternate, and in cyclic order they are \(E_1,O_1,E_2,O_2,\dots,E_n,O_n\) with \(E_i\subset\mathcal V\). The regions \(O_i\) are different components of the complement of \(\omega\). Let \(\sigma_i\) be the spin on \(E_i\) and \(s_i\) the spin on \(O_i\). The period of \(h\) along the curves is zero. A closed path that crosses each annulus once passes through the constant heights \(e_1,o_1,e_2,o_2,\dots\) with \(o_i-e_i=\sigma_is_i\) and \(e_{i+1}-o_i=-\sigma_{i+1}s_i\). So \(e_{i+1}-e_i\) is \(0\) if \(\sigma_i=\sigma_{i+1}\) and \(2\sigma_is_i\) if \(\sigma_{i+1}=-\sigma_i\). Let \(L\) be the number of \(i\) with \(\sigma_{i+1}\ne\sigma_i\), in cyclic order. It is even. The signs \(\sigma_is_i\) for these \(i\) are independent and fair. If \(L>0\), this gives \eqref{eq:Wsigns}. If \(L=0\), then \(W=0\).

For \(L>0\) the event \(W\in(8\Z)^2\) says that \(\varepsilon_1+\dots+\varepsilon_L\equiv0\) modulo \(4\). The sum is even, and changing \(\varepsilon_1\) changes it by two. So the event has probability \(\frac12\). With \(\pi=\PP_4(W\in(8\Z)^2\mid\sigma,\omega)\in\{\frac12,1\}\) we have \(\EE_8[F\mid E]=\EE_4[F\pi\mid E]/\EE_4[\pi\mid E]\), and \eqref{eq:mod8} follows.
\end{proof}

\subsection{Cuts}\label{ssec:cuts}

A \emph{cut} is a self-avoiding circuit \(U\) of \(\ev\) in the torus, or in a horizontal strip of it, that winds once in the horizontal direction. For a cut \(U\) let \([U]=\{U\subset\omega^+\}\). A cut in \(\omega^+\) will be called a plus cut. For two disjoint cuts \(U\) below \(V\) let \(\cK(U,V)\) be the sum over all marked spins on the closed region between \(U\) and \(V\), with \(U,V\subset\omega^+\), of the product of the weights \eqref{eq:markweights} of the vertices that are not on \(U\) or \(V\). A vertex on a cut is the midpoint of an open edge. It has weight one for all values of the two odd spins on its two sides. So under \(\PP_4\), given several plus cuts, the configurations in the regions between consecutive cuts are independent, and each has the total weight \(\cK\). By \eqref{eq:positive} all numbers \(\cK(U,V)\) are positive.

If a horizontal strip contains plus cuts, it contains a highest one and a lowest one. If a given plus cut \(V\) in the strip is not the highest one, there is another plus cut that is weakly above \(V\) and different from \(V\). This follows by taking the upper envelope with a competitor. So the event that \(V\) is the highest plus cut in the strip is the intersection of \([V]\) with an event that is determined by the spins and edges above \(V\). The lowest cut is determined from below in the same way.

A \emph{window} is a strip of height \(12N\). With heights measured from its lower side, its \emph{bottom band}, \emph{middle band} and \emph{top band} are the strips \((2N,3N)\), \((4N,5N)\) and \((8N,9N)\).

\begin{lemma}\label{lem:bandcut}
There is \(p_2\in(0,1)\), depending only on \(c\), such that for \(N\ge N_0\) and every band the following holds. Let \(E\) be an event of positive probability that is determined by the spins and edges that do not meet the band. Then \(\PP_8(\text{the band contains a plus cut}\mid E)\ge p_2\).
\end{lemma}

\begin{proof}
Let \(r=N/8\), and choose at most \(32\) points \(x_i\) on the middle line of the band with cyclic distances at most \(r/2\). The boxes \(Q_{2r}(x_i)\) lie in the band, and \(4r<\min(N,M)\). By \inp{R3} and \inp{R2}, with probability at least \(p^{32}\) there are circuits in \(\omega^+\) in all annuli \(Q_{2r}(x_i)\setminus Q_r(x_i)\). (Split \(E\) into lattice events.) The discs that they bound cover the middle line. The boundary of the union of the discs separates the middle line from the upper side of the band. It consists of edges in \(\omega^+\). A finite graph in an annulus that separates the two ends of the annulus contains a circuit that winds around it. This is a plus cut.
\end{proof}

\begin{lemma}[Gap weights]\label{lem:crossratio}
Let \(U_0,U_1\) be cuts in the bottom band of a window and \(V_0,V_1\) cuts in its top band. Then
\begin{equation}\label{eq:crossratio}
 C_0^{-1}\le\frac{\cK(U_0,V_0)\,\cK(U_1,V_1)}{\cK(U_0,V_1)\,\cK(U_1,V_0)}\le C_0,\qquad C_0=(128/p_2)^2 .
\end{equation}
\end{lemma}

\begin{proof}
The weights \(\cK\) do not depend on the height of the torus. So we may work on the torus of width \(N\) and height \(12N\) that consists of one window. Let \(H_1,H_2,S\) be fixed cuts, namely horizontal zigzag lines at heights near \(N\), \(10N\) and \(6N\). Let \(\nu=\PP_4(\,\cdot\mid[H_1]\cap[H_2])\) and \(\nu_8=\PP_8(\,\cdot\mid[H_1]\cap[H_2])\). Let \(U\) be a cut in the bottom band and \(V\) a cut in the top band. The events \([U],[V],[S]\) are increasing lattice events. If \(A\) and \(A'\) are intersections of such events, then \inp{R2} and two uses of \eqref{eq:mod8} give
\begin{equation}\label{eq:quarter}
 \nu([U]\mid A\cap A')\ge\tfrac12\nu_8([U]\mid A\cap A')\ge\tfrac12\nu_8([U]\mid A)\ge\tfrac14\nu([U]\mid A).
\end{equation}
Under \(\nu\) the cut \(S\) separates \(U\) from \(V\). So \(\nu([U]\mid[V]\cap[S])=\nu([U]\mid[S])\). With \eqref{eq:quarter} we get
\begin{equation*}
 \tfrac14\nu([U])\le\nu([U]\mid[V])\le4\,\nu([U]\mid[V]\cap[S])=4\,\nu([U]\mid[S]).
\end{equation*}
Next we compare \(\nu([U]\mid[S])\) with \(\nu([U])\). By Lemma~\ref{lem:bandcut} and \eqref{eq:mod8}, with \(\nu\)-probability at least \(p_2/2\) the middle band contains a plus cut. Let \(\gamma\) be the highest one. Given that it is \(\gamma\), the region below \(\gamma\) has the same law as given \([\gamma]\). The cut \(S\) is above \(\gamma\). So
\begin{equation*}
 \nu([U]\mid\text{the highest cut is }\gamma)=\nu([U]\mid[\gamma])=\nu([U]\mid[\gamma]\cap[S])\ge\tfrac14\nu([U]\mid[S]).
\end{equation*}
Averaging over \(\gamma\) gives \(\nu([U])\ge\frac{p_2}8\nu([U]\mid[S])\). Together,
\begin{equation*}
 \frac14\le\varrho(U,V):=\frac{\nu([U]\cap[V])}{\nu([U])\,\nu([V])}\le\frac{32}{p_2}.
\end{equation*}
By the factorization, \(\nu([U]\cap[V])\) is the product of \(\cK(U,V)\), a function of \(U\), a function of \(V\) and a constant. So the quotient in \eqref{eq:crossratio} does not change if \(\cK\) is replaced by \(\varrho\). This gives the bound with \(C_0=(4\cdot32/p_2)^2\).
\end{proof}

\subsection{Exchange of two sheets}\label{ssec:swap}

Let \(F(M)=2\sum_{k,m\text{ even}}Z_{km}(N,M)\). This is the total weight of the marked spins on the torus of height \(M\), because \(W\in(4\Z)^2\) means that \(k,m\) are even and because of the common sign of the spins. Let \(M\ge12N\) be even. System~0 consists of two independent marked spin configurations on two tori of height \(M\), which we call sheet \(0\) and sheet \(1\). Its total weight is \(F(M)^2\). System~1 is one marked spin configuration on a torus of height \(2M\). Its lower half is sheet \(0\), its upper half is sheet \(1\), and its total weight is \(F(2M)\).

Let \(J=\lfloor M/(12N)\rfloor\). In both systems put \(J\) consecutive windows in each sheet, at the same positions. We say that the position \(i\in\{1,\dots,J\}\) is \emph{good} if in both sheets the bottom band and the top band of the \(i\)-th window contain plus cuts. Let \(\cS\) be the random set of good positions. Let \(\mathsf W_0(\cS)\) and \(\mathsf W_1(\cS)\) be the total weights of the configurations with the set \(\cS\) in the two systems.

\begin{lemma}\label{lem:swap}
Let \(\varrho=(C_0-1)/(C_0+1)<1\). For every \(\cS\subset\{1,\dots,J\}\)
\begin{equation}\label{eq:swap}
 |\mathsf W_0(\cS)-\mathsf W_1(\cS)|\le\varrho^{|\cS|}\bigl(\mathsf W_0(\cS)+\mathsf W_1(\cS)\bigr).
\end{equation}
\end{lemma}

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=0.8]
 \newcommand{\sheet}[1]{%
  \draw[black!55] (#1,0) rectangle (#1+1.7,7.4);}
 \foreach \x in {0,2.6}{\sheet{\x}}
 \foreach \x/\a in {0/0,2.6/1}{
  \fill[pluscol!14] (\x,2.1) rectangle (\x+1.7,3.5);
  \fill[pluscol!14] (\x,5.0) rectangle (\x+1.7,6.4);
  \draw[pluscol,very thick,decorate,decoration={snake,amplitude=0.5mm,segment length=3.4mm}] (\x,2.1)--(\x+1.7,2.1);
  \draw[pluscol,very thick,decorate,decoration={snake,amplitude=0.6mm,segment length=4.1mm}] (\x,3.5)--(\x+1.7,3.5);
  \draw[pluscol,very thick,decorate,decoration={snake,amplitude=0.55mm,segment length=3.8mm}] (\x,5.0)--(\x+1.7,5.0);
  \draw[pluscol,very thick,decorate,decoration={snake,amplitude=0.45mm,segment length=3.0mm}] (\x,6.4)--(\x+1.7,6.4);
  \node at (\x+0.85,-0.42) {sheet \a};
 }
 \node[left] at (-0.05,2.1) {\(U_1\)};
 \node[left] at (-0.05,3.5) {\(V_1\)};
 \node[left] at (-0.05,5.0) {\(U_2\)};
 \node[left] at (-0.05,6.4) {\(V_2\)};
 \node at (0.85,2.8) {\(\cK\)}; \node at (3.45,2.8) {\(\cK\)};
 \node at (0.85,5.7) {\(\cK\)}; \node at (3.45,5.7) {\(\cK\)};
 \node[black!70] at (0.85,4.25) {\(L_1\)}; \node[black!70] at (3.45,4.25) {\(L_1\)};
 \node[black!70] at (0.85,6.9) {\(L_2\)}; \node[black!70] at (3.45,6.9) {\(L_2\)};
 \node[black!70] at (0.85,1.1) {\(L_2\)}; \node[black!70] at (3.45,1.1) {\(L_2\)};
 \begin{scope}[xshift=7.2cm]
  \draw[black!75,line width=1pt] (0.6,0)--(0.6,2.1) .. controls (0.6,2.8) and (2.6,2.8) .. (2.6,3.5) -- (2.6,7.4);
  \draw[black!75,line width=1pt] (2.6,0)--(2.6,2.1) .. controls (2.6,2.8) and (0.6,2.8) .. (0.6,3.5) -- (0.6,7.4);
  \draw[black!35] (-0.1,2.1)--(3.3,2.1) (-0.1,3.5)--(3.3,3.5) (-0.1,5.0)--(3.3,5.0) (-0.1,6.4)--(3.3,6.4);
  \node[right] at (3.35,2.8) {\(s_1=1\)}; \node[right] at (3.35,5.7) {\(s_2=0\)};
  \node at (1.6,-0.42) {one torus of height \(2M\)};
 \end{scope}
 \begin{scope}[xshift=12.9cm]
  \draw[black!75,line width=1pt] (0.6,0)--(0.6,2.1) .. controls (0.6,2.8) and (2.6,2.8) .. (2.6,3.5) -- (2.6,5.0) .. controls (2.6,5.7) and (0.6,5.7) .. (0.6,6.4)--(0.6,7.4);
  \draw[black!75,line width=1pt] (2.6,0)--(2.6,2.1) .. controls (2.6,2.8) and (0.6,2.8) .. (0.6,3.5) -- (0.6,5.0) .. controls (0.6,5.7) and (2.6,5.7) .. (2.6,6.4)--(2.6,7.4);
  \draw[black!35] (-0.1,2.1)--(3.3,2.1) (-0.1,3.5)--(3.3,3.5) (-0.1,5.0)--(3.3,5.0) (-0.1,6.4)--(3.3,6.4);
  \node[right] at (3.35,2.8) {\(s_1=1\)}; \node[right] at (3.35,5.7) {\(s_2=1\)};
  \node at (1.6,-0.42) {two tori of height \(M\)};
 \end{scope}
\end{tikzpicture}
\caption{The exchange in Lemma~\ref{lem:swap} with two good positions. Left: the cuts and the weights between them. Middle and right: the sheets are connected straight (\(s_i=0\)) or crossed (\(s_i=1\)) in each gap. Only the parity of the number of crossed gaps matters for the resulting torus.}
\label{fig:swap}
\end{figure}

\begin{proof}
For \(\cS=\emptyset\) there is nothing to prove. Let \(\cS=\{i_1<\dots<i_r\}\) with \(r\ge1\). For the \(i\)-th good position let \(U_i=(U_i^0,U_i^1)\) be the lowest plus cuts in the bottom bands on the two sheets, and let \(V_i=(V_i^0,V_i^1)\) be the highest plus cuts in the top bands. Let \(\mathsf t\) be the exchange of the two entries of a pair. For \(s\in\{0,1\}\) let
\begin{equation*}
 \cK_i^s=\cK_i^s(U_i,V_i)=\cK(U_i^0,V_i^{s})\,\cK(U_i^1,V_i^{1-s}).
\end{equation*}
For \(i<r\) let \(L_i(V_i,U_{i+1})\) be the sum over all pairs of marked spins on the two regions from \(V_i^a\) to \(U_{i+1}^a\), \(a=0,1\), with the following restrictions: \(V_i^a\) is the highest plus cut in its band, \(U_{i+1}^a\) is the lowest plus cut in its band, and all positions between the two good ones are not good. The last restriction concerns both sheets jointly. For a pair of cuts \(V,U\) let \(L_r(V,U)\) be the analogous sum over pairs of regions that start at \(V^a\) above the last good position, leave the sheet through its upper side, enter a sheet through its lower side, and end at \(U^a\) below the first good position. The restrictions are again the choice of the cuts and the failure of the positions after \(i_r\) and before \(i_1\). All these restrictions are symmetric in the two sheets, so
\begin{equation}\label{eq:Lsym}
 L_i(\mathsf tV,\mathsf tU)=L_i(V,U)\qquad(1\le i\le r).
\end{equation}
The highest and the lowest cuts are determined by the configuration outside the gap between \(U_i\) and \(V_i\). So the configuration in a gap is free, and
\begin{equation*}
 \mathsf W_0(\cS)=\sum_{U,V}\prod_{i=1}^r\cK_i^0\prod_{i<r}L_i(V_i,U_{i+1})\,L_r(V_r,U_1),\qquad
 \mathsf W_1(\cS)=\sum_{U,V}\prod_{i=1}^r\cK_i^0\prod_{i<r}L_i(V_i,U_{i+1})\,L_r(V_r,\mathsf tU_1).
\end{equation*}
In the second formula sheet \(0\) continues into sheet \(1\) and sheet \(1\) continues into sheet \(0\).

For \(s\in\{0,1\}^r\) we connect the two sheets in the \(i\)-th gap straight if \(s_i=0\) and crossed if \(s_i=1\), see Figure~\ref{fig:swap}. Let
\begin{equation*}
 \Sigma(s)=\sum_{U,V}\prod_{i=1}^r\cK_i^{s_i}(U_i,V_i)\prod_{i<r}L_i(V_i,U_{i+1})\,L_r(V_r,U_1).
\end{equation*}
Put \(q_1=0\) and \(q_{i+1}=q_i+s_i\) modulo two. In the sum we replace \(U_i\) by \(\mathsf t^{q_i}U_i\) and \(V_i\) by \(\mathsf t^{q_{i+1}}V_i\). Then \(\cK_i^{s_i}\) becomes \(\cK_i^0\). By \eqref{eq:Lsym} the factors \(L_i\) with \(i<r\) do not change, and the last factor becomes \(L_r(\mathsf t^{q_{r+1}}V_r,U_1)=L_r(V_r,\mathsf t^{q_{r+1}}U_1)\). So \(\Sigma(s)=\mathsf W_0(\cS)\) if \(s_1+\dots+s_r\) is even, and \(\Sigma(s)=\mathsf W_1(\cS)\) if it is odd. We add these identities over \(s\), once with the sign \((-1)^{s_1+\dots+s_r}\) and once without it:
\begin{align*}
 2^{r-1}\bigl(\mathsf W_0(\cS)-\mathsf W_1(\cS)\bigr)&=\sum_{U,V}\prod_{i=1}^r(\cK_i^0-\cK_i^1)\prod_{i<r}L_i(V_i,U_{i+1})\,L_r(V_r,U_1),\\
 2^{r-1}\bigl(\mathsf W_0(\cS)+\mathsf W_1(\cS)\bigr)&=\sum_{U,V}\prod_{i=1}^r(\cK_i^0+\cK_i^1)\prod_{i<r}L_i(V_i,U_{i+1})\,L_r(V_r,U_1).
\end{align*}
By Lemma~\ref{lem:crossratio} the quotient \(\cK_i^0/\cK_i^1\) is in \([C_0^{-1},C_0]\). So \(|\cK_i^0-\cK_i^1|\le\varrho(\cK_i^0+\cK_i^1)\), and \eqref{eq:swap} follows because all factors \(L_i\) are nonnegative.
\end{proof}

\begin{lemma}\label{lem:goodcount}
With \(\lambda_*=1-p_2^4(1-\varrho)<1\) we have
\begin{equation*}
 \sum_\cS\varrho^{|\cS|}\mathsf W_0(\cS)\le4\lambda_*^JF(M)^2,\qquad\sum_\cS\varrho^{|\cS|}\mathsf W_1(\cS)\le4\lambda_*^JF(2M).
\end{equation*}
\end{lemma}

\begin{proof}
Consider first the laws \(\PP_8\otimes\PP_8\) on two tori and \(\PP_8\) on the torus of height \(2M\). Look at the positions \(1,2,\dots,J\) successively, and for each position at its four bands. By Lemma~\ref{lem:bandcut}, given all bands seen before, the next band contains a plus cut with probability at least \(p_2\). So given the earlier positions, the next one is good with probability at least \(p_2^4\). Hence the expectation of \(\varrho^{|\cS|}\) is at most \(\lambda_*^J\). The variable \(\varrho^{|\cS|}\) is a function of \((\sigma,\omega)\). By \eqref{eq:mod8} the passage to \(\PP_4\) costs one factor \(2\) for each torus, whatever \(J\) is.
\end{proof}

\subsection{Proof of Proposition~\ref{prop:trace}}\label{ssec:traceproof}

\emph{Blocks with even \(k\).} Let \(F_b(M)=2\sum_{m\text{ even}}Z_{0m}(N,M)\). If \(\cS\ne\emptyset\), then every torus of the system contains a horizontal circuit of constant height. So its period in the horizontal direction is zero, that is \(k=0\). Hence the configurations with \(k\ne0\) on some torus all belong to \(\cS=\emptyset\), and
\begin{equation*}
 F(M)^2-F_b(M)^2\le\mathsf W_0(\emptyset)\le4\lambda_*^JF(M)^2,\qquad F(2M)-F_b(2M)\le\mathsf W_1(\emptyset)\le4\lambda_*^JF(2M).
\end{equation*}
By Lemmas~\ref{lem:swap} and \ref{lem:goodcount}, applied to the configurations with \(k=0\) in the case \(\cS\neq\emptyset\),
\begin{equation*}
 |F_b(M)^2-F_b(2M)|\le\sum_{\cS\ne\emptyset}\varrho^{|\cS|}(\mathsf W_0(\cS)+\mathsf W_1(\cS))+\mathsf W_0(\emptyset)+\mathsf W_1(\emptyset)\le4\lambda_*^J\bigl(F(M)^2+F(2M)\bigr).
\end{equation*}
If \(M/N\) is so large that \(4\lambda_*^J\le\frac14\), these inequalities give, with constants \(C,b\) that depend only on \(p_2\),
\begin{equation}\label{eq:Fratio}
 F(M)\le(1+C\ee^{-bM/N})F_b(M),\qquad F_b(M)^2\le(1+C\ee^{-bM/N})F_b(2M).
\end{equation}
By \eqref{eq:twisttrace}, \(F_b(M)=\Tr T_0^M+\Tr T_0(\pi)^M\). Both terms are sums of even powers of real numbers of absolute value at most \(\Lambda_0\). So \(F_b(2M)\le\Lambda_0^MF_b(M)\), and
\begin{equation}\label{eq:Fb}
 1\le\Lambda_0^{-M}\Tr T_0^M\le\Lambda_0^{-M}F_b(M)\le\frac{F_b(M)^2}{F_b(2M)}\le1+C\ee^{-bM/N}.
\end{equation}
In the same way \(F(M)=\sum_{k\text{ even}}(\Tr T_k^M+\Tr T_k(\pi)^M)\), and all terms are nonnegative. So
\begin{equation*}
 \sum_{k\ne0\text{ even}}\Tr T_k^M\le F(M)-F_b(M)\le C\ee^{-bM/N}F_b(M)\le C\ee^{-bM/N}\Lambda_0^M .
\end{equation*}

\emph{Blocks with odd \(k\).} Let \(E_M=\sum_{k\text{ even}}\Tr T_k^M\) and \(O_M=\sum_{k\text{ odd}}\Tr T_k^M\). A rotation by a right angle exchanges the periods and preserves the weights, so \(Z_{km}(N,M)=Z_{mk}(M,N)\). (Reflections and the reversal of all arrows show that \(Z_{km}\) is even in \(k\) and in \(m\).) Let \(T^{(M)}_m(\pi)\) be the twisted matrix at width \(M\). By \eqref{eq:twisttrace} at width \(M\) and height \(N\)
\begin{equation*}
 E_M-O_M=\sum_{k,m}(-1)^kZ_{km}(N,M)=\sum_m\Tr T_m^{(M)}(\pi)^N\ge0 .
\end{equation*}
So \(O_M\le E_M\le(1+C\ee^{-bM/N})\Lambda_0^M\). Choose a fixed integer \(D\) with \(E_L\le\frac32\Lambda_0^L\) for \(L=DN\). Reversal of all arrows shows that \(T_k\) and \(T_{-k}\) have the same eigenvalues. So each eigenvalue \(\lambda\) of a block with odd \(k\) satisfies \(2|\lambda|^L\le O_L\le\frac32\Lambda_0^L\). Hence for even \(M\ge L\)
\begin{equation*}
 O_M\Lambda_0^{-M}\le\Bigl(\tfrac34\Bigr)^{(M-L)/L}O_L\Lambda_0^{-L}\le\tfrac32\Bigl(\tfrac34\Bigr)^{(M-L)/L}.
\end{equation*}
This proves \eqref{eq:trace}.

\emph{The other statements.} Fix \(N\ge N_0\) and let \(M\to\infty\) in \eqref{eq:trace}. The trace \(\Tr T^M\) contains \(\Lambda_0^M\) at least once. So no other eigenvalue of \(T\) has absolute value \(\ge\Lambda_0\). For even \(l\) the trace norm in \eqref{eq:tracenorm} is the sum of \((|\lambda|/\Lambda_0)^l\) over the other eigenvalues, which is bounded by \eqref{eq:trace}. For odd \(l\) use the bound for \(l-1\). \qed

\section{The largest eigenvalues}\label{sec:bethe}

This section is independent of the previous ones. We expand \(\log\Lambda_k\) for fixed \(k\) up to order \(1/N\). The method is the classical one of \cite{dVW,DdV,DdV95}. One studies the difference between the counting function of the Bethe roots and the counting staircase. We give a complete proof because the known rigorous results do not contain the statement in the form we need. In particular the error term in \cite[Theorem~2, p.~4]{DKKMT} is larger than the terms in \eqref{eq:perron}, and \cite[Theorem~4.4]{Koz} does not include the balanced case.

\begin{proposition}[Largest eigenvalues]\label{prop:perron}
For each fixed \(k\in\Z\), as \(N\to\infty\) through even numbers,
\begin{equation}\label{eq:perron}
 \log\Lambda_k(N)=Nf+\frac{\pi/6-\theta k^2}N+o(1/N),
\end{equation}
where \(f\) is given by \eqref{eq:f} and \(\theta=\pi-\zeta\).
\end{proposition}

Reversal of all arrows shows \(\Lambda_k=\Lambda_{-k}\). So we take \(k\ge0\) and put \(n=N/2-k\), the number of up arrows. Recall \(c=2\cos(\zeta/2)\) and \(\Delta=-\cos\zeta\) with \(\zeta\in(0,\frac\pi3]\).

\subsection{Bethe roots}\label{ssec:roots}

For \(0<\zeta\le\frac\pi2\) and \(x\in\R\) let
\begin{equation}\label{eq:pF}
\begin{split}
 p_0(x)&=2\arctan\bigl(\tanh x\cot\tfrac\zeta2\bigr),\qquad\vartheta(x)=2\arctan(\tanh x\cot\zeta),\\
 \mathsf F(x)&=\frac1{2\pi}\Bigl(Np_0(x)-\sum_{j=1}^n\vartheta(x-\lambda_j)\Bigr).
\end{split}
\end{equation}
The last function depends on real numbers \(\lambda_1<\dots<\lambda_n\). We also need the model with unequal weights. For real \(|s|<\zeta/2\) let
\begin{equation*}
 a_s=\frac{\sin(\zeta/2+s)}{\sin(\zeta/2)},\qquad b_s=\frac{\sin(\zeta/2-s)}{\sin(\zeta/2)},\qquad c=2\cos\tfrac\zeta2 .
\end{equation*}
The value of \(\Delta\) does not depend on \(s\). Let \(\Lambda(s,\zeta)\) be the largest eigenvalue of the block with \(n\) up arrows for the weights \(a_s,b_s,c\). The matrix is primitive, so this eigenvalue is simple and real analytic in \((s,\zeta)\). For \(s=0\) it is \(\Lambda_k\).

\begin{lemma}\label{lem:roots}
Let \(1\le n\le N/2\) and \(0<\zeta\le\frac\pi2\). There are real \(\lambda_1<\dots<\lambda_n\) with \(\lambda_{n+1-j}=-\lambda_j\) and
\begin{equation}\label{eq:BAE}
 \mathsf F(\lambda_j)=j-\frac{n+1}2\qquad(1\le j\le n),
\end{equation}
such that the function \(Q(s)=\prod_{j=1}^n\sin(s-\ii\lambda_j)\) satisfies, for all real \(|s|<\zeta/2\),
\begin{equation}\label{eq:TQ}
 \Lambda(s,\zeta)\,Q(s)=(-1)^n\bigl\{a_s^N\,Q(s-\zeta)+b_s^N\,Q(s+\zeta)\bigr\}.
\end{equation}
\end{lemma}

\begin{proof}
\emph{Step 1. The angle \(\zeta=\frac\pi2\).} Here \(\vartheta=0\), and \eqref{eq:BAE} has the solution \(p_0(\lambda_j)=2\pi I_j/N\) with \(I_j=j-\frac{n+1}2\). It is real because \(|2\pi I_j/N|<\frac\pi2=p_0(+\infty)\). The derivative of the system \eqref{eq:BAE} in \((\lambda_j)\) is diagonal with positive entries. By the implicit function theorem there is an analytic solution for \(\zeta\) near \(\frac\pi2\). It is ordered, and by uniqueness it is symmetric. The coordinate Bethe ansatz, in the form \cite[(10)--(14), p.~7]{DKKMT}, gives the following. The vector \(\psi\) with the coordinates
\begin{equation*}
 \psi(x_1,\dots,x_n)=\sum_{\pi\in\mathfrak S_n}\sgn(\pi)\prod_j\ee^{\ii p_0(\lambda_{\pi(j)})x_j}\prod_{j<l}\sinh\bigl(\ii\zeta+\lambda_{\pi(l)}-\lambda_{\pi(j)}\bigr),\qquad1\le x_1<\dots<x_n\le N,
\end{equation*}
where \(x_j\) are the positions of the up arrows, satisfies the eigenvalue equation of the transfer matrix with the weights \(a_s,b_s,c\). The factor in this equation is the right side of \eqref{eq:TQ} divided by \(Q(s)\), if \(Q(s)\ne0\). At \(\zeta=\frac\pi2\) the last product is \(\prod_{j<l}\ii\cosh(\lambda_j-\lambda_l)\) for every \(\pi\). So \(\psi\) is a nonzero multiple of
\begin{equation*}
 \det\bigl(\ee^{2\pi\ii I_lx_j/N}\bigr)_{j,l}=\prod_{j<l}2\ii\sin\frac{\pi(x_l-x_j)}N .
\end{equation*}
All coordinates are nonzero and have the same phase. For \(\zeta\) near \(\frac\pi2\) the vector \(\psi\) is close to this one. So its scalar product with the positive left eigenvector for \(\Lambda(s,\zeta)\) is not zero, and the factor in the eigenvalue equation is \(\Lambda(s,\zeta)\). This proves \eqref{eq:TQ} for \(\zeta\) in an interval \((\frac\pi2-\varepsilon_0,\frac\pi2]\) and all \(|s|<\zeta/2\) with \(Q(s)\neq0\). The number \(\varepsilon_0\) does not depend on \(s\), because \(\psi\) does not. By continuity \eqref{eq:TQ} also holds where \(Q(s)=0\).

\emph{Step 2. An analytic family of solutions.} Let \(\mathcal P\) be the space spanned by \(\ee^{\ii(2j-n)s}\), \(0\le j\le n\). For fixed \(\zeta\) and each \(s=t\zeta\) with \(|t|<\frac12\), \eqref{eq:TQ} is one linear equation for \(Q\in\mathcal P\). Its coefficients are analytic in \(\zeta\). We call these equations the rows. For \(\zeta\) near \(\frac\pi2\) they have a common nonzero solution. So all \((n+1)\times(n+1)\) determinants of rows vanish near \(\frac\pi2\), hence for all \(\zeta\).

If \(\zeta/\pi\) is irrational, the space of common solutions has dimension one. To see this, let \(Q_1,Q_2\) be solutions and put \(\mathsf w(s)=Q_1(s)Q_2(s+\zeta)-Q_2(s)Q_1(s+\zeta)\). Eliminating \(\Lambda\) from the two equations gives \(b_s^N\mathsf w(s)=a_s^N\mathsf w(s-\zeta)\), first for real \(|s|<\zeta/2\) and then for all complex \(s\). At \(s=-\zeta/2\) we have \(a_s=0\) and \(b_s\ne0\). So \(\mathsf w\) has a zero of order at least \(N\) there. The frequencies \(\pm2n\) cancel in \(\mathsf w\). So \(\ee^{\ii(2n-2)s}\mathsf w(s)\) is a polynomial in \(\ee^{2\ii s}\) of degree at most \(2n-2<N\), and therefore \(\mathsf w=0\). Hence \(Q_1/Q_2\) has the period \(\zeta\). It also has the period \(\pi\). As \(\zeta/\pi\) is irrational, it is constant.

Choose \(n\) rows that are independent for one irrational \(\zeta/\pi\). Their minors of size \(n\), with signs, define a vector in \(\mathcal P\) that depends analytically on \(\zeta\), is not identically zero, and solves all rows, because all larger determinants vanish. Its zeros in \(\zeta\) are isolated. Near such a zero \(\zeta_0\) we divide by a power of \(\zeta-\zeta_0\). So there is a family of lines \([q(\zeta)]\) in \(\mathcal P\), \(0<\zeta\le\frac\pi2\), with local analytic nonzero representatives \(q(\zeta)\), that consist of common solutions. For irrational \(\zeta/\pi\) near \(\frac12\) the line is spanned by the function \(Q\) of Step~1. By continuity this is true for all \(\zeta\) near \(\frac\pi2\).

\emph{Step 3. The roots stay real, distinct and finite.} Let \((\zeta_*,\frac\pi2]\) be the largest interval on which there are continuous functions \(\lambda_1<\dots<\lambda_n\), symmetric, with \eqref{eq:BAE}, such that \(Q\in[q(\zeta)]\). Suppose that \(\zeta_*>0\). For fixed \(N,n\) and \(\zeta\) in a compact set, \(|\mathsf F'|\) is bounded by a constant that does not depend on the roots. As \(\mathsf F(\lambda_{j+1})-\mathsf F(\lambda_j)=1\), the distances of the roots are bounded below. Take a sequence \(\zeta\downarrow\zeta_*\) along which all roots have limits in \([-\infty,\infty]\). Suppose that exactly the \(m\ge1\) largest roots tend to \(+\infty\). We add \eqref{eq:BAE} over these roots. The terms \(\vartheta(\lambda_j-\lambda_i)\) with both roots in this group cancel, because \(\vartheta\) is odd. With \(p_0(+\infty)=\pi-\zeta\) and \(\vartheta(+\infty)=\pi-2\zeta\) we get at \(\zeta=\zeta_*\)
\begin{equation*}
 \frac m{2\pi}\bigl\{N(\pi-\zeta)-(n-m)(\pi-2\zeta)\bigr\}=\sum_{j=n-m+1}^n\Bigl(j-\frac{n+1}2\Bigr)=\frac{m(n-m)}2 .
\end{equation*}
This says \(N=2(n-m)\), which is impossible because \(n\le N/2\). By symmetry no root tends to \(-\infty\). So the limits are finite and distinct, they satisfy \eqref{eq:BAE}, and the function \(Q\) built from them belongs to \([q(\zeta_*)]\). The zeros of \(q(\zeta_*)\) are the points \(\ii\lambda_j\) modulo \(\pi\). So the limits do not depend on the sequence. These zeros are simple. Hence near \(\zeta_*\), on both sides, \(q(\zeta)\) has zeros that depend analytically on \(\zeta\). They are purely imaginary for \(\zeta>\zeta_*\), hence also for \(\zeta<\zeta_*\) near \(\zeta_*\). Symmetry and \eqref{eq:BAE} persist by analyticity. This contradicts the choice of \(\zeta_*\). So \(\zeta_*=0\).
\end{proof}

Put \(\ell(x)=\log|\sinh(x+\ii\zeta)/\sinh x|\), \(D=\mathsf F'(0)\), and \(\epsilon_n=1\) if \(n\) is odd, \(\epsilon_n=0\) if \(n\) is even.

\begin{lemma}\label{lem:logLambda}
\(\displaystyle\log\Lambda_k=\log2+\epsilon_n\log(\pi D\sin\zeta)+\sum_{\lambda_j\ne0}\ell(\lambda_j)\), and \(D>0\) if \(n\) is odd.
\end{lemma}

\begin{proof}
By symmetry of the roots \(Q(-s)=(-1)^nQ(s)\). Also \(|\sin(\zeta-\ii\lambda)|=|\sinh(\lambda+\ii\zeta)|\) and \(|\sin(\ii\lambda)|=|\sinh\lambda|\). Let \(n\) be even. Then no root is zero, and \eqref{eq:TQ} at \(s=0\) gives \(\Lambda_k=2Q(\zeta)/Q(0)\). Since \(\Lambda_k>0\), the formula follows.

Let \(n\) be odd. Then \(Q(0)=0\), and we differentiate \eqref{eq:TQ} at \(s=0\). Let \(G(s)=a_s^NQ(s-\zeta)\). As \(b_s=a_{-s}\) and \(Q\) is odd, the second term in \eqref{eq:TQ} is \(-G(-s)\), and it has the same derivative at \(0\) as \(G\). So \(\Lambda_kQ'(0)=-2G'(0)\). Moreover
\begin{equation*}
 \frac{G'(0)}{Q(-\zeta)}=N\cot\frac\zeta2+\sum_j\cot(-\zeta-\ii\lambda_j)=N\cot\frac\zeta2-\sum_j\frac{\sin2\zeta}{\cosh2\lambda_j-\cos2\zeta}=\pi\mathsf F'(0),
\end{equation*}
where the imaginary parts cancel by symmetry, and where we used \(p_0'(0)=2\cot\frac\zeta2\) and \(\vartheta'(x)=2\sin2\zeta/(\cosh2x-\cos2\zeta)\). So \(\Lambda_k=2\pi D\,Q(\zeta)/Q'(0)\). One factor of \(Q(\zeta)\) is \(\sin\zeta\), and \(Q'(0)\) is the product of \(\sin(-\ii\lambda_j)\) over the nonzero roots. The product of the quotients over pairs \(\pm\lambda_j\) is positive. So \(D>0\), and the formula follows.
\end{proof}

\subsection{The counting function}\label{ssec:counting}

From now on \(\zeta\in(0,\frac\pi3]\) and \(k\ge0\) are fixed and \(N\to\infty\). Error terms may depend on \(\zeta\) and \(k\). Let
\begin{equation*}
 \xi=\frac{p_0'}{2\pi},\qquad\mathsf K=\frac{\vartheta'}{2\pi},\qquad\rho(x)=\frac1{2\zeta\cosh(\pi x/\zeta)},\qquad \mathsf P(x)=\int_0^x\rho,\qquad a_B=\frac\pi\zeta .
\end{equation*}
With \(\hat g(t)=\int\ee^{\ii tx}g(x)\dd x\) one has \cite[Appendix~A.1, p.~41]{DKKMT}
\begin{equation}\label{eq:FTs}
\begin{aligned}
 \hat\xi&=\frac{\sinh((\pi-\zeta)t/2)}{\sinh(\pi t/2)},&\hat{\mathsf K}&=\frac{\sinh((\pi-2\zeta)t/2)}{\sinh(\pi t/2)},\\
 \hat\rho&=\frac1{2\cosh(\zeta t/2)}=\frac{\hat\xi}{1+\hat{\mathsf K}},\qquad&\hat\ell&=\frac{2\pi}t\sinh\frac{\zeta t}2\,\hat\xi .
\end{aligned}
\end{equation}
Let \(\mathsf R\) be the function with \(\hat{\mathsf R}=\hat{\mathsf K}/(1+\hat{\mathsf K})\). It is even, smooth, and it decays exponentially together with its derivatives, because \(\hat{\mathsf R}\) is analytic in a strip and decays exponentially. It is also nonnegative. Indeed
\begin{equation*}
 \hat{\mathsf R}(t)=\hat\rho(t)\,\frac{\sinh((\pi-2\zeta)t/2)}{\sinh((\pi-\zeta)t/2)},
\end{equation*}
and the second factor is, after a rescaling of \(t\), of the form \(\sinh((\pi-\beta)t/2)/\sinh(\pi t/2)\) with \(\beta=\pi\zeta/(\pi-\zeta)\in(0,\pi)\). This is the transform of the positive function \(\sin\beta/[\pi(\cosh2x-\cos\beta)]\). So
\begin{equation}\label{eq:Rnorm}
 \|\mathsf R\|_1=\hat{\mathsf R}(0)=\frac{\pi-2\zeta}{2(\pi-\zeta)}<\frac12,\qquad1-\hat{\mathsf R}(0)=\frac\pi{2(\pi-\zeta)} .
\end{equation}

Let \(\mu=\sum_j\delta_{\lambda_j}\), let \(B(x)=\#\{j:\lambda_j<x\}-\frac n2\), and let \(e=\mathsf F-B\). The function \(e\) is odd (up to its values at the roots). By \eqref{eq:BAE} it is \(-\frac12\) just to the right of a root and \(+\frac12\) just to the left of a root. As \(n=\frac N2-k\),
\begin{equation}\label{eq:einf}
 e(+\infty)=\frac{N(\pi-\zeta)-n(\pi-2\zeta)}{2\pi}-\frac n2=\frac{(\pi-\zeta)k}\pi=:r .
\end{equation}
We have \(\mathsf F'=N\xi-\mathsf K*\mu\) and \(e'=\mathsf F'-\mu\). So \(\mathsf F'+\mathsf K*\mathsf F'=N\xi+\mathsf K*e'\), and inversion of \(1+\mathsf K*\) gives
\begin{equation}\label{eq:Finv}
 \mathsf F=N\mathsf P+\mathsf R*e,\qquad\mu=N\rho\,\dd x-e'+\mathsf R'*e .
\end{equation}
The constant of integration vanishes because both sides are odd.

\begin{lemma}\label{lem:ebound}
\(\|e\|_\infty\le\max(\frac12,r)/(1-2\|\mathsf R\|_1)\). Hence \(\mathsf F^{(i)}=N\mathsf P^{(i)}+O_i(1)\) uniformly on \(\R\) for every \(i\ge0\).
\end{lemma}

\begin{proof}
Consider an interval between two consecutive roots, or beyond the last root. On it \(B\) is constant. By \eqref{eq:Finv} and because \(\mathsf P\) is increasing, \(\mathsf F(y)-\mathsf F(x)\ge-2\|\mathsf R\|_1\|e\|_\infty\) for \(x<y\). At the ends \(e\) takes the values \(-\frac12\) on the left and \(\frac12\) or \(r\) on the right. So \(|e|\le\max(\frac12,r)+2\|\mathsf R\|_1\|e\|_\infty\) on the interval. By oddness this holds everywhere. The second statement follows from \eqref{eq:Finv}.
\end{proof}

Let \(X_N=\log N/(2a_B)\). For \(|x|\le X_N+1\) we have \(N\rho(x)\ge c_\zeta\sqrt N\). By Lemma~\ref{lem:ebound}, \(\mathsf F'>0\) there for large \(N\), and every subinterval of length one contains roots. So each \(x\in[-X_N,X_N]\) lies between two consecutive roots in the region where \(\mathsf F\) is strictly increasing. The numbers \(\mathsf F(\lambda_j)\) are integers if \(n\) is odd and half-integers if \(n\) is even. So for almost all \(|x|\le X_N\)
\begin{equation}\label{eq:saw}
 e(x)=S(\mathsf F(x)),\qquad S(u)=\begin{cases}u-\lfloor u+\frac12\rfloor&(n\text{ even}),\\u-\lfloor u\rfloor-\frac12&(n\text{ odd}).\end{cases}
\end{equation}
Let \(S^{(-1)}\) be the continuous periodic primitive of \(S\) with mean zero, and \(S^{(-2)}\) the periodic primitive of \(S^{(-1)}\) with mean zero. Then
\begin{equation}\label{eq:J0}
 S^{(-1)}(0)=-\frac1{24}+\frac{\epsilon_n}8 .
\end{equation}
Integration by parts with \(e=(S^{(-1)}(\mathsf F))'/\mathsf F'\) shows that \(\int e\varphi=O_\varphi(1/N)\) for \(\varphi\in C_c^1(\R)\). As \(e\) is bounded, \(e\to0\) weakly-\(*\) in \(L^\infty(\R)\).

\begin{lemma}[Half-line identity]\label{lem:halfline}
\(\displaystyle N\int_0^\infty e\,\rho\,\dd x=\frac{(\pi-\zeta)k^2}{4\pi}-\frac{\epsilon_n}8+o(1)\).
\end{lemma}

\begin{proof}
Between roots \(e'=\mathsf F'\). So \(e\mathsf F'\) has the primitive \(e^2/2\) there. The function \(e^2\) is continuous across the roots, because \(e\) jumps from \(\frac12\) to \(-\frac12\). At \(0+\) we have \(e^2=\epsilon_n/4\), and at \(+\infty\) we have \(e^2=r^2\). With \eqref{eq:Finv}
\begin{equation}\label{eq:halfline1}
 \frac{r^2}2-\frac{\epsilon_n}8=\int_0^\infty e\mathsf F'\dd x=N\int_0^\infty e\rho\,\dd x+\int_0^\infty e\,(\mathsf R'*e)\,\dd x .
\end{equation}
The last integral converges absolutely, because \(\mathsf R'*e=\mathsf F'-N\rho\) is integrable. We integrate first over \(0<x<A\) and split the inner variable \(y\) into three parts. The part \(0<y<A\) gives zero, because \(\mathsf R'\) is odd. In the part \(y>A\), as \(A\to\infty\) for fixed \(N\), both values of \(e\) tend to \(r\), and we get
\begin{equation*}
 r^2\int_0^\infty\!\!\int_0^\infty\mathsf R'(-u-v)\,\dd u\,\dd v=-r^2\int_0^\infty w\,\mathsf R'(w)\,\dd w=r^2\int_0^\infty\mathsf R=\frac{r^2}2\hat{\mathsf R}(0).
\end{equation*}
In the part \(y<0\) the kernel \(\mathsf R'(x-y)\) is integrable over \(\{x>0>y\}\). It can be approximated in \(L^1\) by finite sums of products \(\varphi_1(x)\varphi_2(y)\). As \(e\) is bounded and tends to \(0\) weakly-\(*\), this part tends to \(0\) as \(N\to\infty\). So \(N\int_0^\infty e\rho=\frac{r^2}2(1-\hat{\mathsf R}(0))-\frac{\epsilon_n}8+o(1)\), and \eqref{eq:Rnorm} and \eqref{eq:einf} give the claim.
\end{proof}

The lemma uses \(e\) also beyond the largest root, where \eqref{eq:saw} fails. No information about the position of the largest root is needed.

\subsection{Proof of Proposition~\ref{prop:perron}}\label{ssec:perronproof}

Let \(g=\ell-\mathsf R*\ell\). By \eqref{eq:FTs}, \(\hat g=\hat\ell/(1+\hat{\mathsf K})=\frac\pi t\tanh\frac{\zeta t}2\). For \(\zeta=\frac\pi2\) we have \(\mathsf R=0\) and \(g(x)=\ell(x)=\log|\coth x|\). A rescaling gives for all \(\zeta\)
\begin{equation*}
 g(x)=\log\bigl|\coth(a_Bx/2)\bigr|,\qquad g'(x)=-\frac{a_B}{\sinh(a_Bx)}=-2\pi\rho(x)+\mathsf h(x)\qquad(x>0),
\end{equation*}
with \(\mathsf h(x)=\frac{a_B}{\cosh(a_Bx)}-\frac{a_B}{\sinh(a_Bx)}\).
Near zero \(\mathsf h(x)=-\frac1x+2\pi\rho(0)+O(x)\), where the last two terms form a smooth function on \([0,\infty)\). For \(x\ge1\) the function \(\mathsf h\) and its derivatives are \(O(\ee^{-3a_Bx})\).

\emph{Step 1. An exact formula.} We claim that
\begin{equation}\label{eq:exactlog}
 \log\Lambda_k-Nf=\log2-4\pi\int_0^\infty e\rho\,\dd x+\lim_{\epsilon\downarrow0}\Bigl[\epsilon_n\log(\pi D\epsilon)+2\int_\epsilon^\infty e\,\mathsf h\,\dd x\Bigr].
\end{equation}
Fix \(N\) and let \(\epsilon\) be small. The sum over the nonzero roots in Lemma~\ref{lem:logLambda} is \(\int_{|x|>\epsilon}\ell\,\dd\mu\), and we insert \eqref{eq:Finv}. The first term gives \(N\int\ell\rho=Nf\) in the limit \(\epsilon\to0\). The second term gives \(-\int_{|x|>\epsilon}\ell e'=2\ell(\epsilon)e(\epsilon)+2\int_\epsilon^\infty\ell'e\). The third term gives \(\int\ell(\mathsf R'*e)=-2\int_0^\infty(\mathsf R*\ell)'e\), because \(\mathsf R'\) is odd. If \(n\) is odd, then \(e(\epsilon)\to-\frac12\) and \(\ell(\epsilon)=\log(\sin\zeta/\epsilon)+o(1)\), so \(2\ell(\epsilon)e(\epsilon)=-\log(\sin\zeta/\epsilon)+o(1)\). If \(n\) is even, then \(e(\epsilon)=O(\epsilon)\) and this term vanishes in the limit. Together with the term \(\epsilon_n\log(\pi D\sin\zeta)\) and with \(\ell'-(\mathsf R*\ell)'=g'=-2\pi\rho+\mathsf h\) this is \eqref{eq:exactlog}.

By Lemma~\ref{lem:halfline} the second term in \eqref{eq:exactlog} is
\begin{equation}\label{eq:term2}
 -4\pi\int_0^\infty e\rho\,\dd x=-\frac{(\pi-\zeta)k^2}N+\frac{\pi\epsilon_n}{2N}+o(1/N).
\end{equation}

\emph{Step 2. The singular part.} Let \(\chi\) be a smooth cutoff on \([0,\infty)\) with \(\chi=1\) on \([0,1]\) and \(\chi=0\) on \([2,\infty)\). On \([0,2]\) we write \(\mathsf F(x)=Nx\,u_N(x)\). By Lemma~\ref{lem:ebound} the function \(u_N\) is even and bounded below by a positive constant, and its derivatives are bounded uniformly in \(N\). So
\begin{equation*}
 b_N=\mathsf h+\chi\,\mathsf F'/\mathsf F
\end{equation*}
is bounded in \(C^2([0,2])\) uniformly in \(N\), with \(b_N(0)=2\pi\rho(0)\). For \(x\ge2\) we have \(b_N=\mathsf h\). With \eqref{eq:saw} and the substitution \(u=\mathsf F(x)\),
\begin{equation}\label{eq:singpart}
 \int_\epsilon^2e\,\chi\,\frac{\mathsf F'}{\mathsf F}\,\dd x=\int_{\mathsf F(\epsilon)}^\infty\frac{S(u)}u\,\dd u-\int_0^\infty S(u)\psi(u)\,\dd u,
\end{equation}
where \(\psi(u)=(1-\chi(\mathsf F^{-1}(u)))/u\) for \(u\le\mathsf F(2)\) and \(\psi(u)=1/u\) for larger \(u\). The function \(\psi\) vanishes for \(u\le c_\zeta N\). Each derivative in \(u\) gains a factor \(1/N\), so \(\int|\psi''|=O(N^{-2})\). Two integrations by parts with \(S^{(-1)}\) and \(S^{(-2)}\) show that the last integral in \eqref{eq:singpart} is \(O(N^{-2})\). The remaining integrals are elementary:
\begin{equation}\label{eq:Sint}
 \int_0^\infty\frac{S(u)}u\,\dd u=\tfrac12\log2\ \ (n\text{ even}),\qquad\int_\eta^\infty\frac{S(u)}u\,\dd u=\tfrac12\log(2\pi\eta)+o(1)\ \ (n\text{ odd},\ \eta\downarrow0).
\end{equation}
Indeed, for integers \(m\) the integrals up to \(m\) are
\begin{equation*}
 m-m\log m+\sum_{j=1}^m\log(j-\tfrac12)\qquad\text{and}\qquad m-\eta-(m-\tfrac12)\log m+\log((m-1)!)+\tfrac12\log\eta ,
\end{equation*}
and Stirling's formula with \(\prod_{j=1}^m(j-\frac12)=(2m)!/(4^mm!)\) gives \eqref{eq:Sint}. For odd \(n\) we have \(\mathsf F(\epsilon)/(D\epsilon)\to1\). Since \(2\int_\epsilon^\infty e\mathsf h=2\int_\epsilon^\infty eb_N-2\int_\epsilon^2e\chi\mathsf F'/\mathsf F\), we get in both cases
\begin{equation}\label{eq:cancel}
 \log2+\lim_{\epsilon\downarrow0}\Bigl[\epsilon_n\log(\pi D\epsilon)+2\int_\epsilon^\infty e\mathsf h\,\dd x\Bigr]=2\int_0^\infty e\,b_N\,\dd x+O(N^{-2}).
\end{equation}
For even \(n\) the terms \(\log2\) cancel. For odd \(n\) we have \(\log2+\log(\pi D\epsilon)-\log(2\pi\mathsf F(\epsilon))\to0\).

\emph{Step 3. The regular part.} We claim that
\begin{equation}\label{eq:regpart}
 2\int_0^\infty e\,b_N\,\dd x=\frac1N\Bigl(\frac\pi6-\frac{\pi\epsilon_n}2\Bigr)+o(1/N).
\end{equation}
The part \(x>X_N\) is \(O(\ee^{-3a_BX_N})=O(N^{-3/2})\). On \([0,X_N]\) we use \eqref{eq:saw} and integrate by parts:
\begin{equation*}
 \int_0^{X_N}e\,b_N\,\dd x=\Bigl[S^{(-1)}(\mathsf F)\frac{b_N}{\mathsf F'}\Bigr]_0^{X_N}-\int_0^{X_N}S^{(-1)}(\mathsf F)\Bigl(\frac{b_N}{\mathsf F'}\Bigr)'\dd x .
\end{equation*}
On \([0,X_N]\) we have \(\mathsf F'\ge\frac12N\rho\) and \(\mathsf F'',\mathsf F'''=O(N\rho)\), by Lemma~\ref{lem:ebound} and \(N\rho\ge c_\zeta\sqrt N\). Also \(b_N\) and its first two derivatives are \(O(\rho^3)\). So \(b_N/\mathsf F'\) and its first two derivatives are \(O(\rho^2/N)\). The boundary term at \(X_N\) is \(O(N^{-2})\). In the last integral we integrate by parts once more with \(S^{(-2)}\). The new factor \((b_N/\mathsf F')'/\mathsf F'\) and its derivative are \(O(\rho/N^2)\), so the integral is \(O(N^{-2})\). The boundary term at \(0\) is \(-S^{(-1)}(0)\,2\pi\rho(0)/D\), and \(D=N\rho(0)+O(1)\). With \eqref{eq:J0} this gives \eqref{eq:regpart}.

We add \eqref{eq:term2} and \eqref{eq:regpart}. The terms with \(\epsilon_n\) cancel, and \eqref{eq:perron} follows because \(\pi-\zeta=\theta\). \qed

\begin{remark}
Lemma~\ref{lem:roots} says nothing about other solutions of the Bethe equations or about completeness of the Bethe ansatz. It is used only for the largest eigenvalue in each block.
\end{remark}

\section{Sewing}\label{sec:sewing}

In this section \(N\) and \(M\) are even. We prove Theorem~\ref{thm:sew}. The proof uses four facts.
\begin{itemize}
\item The periods are tight (Proposition~\ref{prop:periods}).
\item The field in a sector of positive limiting probability is Gaussian with the constant \(2/\theta'\) (Proposition~\ref{prop:sector}).
\item The largest eigenvalues satisfy \eqref{eq:perron}, with the constant \(\theta\).
\item A long torus has one vacuum (Proposition~\ref{prop:trace}).
\end{itemize}
The first and the last fact rest on circuit estimates with a constant that does not depend on the aspect ratio. The constants \(\theta\) and \(\theta'\) are not assumed to be equal.

We use the functions \(O(t)\) and \(g_t(v)\) of Table~\ref{tab:notation}, and
\begin{equation}\label{eq:Dt}
 D(t)=\ee^{\pi t/6}g_t(0)\,O(t)=\sqrt{\frac{\theta'}{\pi t}}\ \frac1{\eta(\ii t)^2}=D(1/t)\qquad(t>0).
\end{equation}
The last equality is the relation \(\eta(\ii/t)=\sqrt t\,\eta(\ii t)\). The constant \(\theta'\) enters \(D\) only as a prefactor. Recall from Section~\ref{sec:trace} that
\begin{equation}\label{eq:symm}
 Z_{km}(N,M)=Z_{mk}(M,N),\qquad Z_{km}=Z_{-k,m}=Z_{k,-m},\qquad\Tr T_k^M=\sum_mZ_{km}(N,M).
\end{equation}

\subsection{Limits along a subsequence}\label{ssec:joint}

\begin{lemma}\label{lem:joint}
\textup{(a)} \(\ee^{-fNM}Z_{N,M}\) is bounded for \(N,M\to\infty\) with \(M/N\) in a compact subset of \((0,\infty)\).

\textup{(b)} Every sequence of even numbers \(n\to\infty\) has a subsequence along which, for all \(k,m\in\Z\) and all \(x,y>0\), the limit
\begin{equation*}
 W_{km}(x,y)=\lim\ee^{-fNM}Z_{km}(N,M),\qquad N/n\to x,\quad M/n\to y,
\end{equation*}
exists and is the same for all choices of such even \(N,M\). The functions \(W_{km}\) are continuous, even in \(k\) and in \(m\), and \(W_{km}(x,y)=W_{mk}(y,x)\).

\textup{(c)} \(\sum_{k,m}W_{km}(x,y)=\lim\ee^{-fNM}Z_{N,M}\), and \(\sum_mW_{km}(x,xt)=\ee^{\pi t/6-\theta tk^2}\lim\Lambda_k^{-M}\Tr T_k^M\).
\end{lemma}

\begin{proof}
(a) Let \(M/N\to t\). If \(t>T_0\), then \eqref{eq:trace} and \eqref{eq:perron} with \(k=0\) bound \(\ee^{-fNM}Z_{N,M}\) by \((1+C)\ee^{\pi t/6}(1+o(1))\). If \(t<1/T_0\), use \(Z_{N,M}=Z_{M,N}\), whose aspect ratio tends to \(1/t>T_0\). For general \(t\) choose \(t''<\min(t,1/T_0)\) and even \(M''\) with \(M''/N\to t''\). All eigenvalues of \(T\) are at most \(\Lambda_0\) in absolute value. So \(\Lambda_0^{-M}\Tr T^M\) does not increase in even \(M\), and it is at most \(\Lambda_0^{-M''}\Tr T^{M''}\). This is bounded by the previous case and \eqref{eq:perron}. A sequence with aspect ratios in a compact set has convergent subsequences, so the bound is uniform.

(b) Let \(z_i(\phi)\) be the eigenvalues of \(T_k(\phi)\) divided by \(\Lambda_k\). Then \(|z_i(\phi)|\le1\), and by \eqref{eq:twisttrace}
\begin{equation*}
 Z_{km}(N,M)=\Lambda_k^M\int_{-\pi}^\pi\ee^{-\ii\phi m}\sum_iz_i(\phi)^M\,\frac{\dd\phi}{2\pi}.
\end{equation*}
Let \(M<M'\) be even, and let \(l\) be even with \(M/3\le l\le M/2\). For \(0<z<1\) we have \(z^M-z^{M'}\le(M'-M)z^lz^{M-l}|\log z|\) and \(\sup_zz^a|\log z|=1/(\ee a)\). So
\begin{equation*}
 \sum_i\bigl|z_i(\phi)^M-z_i(\phi)^{M'}\bigr|\le\frac{2(M'-M)}{\ee M}\sum_iz_i(\phi)^l,\qquad\sum_iz_i(\phi)^l\le\Lambda_k^{-l}\Tr T_k^l .
\end{equation*}
The second bound holds because the entries of \(T_k(\phi)\) are bounded by those of \(T_k\). By (a) and \eqref{eq:perron} the right side is bounded, uniformly in \(\phi\), if \(M/N\) is in a compact set. Moreover \(\ee^{-fNM}\Lambda_k^M=\exp[(\pi/6-\theta k^2)M/N+o(1)]\). So \(\ee^{-fNM}Z_{km}(N,M)\) is Lipschitz continuous in \(M/n\) up to an error \(o(1)\), locally uniformly in \((N/n,M/n)\). By the first relation in \eqref{eq:symm}, and by the same argument for the block \(m\) at width \(M\), this also holds in \(N/n\). Now (b) follows from (a) and a diagonal argument over \((k,m)\) and over a countable dense set of \((x,y)\).

(c) By (a) and Proposition~\ref{prop:periods}, the sums of \(\ee^{-fNM}Z_{km}\) over \(|k|+|m|>K\) are small uniformly in the size if \(K\) is large. The second formula also uses \eqref{eq:perron}.
\end{proof}

From now on we fix such a subsequence, and we put, with \(t=y/x\),
\begin{equation}\label{eq:Cdef}
 C_{km}(x,y)=\frac{W_{km}(x,y)}{D(t)\,\ee^{-\theta tk^2-\theta'm^2/t}},\qquad H(x,y)=C_{00}(x,y).
\end{equation}
Here \(\theta\) stands with \(k^2\) and \(\theta'\) with \(m^2\). If \(N/n\to x\) and \(M/N\to t\), then \eqref{eq:perron} and \eqref{eq:Dt} give
\begin{equation}\label{eq:Cweight}
 \Lambda_k^{-M}Z_{km}(N,M)\longrightarrow\frac{W_{km}(x,xt)}{\ee^{\pi t/6-\theta tk^2}}=g_t(m)\,O(t)\,C_{km}(x,xt).
\end{equation}
As \(D(t)=D(1/t)\), the relation \(W_{km}(x,y)=W_{mk}(y,x)\) becomes
\begin{equation}\label{eq:rotation}
 C_{km}(x,y)=C_{mk}(y,x)\,\exp\bigl[(\theta-\theta')(tk^2-m^2/t)\bigr],\qquad t=y/x .
\end{equation}
In particular
\begin{equation}\label{eq:rotation2}
 H(x,y)=H(y,x),\qquad C_{0m}(x,y)=\ee^{-(\theta-\theta')m^2x/y}\,C_{m0}(y,x).
\end{equation}

\subsection{Cutting along horizontal lines}\label{ssec:gram}

\begin{lemma}[Gram matrices]\label{lem:gram}
Fix \(x>0\) and \(k\in\Z\). For finitely many \(s_i>0\), \(j_i\in\Z\) and \(c_i\in\C\)
\begin{equation}\label{eq:gram}
 \sum_{i,i'}c_i\overline{c_{i'}}\ C_{k,\,j_i-j_{i'}}\bigl(x,x(s_i+s_{i'})\bigr)\ge0 .
\end{equation}
\end{lemma}

\begin{proof}
\emph{Cylinders.} Let \(N/n\to x\), and let \(l_i\) be even with \(l_i/N\to s_i\). A configuration on the cylinder of height \(l_i\) consists of \(l_i\) rows of vertices, with a row \(\xi\) of vertical arrows at the bottom and a row \(\xi'\) at the top. Both rows have \(N/2-k\) up arrows. Let \(F_i\) be a bounded function of the configuration, which depends on the heights only through their differences. Let \(B_i(\xi,\xi')\) be \(\Lambda_k^{-l_i}\) times the sum of the weights times \(F_i\) over the configurations with the boundary rows \(\xi,\xi'\). Then
\begin{equation}\label{eq:gram0}
 \sum_{i,i'}c_i\overline{c_{i'}}\sum_{\xi,\xi'}B_i(\xi,\xi')B_{i'}(\xi,\xi')=\sum_{\xi,\xi'}\Bigl|\sum_ic_iB_i(\xi,\xi')\Bigr|^2\ge0 .
\end{equation}
Reflect the heights of the second cylinder in a horizontal line. This preserves the weights and exchanges its two boundary rows. So the two cylinders together form a torus of height \(M=l_i+l_{i'}\). The first cylinder is its lower part and the reflected second one is its upper part. Hence the \((i,i')\) term in \eqref{eq:gram0} without the coefficients is
\begin{equation}\label{eq:gram1}
 \sum_m\Lambda_k^{-M}Z_{km}(N,M)\ \EE_{2(k,m)}\bigl[F_i(\text{lower part})\,F_{i'}(\text{reflected upper part})\bigr].
\end{equation}

\emph{The limit field at two cuts.} Put \(s=s_i\), \(r=s_{i'}\), \(t=s+r\). We use the coordinates \((x_1,x_2)\in[0,1)\times[0,t)\) of \(\TT_t\), and \(u=\frac12h-kx_1\). In the sector \((k,m)\) the function \(u\) is periodic in \(x_1\) and increases by \(m\) if \(x_2\) increases by \(t\). If the sector has a positive limiting probability, then by Proposition~\ref{prop:sector} the function \(u-mx_2/t\) converges, modulo constants, to a Gaussian field \(\Psi\) on \(\TT_t\) with covariance \(\frac1{2\theta'}(-\Delta)^{-1}\).

Let \(\bar\Psi(x_2)=\int_0^1\Psi(x_1,x_2)\,\dd x_1\). Its covariance is \(\frac1{2\theta'}(-\partial_2^2)^{-1}\) on the circle of length \(t\), off constants. So the change \(v\) of the mean \(\int_0^1u\,\dd x_1\) from \(x_2=0\) to \(x_2=s\) is a Gaussian variable with mean \(ms/t\) and variance \(\frac1{2\theta'}\frac{sr}t\). Its density is
\begin{equation}\label{eq:bridge}
 \frac{g_s(v)\,g_r(v-m)}{g_t(m)} .
\end{equation}
The change of the mean over the reflected upper part is \(v-m\).

Let \(b\ge0\). For \(1\le j\le b\) let \(\omega=2\pi j\) and consider the two coordinates of \(u(\cdot,x_2)\) with respect to \(\sqrt2\cos(\omega x_1)\) and \(\sqrt2\sin(\omega x_1)\). They are independent for different functions, independent of \(\bar\Psi\), and each has the covariance \(\frac1{2\theta'}(-\partial_2^2+\omega^2)^{-1}\) on the circle, that is
\begin{equation}\label{eq:modecov}
 \frac{\ee^{-\omega|x_2|}+\ee^{-\omega(t-|x_2|)}}{4\theta'\omega\,(1-\ee^{-\omega t})}\qquad(|x_2|\le t).
\end{equation}
Let \(\gamma_\omega\) be the centred Gaussian law with variance \(1/(4\theta'\omega)\). For \(s>0\) let \(\mathsf k_s^\omega(\alpha,\alpha')\) be the density with respect to \(\gamma_\omega(\dd\alpha')\) of the Gaussian law with mean \(\ee^{-\omega s}\alpha\) and variance \((1-\ee^{-2\omega s})/(4\theta'\omega)\). It is continuous, positive and symmetric. We claim that the values \((\alpha,\alpha')\) of one coordinate at \(x_2=0\) and \(x_2=s\) have the law
\begin{equation}\label{eq:mehler}
 (1-\ee^{-\omega t})\ \mathsf k_s^\omega(\alpha,\alpha')\ \mathsf k_r^\omega(\alpha,\alpha')\ \gamma_\omega(\dd\alpha)\gamma_\omega(\dd\alpha') .
\end{equation}
To see this, scale so that \(4\theta'\omega=1\), and let \(q=\ee^{-\omega s}\), \(q'=\ee^{-\omega r}\). The logarithm of the density with respect to the Lebesgue measure is, up to a constant, \(-\frac12\) times the quadratic form with the matrix
\begin{equation*}
 \frac1{1-q^2}\begin{pmatrix}1&-q\\-q&1\end{pmatrix}+\frac1{1-q'^2}\begin{pmatrix}1&-q'\\-q'&1\end{pmatrix}-\begin{pmatrix}1&0\\0&1\end{pmatrix}
 =\frac{1-qq'}{(1-q^2)(1-q'^2)}\begin{pmatrix}1+qq'&-(q+q')\\-(q+q')&1+qq'\end{pmatrix}.
\end{equation*}
Its inverse is \(\frac1{1-qq'}\bigl(\begin{smallmatrix}1+qq'&q+q'\\q+q'&1+qq'\end{smallmatrix}\bigr)\), because \((1+qq')^2-(q+q')^2=(1-q^2)(1-q'^2)\). This agrees with \eqref{eq:modecov}. The composition rule of the transition densities gives the total mass \(\int\mathsf k_t^\omega(\alpha,\alpha)\,\gamma_\omega(\dd\alpha)=(1-\ee^{-\omega t})^{-1}\), so the normalization is right.

Let \(\alpha=(\alpha_1,\dots,\alpha_{2b})\) and \(\alpha'\) be the vectors of all these coordinates at the two cuts, \(\gamma\) the product of the laws \(\gamma_\omega\), and \(\mathsf k_s\) the product of the \(\mathsf k_s^\omega\). By \eqref{eq:mehler} the vector \((\alpha,\alpha')\) has the density \(\mathsf k_s\mathsf k_r/O_b(t)\) with respect to \(\gamma\otimes\gamma\), where \(O_b(t)=\prod_{j\le b}(1-\ee^{-2\pi jt})^{-2}\).

\emph{The tests.} Let \(\psi\ge0\) be continuous with support in \((-\frac13,\frac13)\) and \(\int\psi^2=1\). Let \(\chi\ge0\) be continuous with compact support and \(\int\chi^2\dd\gamma=1\). Put
\begin{equation}\label{eq:tests}
 F_i(v,\alpha,\alpha')=\frac{\psi(v-j_i)}{g_{s_i}(v)}\ \frac{\chi(\alpha)\chi(\alpha')}{\mathsf k_{s_i}(\alpha,\alpha')} .
\end{equation}
This is a bounded continuous function. By \eqref{eq:bridge} and \eqref{eq:mehler} the densities cancel, and the expectation of the product of the two tests in the limit field is
\begin{equation}\label{eq:testvalue}
 \frac1{g_t(m)\,O_b(t)}\int\psi(v-j_i)\,\psi(v-m-j_{i'})\,\dd v=\frac{\one\{m=j_i-j_{i'}\}}{g_t(m)\,O_b(t)} .
\end{equation}

The field has no values on lines, so we apply \eqref{eq:tests} to averages. Let \(\epsilon>0\) be small, and let \(\rho_\epsilon\) be a smooth probability density with support in \((0,\epsilon)\). In the cylinder of height \(l_i\), with the vertical coordinate \(x_2\in[0,l_i/N]\), let \(v\) be replaced by the integral of \(u(x)\) against \(\rho_\epsilon(l_i/N-x_2)-\rho_\epsilon(x_2)\). Let \(\alpha\) and \(\alpha'\) be replaced by the integrals of \(u\) against \(\rho_\epsilon(x_2)\) and \(\rho_\epsilon(l_i/N-x_2)\) times \(\sqrt2\cos(\omega x_1)\) or \(\sqrt2\sin(\omega x_1)\). All these functions have integral zero and are supported inside the cylinder. So the variables are functions of the differences of the heights in the cylinder. On the torus each of them is \(\frac12X(g)\) plus a deterministic number, with a smooth function \(g\) on the torus. As \(N\to\infty\) the functions \(g\) converge with all derivatives. The field \(X\) converges in law in \(H^{-1}\) in every sector of positive limiting probability, so the variables converge jointly in law.

\emph{Conclusion.} In \eqref{eq:gram1} let \(N\to\infty\) at fixed \(\epsilon\) and \(b\). By \eqref{eq:Cweight} the weight of the sector \(m\) tends to \(g_t(m)O(t)C_{km}(x,xt)\). If this is zero, the sector contributes zero, because the tests are bounded. If it is positive, the sector has a positive limiting probability by Lemma~\ref{lem:joint}(a), and the expectation converges to the one in the limit field. By Lemma~\ref{lem:joint}(c) the sum over \(m\) is uniformly small for large \(|m|\). Next let \(\epsilon\to0\). The finitely many modes of the limit field are continuous in mean square as functions of \(x_2\), and the tests are bounded and continuous. By \eqref{eq:testvalue} the limit of \eqref{eq:gram1} is \(C_{k,j_i-j_{i'}}(x,xt)\,O(t)/O_b(t)\). So \eqref{eq:gram0} gives \eqref{eq:gram} with the additional factors \(O(t)/O_b(t)\), \(t=s_i+s_{i'}\). These tend to one as \(b\to\infty\).
\end{proof}

\begin{lemma}[Decreasing measures]\label{lem:measures}
For all \(x,t>0\) and \(k\in\Z\) there is a finite positive measure \(\nu_{k,x,t}\) on \(\R/2\pi\Z\) with
\begin{equation}\label{eq:herglotz}
 C_{km}(x,xt)=\int\ee^{\ii mq}\,\dd\nu_{k,x,t}(q)\qquad(m\in\Z).
\end{equation}
For fixed \(k,x\) it decreases in \(t\), and \(\nu_{k,x,t}\ge\delta_0\) for all \(t\). In particular
\begin{equation}\label{eq:Cbounds}
 C_{k0}(x,y)\ge1,\qquad0\le C_{km}(x,y)\le C_{k0}(x,y),\qquad C_{k0}(x,y)\text{ does not increase in }y .
\end{equation}
\end{lemma}

\begin{proof}
Lemma~\ref{lem:gram} with all \(s_i=t/2\) says that \(m\mapsto C_{km}(x,xt)\) is a positive definite sequence. By Herglotz' theorem there is \(\nu_{k,x,t}\) with \eqref{eq:herglotz}.

Let \(P(q)=\sum_jp_j\ee^{\ii jq}\) be a trigonometric polynomial, and
\begin{equation*}
 \mathcal I(t)=\int|P|^2\dd\nu_{k,x,t}=\sum_{j,j'}p_j\overline{p_{j'}}\,C_{k,j-j'}(x,xt).
\end{equation*}
We apply Lemma~\ref{lem:gram} to the indices \((j,s)\) with \(s\in\{\frac t2,\frac t2+h\}\) and coefficients \(p_jz_s\). For all \(z\in\C^2\) this gives \(\sum_{s,s'}z_s\overline{z_{s'}}\,\mathcal I(s+s')\ge0\). So
\begin{equation}\label{eq:logconvex}
 \mathcal I(t+h)^2\le\mathcal I(t)\,\mathcal I(t+2h)\qquad(t,h>0).
\end{equation}
By \eqref{eq:Cweight} and Lemma~\ref{lem:joint}(c)
\begin{equation}\label{eq:tracelimit}
 O(t)\sum_mg_t(m)\,C_{km}(x,xt)=\lim\Lambda_k^{-M}\Tr T_k^M\ge1 ,
\end{equation}
and the right side does not increase in \(t\). Let \(A\) be its value at \(t=1\). All terms on the left side are nonnegative. So \(C_{k0}(x,xt)\le A/g_t(0)=A\sqrt{\pi t/\theta'}\) for \(t\ge1\), and \(\mathcal I(t)=O(\sqrt t)\) as \(t\to\infty\). Suppose that \(\mathcal I(t+h)>\mathcal I(t)\) for some \(t,h>0\). By \eqref{eq:logconvex} we have \(\mathcal I(t)>0\), and the ratios \(\mathcal I(t+(j+1)h)/\mathcal I(t+jh)\) do not decrease in \(j\). So \(\mathcal I(t+jh)\) grows geometrically, which is impossible. Hence \(\mathcal I\) does not increase. Every nonnegative continuous function on the circle is a uniform limit of functions \(|P|^2\), because its square root is a uniform limit of trigonometric polynomials. So \(\nu_{k,x,t}\) decreases in \(t\).

By Poisson summation \(\sum_mg_t(m)\ee^{\ii mq}=\sum_{j\in\Z}\ee^{-t(q+2\pi j)^2/(4\theta')}\). So \eqref{eq:tracelimit} reads
\begin{equation}\label{eq:tracemeasure}
 1\le O(t)\int\sum_{j\in\Z}\ee^{-t(q+2\pi j)^2/(4\theta')}\,\dd\nu_{k,x,t}(q).
\end{equation}
Fix \(t_0\). For \(t\ge t_0\) we may replace \(\nu_{k,x,t}\) by the larger measure \(\nu_{k,x,t_0}\). Let \(t\to\infty\). The integrand is bounded and tends to \(\one\{q=0\}\), and \(O(t)\to1\). So \(\nu_{k,x,t_0}(\{0\})\ge1\).

The first and the third statement in \eqref{eq:Cbounds} follow. The second one holds because \(C_{km}\ge0\) by definition and \(|\ee^{\ii mq}|=1\).
\end{proof}

By \eqref{eq:rotation2} and \eqref{eq:Cbounds}, \(H\ge1\), and \(H(x,y)\) does not increase in \(x\) and does not increase in \(y\).

\subsection{The two constants are equal}\label{ssec:equal}

\begin{proposition}\label{prop:equal}
\(\theta'=\theta\).
\end{proposition}

\begin{proof}
We compare the two descriptions of an \(x\times1\) torus as \(x\to\infty\). All statements concern the limit functions \(C_{km}\). The size \(n\) has already been sent to infinity.

\emph{First step: \(\theta'\le\theta\).} For \(x\ge1\), \eqref{eq:Cbounds} and \eqref{eq:rotation2} give
\begin{equation*}
 \ee^{(\theta'-\theta)x}\le\ee^{(\theta'-\theta)x}\,C_{10}(1,x)=C_{01}(x,1)\le H(x,1)\le H(1,1)<\infty .
\end{equation*}
Let \(x\to\infty\).

\emph{Second step: \(\theta'\ge\theta\).} Suppose that \(\theta'<\theta\). Let \(L\ge1\) be an integer. The Fej\'er kernel \(\sum_{|m|<L}(1-|m|/L)\ee^{\ii mq}\) is nonnegative and equals \(L\) at \(q=0\). We integrate it against \(\nu_{0,x,1/x}\ge\delta_0\) and get
\begin{equation*}
 H(x,1)+2\sum_{m=1}^{L-1}\Bigl(1-\frac mL\Bigr)C_{0m}(x,1)\ge L\qquad(x>0).
\end{equation*}
For \(x\ge1\) and \(m\ge1\), \eqref{eq:rotation2} and the monotonicity in \eqref{eq:Cbounds} give
\begin{equation*}
 0\le C_{0m}(x,1)=\ee^{-(\theta-\theta')m^2x}\,C_{m0}(1,x)\le\ee^{-(\theta-\theta')m^2x}\,C_{m0}(1,1)\longrightarrow0\qquad(x\to\infty).
\end{equation*}
So \(H(1,1)\ge\limsup_{x\to\infty}H(x,1)\ge L\) for every \(L\). This is a contradiction.
\end{proof}

The proof uses that both constants describe the same torus. The Bethe roots give the cost of a horizontal period, and the field in the plane gives the cost of a vertical one. By the rotation they must agree.

\begin{proof}[Proof of Corollary~\ref{cor:variance}]
Input \inp P is used in this paper only with an unknown constant \(\sigma^2=2/\theta'\). Proposition~\ref{prop:equal} says that \(\sigma^2=2/\theta\).
\end{proof}

\subsection{Proof of Theorem~\ref{thm:sew}}\label{ssec:sewproof}

By Proposition~\ref{prop:equal} we have \(\theta'=\theta\) in all formulas. So \eqref{eq:rotation2} and \eqref{eq:Cbounds} give \(C_{0m}(x,y)=C_{m0}(y,x)\ge1\) for all \(m,x,y\).

\emph{Long tori.} Let \(x>0\) and \(t>T_0\). By \eqref{eq:tracelimit} with \(k=0\) and by \eqref{eq:trace},
\begin{equation*}
 1+C\ee^{-bt}\ge O(t)\sum_mg_t(m)\,C_{0m}(x,xt)\ge\sum_mg_t(m)+g_t(0)\bigl(H(x,xt)-1\bigr)\ge1+g_t(0)\bigl(H(x,xt)-1\bigr).
\end{equation*}
Here we used \(O(t)\ge1\) and \(\sum_mg_t(m)=\sum_j\ee^{-\pi^2j^2t/\theta}\ge1\). So
\begin{equation}\label{eq:Hlong}
 1\le H(x,xt)\le1+C\sqrt{\pi t/\theta}\ \ee^{-bt}\qquad(x>0,\ t>T_0).
\end{equation}

\emph{All tori.} Fix \(x,y>0\). For \(x'<\min(x,y/T_0)\) the monotonicity in the first argument and \eqref{eq:Hlong} with \(t=y/x'\) give
\begin{equation*}
 1\le H(x,y)\le H(x',y)\le1+C\sqrt{\pi y/(\theta x')}\ \ee^{-by/x'} .
\end{equation*}
The right side tends to \(1\) as \(x'\downarrow0\). So \(H=1\) on \((0,\infty)^2\).

\emph{All sectors.} The measure \(\nu_{0,x,t}\) has the total mass \(H(x,xt)=1\) and is at least \(\delta_0\). So it equals \(\delta_0\), and \(C_{0m}=1\) for all \(m\). By \eqref{eq:rotation2}, \(C_{k0}=1\) for all \(k\). So \(\nu_{k,x,t}\) has mass one and is at least \(\delta_0\). It equals \(\delta_0\), and \(C_{km}=1\) for all \(k,m\).

\emph{Conclusion.} Let \(N,M\to\infty\) with \(M/N\to\tau\). Every subsequence has a further subsequence for which the limits of Lemma~\ref{lem:joint} exist with \(n=N\). Along it
\begin{equation*}
 \ee^{-fNM}Z_{km}(N,M)\longrightarrow W_{km}(1,\tau)=D(\tau)\,\ee^{-\theta(\tau k^2+m^2/\tau)}
\end{equation*}
for all \(k,m\). The limit does not depend on the subsequence. So the full sequence converges. By Lemma~\ref{lem:joint}(c) the sums over \((k,m)\) converge to the sum of the limits. For nonnegative terms this gives convergence in \(\ell^1(\Z^2)\). By \eqref{eq:Dt} this is \eqref{eq:sewlimit}. \qed

\begin{proof}[Proof of Theorem~\ref{thm:Z} for even \(M\), and of the winding law in Theorem~\ref{thm:field}]
We sum \eqref{eq:sewlimit} over \(m\) with Poisson's formula \(\sqrt{\theta/(\pi\tau)}\sum_m\ee^{-\theta m^2/\tau}=\sum_j\ee^{-\pi^2\tau j^2/\theta}\), and then over \(k\). This is \eqref{eq:mainZ} with \(\varepsilon=1\). Dividing \eqref{eq:sewlimit} by the sum over all \((k,m)\) gives \eqref{eq:windinglaw} in total variation.
\end{proof}

\begin{remark}\label{rem:positive}
For every fixed \(w=2(k,m)\) the probability \(\PP(W=w)\) now has a positive limit whenever \(M/N\to\tau\). So the hypothesis \eqref{eq:positivemass} holds for every \(w\), and Proposition~\ref{prop:sector} applies to every sector and every sequence. Before the sewing we did not need to know which sectors have a positive limiting probability.
\end{remark}

\section{The additive constant, the spectrum and odd heights}\label{sec:spectrum}

\subsection{The additive constant}\label{ssec:phase}

\begin{proposition}\label{prop:phase}
Let \(N,M\) be even, \(N,M\to\infty\), \(M/N\to\tau\), and let \(w=2(k,m)\) be fixed. Under \(\PP_w\) the pair \((X,\langle V\rangle\bmod2)\) converges in law in \(H^{-s}(\TT_\tau)\times\R/2\Z\), for every \(s>0\), to independent variables. The first is the free field with constant \(2/\theta\), and the second is uniform.
\end{proposition}

\begin{proof}
By Remark~\ref{rem:positive} and Propositions~\ref{prop:sector} and \ref{prop:equal}, \(X\) converges to the free field with constant \(\sigma^2=2/\theta\). Let \(q\ne0\) be an integer, and let \(g\) be real and smooth on \(\TT_\tau\) with \(\int g=\pi q\). Then \(V(g)=\int_{\TT_\tau}Vg\) is defined modulo \(2\pi\), because \(h\) is defined up to an even constant. We show that
\begin{equation}\label{eq:phase}
 \EE_w\,\ee^{\ii V(g)}\longrightarrow0 .
\end{equation}

We repeat the proof of Proposition~\ref{prop:sector} with the constant function \(\varphi=1\) in place of the solution of \(-\Delta\varphi=g\). With the same \(\chi_i,\eta_i,\rho_i\) let
\begin{equation*}
 \varphi_i=\chi_i,\qquad g_i=\eta_ig-\Bigl(\int\eta_ig\Bigr)\rho_i,\qquad A_i=X(-\Delta\chi_i),\qquad B_i=X(g_i),\qquad S_\epsilon=\sum_iA_iB_i .
\end{equation*}
The bounds \eqref{eq:ABbounds} hold with the same proof. The proof of \eqref{eq:contact} did not use that \(\int g=0\) or that \(-\Delta\varphi=g\). It only used that \(\varphi\) is smooth, that each \(g_i\) has integral zero, and that \(g_i=g\) on the support of \(\varphi_i\). So
\begin{equation}\label{eq:contact2}
 \lim_{\epsilon\to0}\limsup_{N\to\infty}\EE_w\bigl|S_\epsilon-\sigma^2\pi q\bigr|=0 .
\end{equation}
The function \(g-g_i\) has the integral \(\pi q\) and vanishes within distance \(2\epsilon\) of \(y_i\). As \(N\) and \(M\) are even and \(h(o)\) is even, the parity of \(h\) at each face is known. So the differences of the heights outside the disc of radius \(\frac32\epsilon\) around \(y_i\), and \(w\), determine the heights there up to one even constant. This constant changes \(V(g-g_i)\) by a multiple of \(2\pi\). So \(\ee^{\ii V(g-g_i)}\) is determined by these differences, and Proposition~\ref{prop:onelap} gives \(\EE_w[A_i\ee^{\ii V(g-g_i)}]\to0\) as \(N\to\infty\), for each \(\epsilon\) and \(i\).

On the other hand \(\sum_iA_i=X(-\Delta1)=0\), and \(V(g_i)=B_i\). So
\begin{align*}
 0=\sum_i\EE_w\bigl[A_i\ee^{\ii V(g)}\bigr]&=\sum_i\EE_w\bigl[A_i\ee^{\ii V(g)}(1-\ee^{-\ii B_i})\bigr]+o_N(1)\\
 &=\ii\,\EE_w\bigl[\ee^{\ii V(g)}S_\epsilon\bigr]+O\Bigl(\sum_i\EE_w|A_i|B_i^2\Bigr)+o_N(1).
\end{align*}
The error term is \(O(\epsilon^2)\). With \eqref{eq:contact2}, first \(N\to\infty\) and then \(\epsilon\to0\), we get \(\sigma^2\pi q\,\EE_w\ee^{\ii V(g)}\to0\). This is \eqref{eq:phase}.

Now let \(f\) be smooth with \(\int f=0\), and \(g=f+\pi q/\tau\). Then \(V(g)=X(f)+\pi q\langle V\rangle\). So \(\EE_w[\ee^{\ii X(f)}\ee^{\ii\pi q\langle V\rangle}]\to0\) for \(q\ne0\), and for \(q=0\) the limit is the characteristic function of the free field. The laws of \(X\) are tight, and the circle \(\R/2\Z\) is compact. These mixed characteristic functions determine the joint law, so the claim follows.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:field}]
The law of \((k,m)\) converges to \eqref{eq:windinglaw} in total variation by Section~\ref{ssec:sewproof}. Given \((k,m)\), Proposition~\ref{prop:phase} gives the limit of the other two variables, and this limit does not depend on \((k,m)\).
\end{proof}

\subsection{The energies}\label{ssec:energies}

Fix \(k\), and let \(P=T_k/\Lambda_k\). Let \(E(\lambda)=-N\log(|\lambda|/\Lambda_k)\in[0,\infty)\) for the eigenvalues \(\lambda\ne0\) of \(T_k\). By \eqref{eq:Cweight} with \(C_{km}=1\) and Theorem~\ref{thm:sew}, for even \(M\) with \(M/N\to t>0\),
\begin{equation}\label{eq:heat}
 \Tr P^M=\sum_{\lambda}\ee^{-\frac MNE(\lambda)}\longrightarrow O(t)\sum_mg_t(m)=O(t)\sum_{j\in\Z}\ee^{-\pi^2j^2t/\theta}=\sum_{j,\mathbf n}\ee^{-tE_{j,\mathbf n}} .
\end{equation}
The last equality is the expansion of the geometric series in \(O(t)=\prod_r(1-\ee^{-2\pi rt})^{-2}\). The left side is monotone in \(M/N\). So \(\sum_\lambda\ee^{-tE(\lambda)}\) converges to the right side for every real \(t>0\). We multiply the counting measure of the energies by \(\ee^{-E}\) and map it to \([0,1]\) by \(E\mapsto\ee^{-E}\). All moments of these finite measures converge. So the measures converge weakly to the image of the counting measure of the list \eqref{eq:list} multiplied by \(\ee^{-E}\). Hence the number of energies in a compact interval whose endpoints are not in the list converges to the number of labels with \(E_{j,\mathbf n}\) in this interval. The same is true for \([0,D]\) if \(D\) is not in the list. This and \eqref{eq:perron} prove the first part of Theorem~\ref{thm:spec}.

We note two consequences. Let \(\Pi=v_kv_k^{\mathsf T}\) be the projection on the Perron vector, and let
\begin{equation*}
 \mathsf r(t)=O(t)\sum_j\ee^{-\pi^2j^2t/\theta}-1,\qquad\mathsf r(t)\to0\quad(t\to\infty).
\end{equation*}
By \eqref{eq:heat}, used with \(l\) or \(l-1\), for integers \(l\) with \(l/N\to t\)
\begin{equation}\label{eq:capbound}
 \limsup_{N\to\infty}\|P^l-\Pi\|_1\le\mathsf r(t).
\end{equation}
Moreover, for even \(M\) with \(M/N\to t\) and \(D\) not in the list,
\begin{equation}\label{eq:tail}
 \lim_{N\to\infty}\sum_{E(\lambda)>D}\ee^{-\frac MNE(\lambda)}=\sum_{E_{j,\mathbf n}>D}\ee^{-tE_{j,\mathbf n}} ,
\end{equation}
and this tends to \(0\) as \(D\to\infty\).

\subsection{The limit process on horizontal lines}\label{ssec:process}

To find the signs and the translation characters we need test vectors. We first describe the limit of the height on horizontal lines.

For a row of faces with even height at its origin let \(u(x_1)=\frac12h-kx_1\), a function on \(\R/\Z\) that is defined up to an integer constant. Let \(\beta\in\R/\Z\) be its mean. For \(r\ge1\) and \(\omega=2\pi r\) let
\begin{equation}\label{eq:Zr}
 Z_r=\sqrt{4\theta\omega}\int_0^1u(x_1)\,\ee^{-\ii\omega x_1}\,\dd x_1 .
\end{equation}
Consider the stationary Markov process \(Y(x_2)=(\beta(x_2),Z_1(x_2),Z_2(x_2),\dots)\), \(x_2\in\R\), with independent coordinates. Here \(\beta\) is a Brownian motion on \(\R/\Z\) with variance \(1/(2\theta)\) per unit of time and uniform law. The \(Z_r\) are complex Gaussian processes with
\begin{equation*}
 \EE Z_r(x_2)Z_r(x_2')=0,\qquad\EE Z_r(x_2)\overline{Z_r(x_2')}=\ee^{-2\pi r|x_2-x_2'|}.
\end{equation*}
Let \(\nu\) be the law of \(Y(0)\), and let \(\mathsf Q_s\) be the transition operator on \(L^2(\nu)\) for the time \(s\). It is a self-adjoint contraction. For \(\delta_1\in\R\) and \(d\in\{0,1\}\) let
\begin{equation}\label{eq:shift}
 \mathsf S_{\delta_1,d}(\beta,(Z_r)_r)=\bigl(\beta+k\delta_1-\tfrac d2,\ (\ee^{2\pi\ii r\delta_1}Z_r)_r\bigr),\qquad(\mathsf S_{\delta_1,d}F)(Y)=F(\mathsf S_{\delta_1,d}Y).
\end{equation}
These maps preserve \(\nu\) and the law of the process \(Y\).

For integers \(a,b\ge0\) define the polynomials \(\mathsf H_{a,b}(z)\) in \(z,\bar z\) by
\begin{equation*}
 \exp(\alpha z+\alpha'\bar z-\alpha\alpha')=\sum_{a,b\ge0}\frac{\alpha^a\alpha'^b}{\sqrt{a!\,b!}}\,\mathsf H_{a,b}(z).
\end{equation*}
If \(Z\) is a complex Gaussian variable with \(\EE Z^2=0\) and \(\EE|Z|^2=1\), then \(\EE\ee^{\alpha Z+\alpha'\bar Z}=\ee^{\alpha\alpha'}\). Multiplying two generating functions one sees that the \(\mathsf H_{a,b}(Z)\) are orthonormal. If \(Z'=qZ+\sqrt{1-q^2}\,Z''\) with an independent copy \(Z''\) of \(Z\), then \(\EE[\exp(\alpha Z'+\alpha'\bar Z'-\alpha\alpha')\mid Z]=\exp(q\alpha Z+q\alpha'\bar Z-q^2\alpha\alpha')\), that is \(\EE[\mathsf H_{a,b}(Z')\mid Z]=q^{a+b}\mathsf H_{a,b}(Z)\). Finally \(\mathsf H_{a,b}(\ee^{\ii\phi}z)=\ee^{\ii\phi(a-b)}\mathsf H_{a,b}(z)\). So the functions
\begin{equation}\label{eq:Phi}
 \Phi_{j,\mathbf n}(\beta,(Z_r)_r)=\ee^{2\pi\ii j\beta}\prod_{r\ge1}\mathsf H_{n_r^+,n_r^-}(Z_r)
\end{equation}
are orthonormal in \(L^2(\nu)\), and with \(E_{j,\mathbf n}\) and \(\ell\) as in Theorem~\ref{thm:spec}
\begin{equation}\label{eq:Phieig}
 \mathsf Q_s\Phi_{j,\mathbf n}=\ee^{-sE_{j,\mathbf n}}\Phi_{j,\mathbf n},\qquad\mathsf S_{\delta_1,d}\Phi_{j,\mathbf n}=(-1)^{jd}\,\ee^{2\pi\ii\delta_1(jk+\ell)}\,\Phi_{j,\mathbf n} .
\end{equation}
For the first relation note that \(\EE\ee^{2\pi\ii j(\beta(s)-\beta(0))}=\exp(-\frac12(2\pi j)^2\frac s{2\theta})=\ee^{-\pi^2j^2s/\theta}\).

\subsection{Test vectors}\label{ssec:packets}

Let \(F\) be a bounded continuous function of \(\beta\) and finitely many \(Z_r\). Fix \(\delta\in(0,1)\) and a smooth probability density \(\rho_\delta\) with support in \((0,\delta)\). We use cylinders of height \(N\), with \(N\) rows of vertices, in the block \(k\). For boundary rows \(\xi\) at the bottom and \(\xi'\) at the top, let \(B_F(\xi,\xi')\) be \(\Lambda_k^{-N}\) times the sum of the weights over all configurations, multiplied by \(F\). The arguments of \(F\) are the following averages. The face at the origin of the bottom row gets an even height. This defines \(u(x)=\frac12h(x)-kx_1\) in the cylinder up to an integer. Its mean over \(x_1\) and the coefficients \eqref{eq:Zr} are functions of \(x_2\), the distance from the bottom divided by \(N\). They are integrated against \(\rho_\delta(x_2)\), and the mean is then taken modulo one. Put
\begin{equation*}
 b_F=B_Fv_k .
\end{equation*}
The entries of \(B_F\) are bounded by \(\|F\|_\infty\) times those of \(P^N\). So \(\|B_F\|\le\|F\|_\infty\). The scalar product \(\langle\cdot,\cdot\rangle\) is linear in the second argument.

\begin{lemma}\label{lem:packets}
Let \(F,G\) be as above. Let \(l\ge0\) and \(0\le a<N\) be integers that depend on \(N\), with \(l/N\to s\), \(a/N\to\delta_1\), and \(d\equiv l+a\) modulo \(2\) constant. Let \(Y^-\) and \(Y^+\) be the averages \(\int Y(-x_2)\rho_\delta(x_2)\dd x_2\) and \(\int Y(s+x_2)\rho_\delta(x_2)\dd x_2\) of the stationary process, where the mean is lifted to a continuous real function for the averaging. Then
\begin{equation}\label{eq:packets}
 \lim_{N\to\infty}\langle b_F,P^lR_N^ab_G\rangle=\EE\bigl[\overline{F(Y^-)}\,G(\mathsf S_{\delta_1,d}Y^+)\bigr].
\end{equation}
The right side tends to \(\langle F,\mathsf Q_s\mathsf S_{\delta_1,d}G\rangle_{L^2(\nu)}\) as \(\delta\to0\), uniformly in \(\delta_1\) and \(d\).
\end{lemma}

\begin{proof}
\emph{Closing the cylinder.} Let \(B_G^{(a)}=R_N^aB_GR_N^{-a}\). As \(R_N\) commutes with \(T_k\), it fixes \(v_k\). So
\begin{equation*}
 \langle b_F,P^lR_N^ab_G\rangle=\langle v_k,B_F^*P^lB_G^{(a)}v_k\rangle=\Tr\bigl(B_F^*P^lB_G^{(a)}\Pi\bigr).
\end{equation*}
Let \(\varrho\) be large, and let \(q\) be an integer with \(q\equiv l\) modulo \(2\) and \(q/N\to\varrho\). By \eqref{eq:capbound} the replacement of \(\Pi\) by \(P^q\) costs in the limit at most \(\|F\|_\infty\|G\|_\infty\mathsf r(\varrho)\). The trace \(\Tr(B_F^*P^lB_G^{(a)}P^q)\) is a sum over configurations on a torus of even height \(M=2N+l+q\), with periods \(2(k,m)\), \(m\in\Z\).

\emph{The arguments of \(F\) and \(G\) on this torus.} Let the origin \(o\) be the face at the origin of the row at which \(B_F^*\) and \(P^l\) meet, and let \(h(o)\) be even. The matrix \(B_F^*\) is the cylinder of \(B_F\) after reflection in a horizontal line. So it lies below the row of \(o\), and \(F\) is evaluated on the averages of the heights over the \(\delta N\) rows below \(o\). The matrix \(B_G^{(a)}\) lies above the row \(l\), and \(G\) is evaluated on the averages over the \(\delta N\) rows above it. The entry of \(B_G^{(a)}\) at \((\xi,\xi')\) is the entry of \(B_G\) at the translated rows \((\xi(\cdot+a),\xi'(\cdot+a))\). So the height that is even at its origin is \(\tilde h(x_1,\cdot)=h(x_1+a/N,\cdot)-d'\), where \(d'\) is an integer with the parity of the height at the face \(a\) sites to the right of \(o\) and \(l\) rows above \(o\). This parity is \(d\). Therefore
\begin{equation*}
 \tfrac12\tilde h(x_1,\cdot)-kx_1=u(x_1+\tfrac aN,\cdot)+\tfrac{ka}N-\tfrac d2\pmod1 .
\end{equation*}
So \(G\) is evaluated at the image of the averaged values of \(u\) under \(\mathsf S_{a/N,d}\).

\emph{The limit on the torus.} The aspect ratio tends to \(t=2+s+\varrho\). By \eqref{eq:Cweight} with \(C_{km}=1\) the weight of the sector \(m\), divided by \(\Lambda_k^M\), tends to \(O(t)g_t(m)\), and by Lemma~\ref{lem:joint}(c) the sum over \(m\) is uniformly convergent. On the universal cover \(u=\frac12X+\frac12\langle V\rangle+mx_2/t\) up to the convergence of \(M/N\). By Proposition~\ref{prop:phase} the averaged coordinates converge jointly in law, in each sector. In the limit \(\beta\) has a uniform starting point that is independent of its increments. The increments of \(\beta\) are those of a Brownian bridge with displacement \(m\) over the time \(t\) and variance \(1/(2\theta)\) per unit of time, by the computation before \eqref{eq:bridge}. The \(Z_r\) are independent of \(\beta\) and have the covariance \eqref{eq:modecov}, which in the normalization of \eqref{eq:Zr} is
\begin{equation*}
 \EE Z_r(x_2)\overline{Z_r(x_2')}=\frac{\ee^{-\omega|x_2-x_2'|}+\ee^{-\omega(t-|x_2-x_2'|)}}{1-\ee^{-\omega t}},\qquad\omega=2\pi r .
\end{equation*}

\emph{A long torus.} Now let \(\varrho\to\infty\), that is \(t\to\infty\). Only the values of \(Y\) in the time interval \([-\delta,s+\delta]\) of length \(l_0=s+2\delta\) are used. The covariance of \(Z_r\) there tends to the stationary one. The path measure of the increments of \(\beta\) in this interval, summed over \(m\) with the weights \(g_t(m)\), has the density \(\sum_mg_{t-l_0}(m-v)\) with respect to Brownian motion, where \(v\) is the total increment. By Poisson summation this density tends to one uniformly in \(v\). Also \(O(t)\to1\). So the limit of the trace as \(N\to\infty\) tends to the right side of \eqref{eq:packets} as \(\varrho\to\infty\), and the error \(\mathsf r(\varrho)\) tends to zero. The left side of \eqref{eq:packets} does not depend on \(\varrho\). This proves \eqref{eq:packets}.

\emph{The limit \(\delta\to0\).} The process \(Y\), restricted to \(\beta\) and finitely many \(Z_r\), has continuous paths. So \(\EE|F(Y^-)-F(Y(0))|\to0\). The law of the process is invariant under \(\mathsf S_{\delta_1,d}\) and under translations of time, and \(\mathsf S_{\delta_1,d}\) commutes with the averaging. So \(\EE|G(\mathsf S_{\delta_1,d}Y^+)-G(\mathsf S_{\delta_1,d}Y(s))|=\EE|G(Y^+)-G(Y(s))|\to0\), uniformly in \(\delta_1\) and \(d\). Finally \(\EE[\overline{F(Y(0))}G(\mathsf S_{\delta_1,d}Y(s))]=\langle F,\mathsf Q_s\mathsf S_{\delta_1,d}G\rangle\).
\end{proof}

\subsection{Proof of Theorem~\ref{thm:spec}}\label{ssec:specproof}

Let \(E\) be a value of the list \eqref{eq:list}, and let \(I\) be a compact interval with \(E\) in its interior that contains no other value of the list. Let \((j_i,\mathbf n_i)\), \(1\le i\le n_E\), be the labels with \(E_{j_i,\mathbf n_i}=E\), let \(\ell_i\) be the corresponding numbers \(\ell\), and let \(\Phi_i=\Phi_{j_i,\mathbf n_i}\). By Section~\ref{ssec:energies}, for large \(N\) exactly \(n_E\) eigenvalues of \(T_k\) have energies in \(I\).

Let \(\varepsilon\in(0,1)\). Multiply \(\Phi_i\) by a continuous cutoff in the finitely many \(Z_r\) on which it depends. This gives bounded continuous functions \(F_i\) with \(\|F_i-\Phi_i\|_{L^2(\nu)}\le\varepsilon\). Choose \(\delta>0\) small, depending on \(\varepsilon\) and the \(F_i\), and let \(b_i=b_{F_i}\). In the following \(C\) does not depend on \(\varepsilon\), and all statements hold for \(N\ge N(\varepsilon)\). We use Lemma~\ref{lem:packets} three times.

\emph{Gram matrix.} With \(l=a=0\) we get \(|\langle b_i,b_{i'}\rangle-\one\{i=i'\}|\le C\varepsilon\).

\emph{Transfer matrix.} Let \(l\) be odd with \(l/N\to1\), and let \(\kappa_i=(-1)^{j_i}\ee^{-E}\). By Lemma~\ref{lem:packets} with the lengths \(0\), \(l\) and \(2l\), and by \eqref{eq:Phieig},
\begin{equation*}
 \|(P^l-\kappa_i)b_i\|^2\le\bigl\|(\mathsf Q_1\mathsf S_{0,1}-\kappa_i)F_i\bigr\|^2_{L^2(\nu)}+\varepsilon^2=\bigl\|(\mathsf Q_1\mathsf S_{0,1}-\kappa_i)(F_i-\Phi_i)\bigr\|^2_{L^2(\nu)}+\varepsilon^2\le5\varepsilon^2 .
\end{equation*}
Here we used that \(\mathsf S_{0,1}\) is self-adjoint, commutes with \(\mathsf Q_1\), and has the square one.

\emph{Translations.} Let \(\chi_i=(-1)^{j_i}\ee^{2\pi\ii(j_ik+\ell_i)/N}\). Then
\begin{equation*}
 \|(R_N^a-\chi_i^a)b_i\|^2=2\|b_i\|^2-2\operatorname{Re}\bigl(\overline{\chi_i^{a}}\,\langle b_i,R_N^ab_i\rangle\bigr).
\end{equation*}
We claim that this is at most \(C\varepsilon\) for all \(0\le a<N\). Otherwise there is a sequence of \(N\) and \(a\) along which it fails, with \(a/N\to\delta_1\) and constant parity \(d\) of \(a\). Along this sequence \(\chi_i^a\to(-1)^{j_id}\ee^{2\pi\ii\delta_1(j_ik+\ell_i)}\). By Lemma~\ref{lem:packets} with \(l=0\), \eqref{eq:Phieig} and \(\|F_i-\Phi_i\|\le\varepsilon\), the right side has a limit of at most \(C\varepsilon\), because \(\delta\) was chosen small uniformly in \(\delta_1\). This is a contradiction if \(C\) is large.

\emph{Projections.} As \(N\) is even, \(\chi_i^N=1\), and \(R_N^N=1\). So \(\Pi_i'=\frac1N\sum_{0\le a<N}\chi_i^{-a}R_N^a\) is the orthogonal projection on the eigenspace of \(R_N\) for \(\chi_i\), and \(\|(1-\Pi_i')b_i\|\le C\sqrt\varepsilon\). Let \(\Pi_i''\) be the orthogonal projection on the span of the eigenvectors of \(T_k\) with energy in \(I\) and with sign \((-1)^{j_i}\). Consider an eigenvector of \(P\) in the orthogonal complement. Its eigenvalue for \(P^l\) is zero, or it has the sign opposite to \(\kappa_i\), or it is \(\pm\ee^{-lE'/N}\) with \(E'\notin I\). So its distance from \(\kappa_i\) is at least a constant \(\kappa_0>0\) that depends on \(E\) and \(I\) only. Hence \(\|(1-\Pi_i'')b_i\|\le\kappa_0^{-1}\|(P^l-\kappa_i)b_i\|\le C\varepsilon\), where \(C\) now depends on \(\kappa_0\). The two projections commute, because \(R_N\) and \(T_k\) commute.

\emph{Conclusion.} The vectors \(b_i'=\Pi_i'\Pi_i''b_i\) satisfy \(\|b_i'-b_i\|\le C\sqrt\varepsilon\). So for small \(\varepsilon\) and large \(N\) their Gram matrix is close to the identity, and they are linearly independent. They are joint eigenvectors of \(\sgn T_k\) and \(R_N\) with the eigenvalues \((-1)^{j_i}\) and \(\chi_i\), and they lie in the span of the \(n_E\) eigenvectors with energy in \(I\). So they form a basis of this space. This is \eqref{eq:chars}. \qed

\subsection{Odd heights}\label{ssec:odd}

\begin{proof}[Proof of Theorem~\ref{thm:Z} for odd \(M\)]
Let \(M\) be odd and \(M/N\to\tau\). Then \(Z_{N,M}=\sum_k\Tr T_k^M\). By Theorem~\ref{thm:sew} at the even height \(M-1\) and \eqref{eq:perron},
\begin{equation*}
 \limsup_{N\to\infty}\ee^{-fNM}\sum_{|k|>K}\Tr|T_k|^M\le\limsup_{N\to\infty}\ee^{-fNM}\Lambda_0\sum_{|k|>K}\Tr T_k^{M-1}\longrightarrow0\qquad(K\to\infty).
\end{equation*}
So we may treat each \(k\) separately. Fix \(k\), and let \(D\) not be in the list \eqref{eq:list}. By Theorem~\ref{thm:spec} the eigenvalues with energy at most \(D\) give
\begin{equation*}
 \sum_{E(\lambda)\le D}\sgn(\lambda)\,\ee^{-\frac MNE(\lambda)}\longrightarrow\sum_{E_{j,\mathbf n}\le D}(-1)^j\ee^{-\tau E_{j,\mathbf n}} .
\end{equation*}
The sum of \(\ee^{-\frac MNE(\lambda)}\) over the other eigenvalues is at most the sum in \eqref{eq:tail} for the even height \(M-1\). Its limit tends to zero as \(D\to\infty\). So
\begin{equation*}
 \Lambda_k^{-M}\Tr T_k^M\longrightarrow\sum_{j,\mathbf n}(-1)^j\ee^{-\tau E_{j,\mathbf n}}=O(\tau)\sum_{j\in\Z}(-1)^j\ee^{-\pi^2\tau j^2/\theta} .
\end{equation*}
By \eqref{eq:perron}, \(\ee^{-fNM}\Lambda_k^M\to\ee^{\pi\tau/6-\theta\tau k^2}\), and \(\ee^{\pi\tau/6}O(\tau)=\eta(\ii\tau)^{-2}\). The sum over \(k\) gives \eqref{eq:mainZ} with \(\varepsilon=-1\).
\end{proof}

\begin{remark}
The sign \((-1)^j\) has a simple origin. For odd \(M\) the vertical period of the height is an odd integer. A field with values in \(\R/2\Z\) and vertical period \(2m\), where \(m\in\Z+\frac12\), gives \(\sum_{m\in\Z+1/2}\ee^{-\theta m^2/\tau}\). By Poisson summation this is \(\sqrt{\pi\tau/\theta}\sum_j(-1)^j\ee^{-\pi^2\tau j^2/\theta}\).
\end{remark}

\section{The XXZ chain}\label{sec:xxz}

Up to signs of the coordinates, the largest eigenvectors of the blocks \(T_k\) are also lowest states of the XXZ chain. So the results above contain statements on the chain. For even \(N\) let
\begin{equation}\label{eq:Ham}
 \mathcal H_N=\sum_{j\in\Z/N\Z}\bigl(S^x_jS^x_{j+1}+S^y_jS^y_{j+1}+\Delta' S^z_jS^z_{j+1}\bigr),\qquad \Delta'=\cos\zeta=-\Delta\in[\tfrac12,1),
\end{equation}
where \(S^x,S^y,S^z\) are the spin matrices with eigenvalues \(\pm\frac12\). Let \(\mathcal E_{k}(N)\) be the lowest eigenvalue of \(\mathcal H_N\) on the states with \(\sum_jS^z_j=k\). It is simple, see Section~\ref{ssec:xxzproof}. Put
\begin{equation}\label{eq:Kv}
 K=\frac\pi{2\theta}=\frac{\pi}{2(\pi-\arccos\Delta')},\quad v=\frac{\pi\sin\zeta}{2\zeta},\quad e_0=\frac{\cos\zeta}4-\int_\R\frac{\sin^2\zeta}{\cosh2x-\cos\zeta}\,\frac{\dd x}{2\zeta\cosh(\pi x/\zeta)} .
\end{equation}
Let \(\langle\cdot\rangle_N\) be the expectation in the lowest state with \(\sum_jS^z_j=0\). For a function \(A\) of finitely many \(S^z_j\) the limit \(\langle A\rangle=\lim_{N\to\infty}\langle A\rangle_N\) through even \(N\) exists and is invariant under translations. We prove this in Section~\ref{ssec:xxzproof}. For all local observables the existence of the limit was known. It follows from the condensation of the Bethe roots proved by Kozlowski \cite{Koz}, and Ryan \cite[Theorem~1.1]{Ryan} proved it without the Bethe ansatz.

\begin{main}[XXZ chain]\label{thm:xxz}
Let \(\frac12\le\Delta'<1\) be fixed.
\begin{enumerate}
\item[(a)] For each fixed \(k\in\Z\), as \(N\to\infty\) through even numbers,
\begin{equation}\label{eq:Ek}
 \mathcal E_{k}(N)=Ne_0-\frac{\pi v}{6N}+\frac{\pi v}{2K}\,\frac{k^2}N+o(1/N) .
\end{equation}
\item[(b)] Let \(\Sigma_n=\sum_{j=1}^nS^z_j\). Then \(\langle\Sigma_n\rangle=0\), and
\begin{equation}\label{eq:logvar}
 \langle\Sigma_n^2\rangle=\Bigl(\frac K{\pi^2}+o(1)\Bigr)\log n,\qquad \langle\Sigma_{n'}^2\rangle-\langle\Sigma_n^2\rangle\to\frac K{\pi^2}\log\lambda\quad\text{if }n\to\infty,\ n'/n\to\lambda\in(0,\infty).
\end{equation}
\item[(c)] For real \(g\in C^1_c(\R)\) the variable \(\sum_jg(j/R)S^z_j\) converges in law, as \(R\to\infty\), to a centred Gaussian variable, and its variance converges to
\begin{equation}\label{eq:gvar}
 \frac K{4\pi^2}\iint_{\R^2}\frac{(g(x)-g(y))^2}{(x-y)^2}\,\dd x\,\dd y .
\end{equation}
\end{enumerate}
\end{main}

By linearity (c) also gives the joint limit for finitely many functions \(g\). By \eqref{eq:Ek}
\begin{equation}\label{eq:haldane}
 \lim_{N\to\infty}N\bigl(\mathcal E_{1}(N)+\mathcal E_{-1}(N)-2\mathcal E_{0}(N)\bigr)=\frac{\pi v}K,\qquad \lim_{N\to\infty}\frac{Ne_0-\mathcal E_{0}(N)}{\mathcal E_{1}(N)-\mathcal E_{0}(N)}=\frac K3 .
\end{equation}
In physics the first limit is read as the inverse of the compressibility of the infinite chain, that is, as the second derivative of its energy per site with respect to the magnetization. We do not prove this identification. The same number \(K\) stands in \eqref{eq:logvar}. If \(v\) is the velocity of the low excitations, this is the relation between fluctuations and compressibility that Haldane found for the anisotropic Heisenberg chain \cite{Hal80} and for one-dimensional quantum fluids \cite{Hal}. The second formula contains neither \(v\) nor a normalization of the energy.

In physics these statements belong to the description of the chain as a Luttinger liquid, see \cite{LP,Hal80,Hal}. The expansion in (a) was derived in \cite{dVW,WE,ABB}, and the logarithm in (b) with the constant \(K/\pi^2\) in \cite{SRL}. The formulas for \(e_0\) and for the velocity \(v\) of the low excitations are classical \cite{dCG}. We do not prove that \(v\) is a velocity. For weak interaction, that is for small \(|\Delta'|\), Benfatto and Mastropietro \cite{BM} proved the relations between the critical exponents, the susceptibility and the velocity with renormalization group methods. For \(\frac12\le\Delta'<1\) we know of no earlier proof of (a), or of the relation between the constants in (a) and (b) for the chain. Parts (b) and (c) are consequences of the plane limit in \cite{DKLM,OAI225}. For the six-vertex model the corresponding relation, between the variance of the height and the second derivative of the free energy in the slope, is proved in \cite[Theorems~4.3 and~4.4]{DKLM}. Theorem~\ref{thm:xxz} says nothing about the correlation \(\langle S^z_0S^z_r\rangle\) at one distance \(r\). It is expected to contain the staggered term \((-1)^rr^{-2K}\), which is larger than the smooth term \(r^{-2}\) here because \(\frac12<K\le\frac34\). The sums in (b) and (c) do not see this term. The correlations of \(S^\pm\) correspond to defects of the height function, which are not considered in this paper.

\subsection{Proof of Theorem~\ref{thm:xxz}}\label{ssec:xxzproof}

\emph{The chain and the transfer matrix.} Let \(\mathsf G\) be the product of \(2S^z_j\) over odd \(j\). As \(N\) is even, \(\mathsf G\mathcal H_N\mathsf G^{-1}=\widetilde{\mathcal H}_N\) with
\begin{equation*}
 \widetilde{\mathcal H}_N=-\sum_j\bigl(S^x_jS^x_{j+1}+S^y_jS^y_{j+1}-\Delta' S^z_jS^z_{j+1}\bigr).
\end{equation*}
This does not change the variables \(S^z_j\) or the energies. We identify an up arrow with \(S^z=\frac12\). The off-diagonal entries of \(\widetilde{\mathcal H}_N\) are \(-\frac12\) or \(0\), and \(\widetilde{\mathcal H}_N\) is irreducible on the states with fixed \(\sum_jS^z_j\). So its lowest eigenvalue on them is simple and has a positive eigenvector.

Let \(T(s)\) be the row-to-row transfer matrix for the weights \(a_s,b_s,c\) of Section~\ref{ssec:roots}, with \(|s|\le\zeta/2\). These matrices commute \cite{Baxter}. For \(|s|<\zeta/2\) the restriction to a block is primitive. So all these restrictions have the same positive eigenvector, the vector \(v_k\) of \(T_k\). At \(s_0=\zeta/2\) we have \(b_{s_0}=0\) and \(a_{s_0}=c\), hence \(T(s_0)=c^N\mathsf U\), where \(\mathsf U\) is a translation by one site. With \(a'_{s_0}/c=\cot\zeta\) and \(b'_{s_0}/c=-1/\sin\zeta\) one finds
\begin{equation}\label{eq:logder}
 c^{-N}\,\mathsf U^{-1}T'(s_0)=\sum_j\Bigl\{-\frac{S^+_jS^-_{j+1}+S^-_jS^+_{j+1}}{\sin\zeta}+\cot\zeta\Bigl(\frac12+2S^z_jS^z_{j+1}\Bigr)\Bigr\}=\frac2{\sin\zeta}\,\widetilde{\mathcal H}_N+\frac N2\cot\zeta .
\end{equation}
Since \(v_k\) is an eigenvector of \(T(s)\) for all \(s\) and \(\mathsf Uv_k=v_k\), it is an eigenvector of \(\widetilde{\mathcal H}_N\). It is positive, so its eigenvalue is \(\mathcal E_{k}(N)\). In particular, the law of \((S^z_j)_j\) in the lowest state with \(\sum_jS^z_j=k\) is \(v_k(\xi)^2\).

\emph{Proof of (a).} As \(\mathcal E_{k}=\mathcal E_{-k}\), let \(k\ge0\) and \(n=\frac N2-k\). Let \(\lambda_1,\dots,\lambda_n\) be the roots of Lemma~\ref{lem:roots}. The roots do not depend on \(s\), and \(\Lambda(s)=\langle v_k,T(s)v_k\rangle\) is a trigonometric polynomial in \(s\). So \eqref{eq:TQ} holds for all \(s\). At \(s=s_0\) the second term in \eqref{eq:TQ} vanishes to the order \(N\). So \eqref{eq:TQ} and \eqref{eq:logder} give
\begin{equation*}
 \frac2{\sin\zeta}\mathcal E_{k}+\frac N2\cot\zeta=\frac{\Lambda'(s_0)}{\Lambda(s_0)}=N\cot\zeta+\sum_j\Bigl\{\cot\bigl(-\tfrac\zeta2-\ii\lambda_j\bigr)-\cot\bigl(\tfrac\zeta2-\ii\lambda_j\bigr)\Bigr\}=N\cot\zeta-\sum_jp_0'(\lambda_j),
\end{equation*}
because \(p_0'(x)=2\sin\zeta/(\cosh2x-\cos\zeta)\). With \(\xi=p_0'/2\pi\) this is
\begin{equation}\label{eq:Eroots}
 \mathcal E_{k}=\frac N4\cos\zeta-\pi\sin\zeta\sum_{j=1}^n\xi(\lambda_j).
\end{equation}
By \eqref{eq:FTs}, \(\xi-\mathsf R*\xi=\rho\). The function \(\mathsf R'\) is odd, \(\xi\) decays exponentially and \(e\) is bounded. So \eqref{eq:Finv} gives
\begin{equation*}
 \sum_j\xi(\lambda_j)=N\int\xi\rho\,\dd x+\int(\xi-\mathsf R*\xi)'\,e\,\dd x=N\int\xi\rho\,\dd x+2\int_0^\infty\rho'e\,\dd x .
\end{equation*}
Let \(\mathsf b=\rho'+a_B\rho=a_B\rho\,(1-\tanh(a_Bx))\). By Lemma~\ref{lem:halfline}
\begin{equation*}
 -2a_B\int_0^\infty e\rho\,\dd x=\frac{a_B}N\Bigl(-\frac{\theta k^2}{2\pi}+\frac{\epsilon_n}4\Bigr)+o(1/N).
\end{equation*}
The function \(\mathsf b\) is smooth on \([0,\infty)\), it does not depend on \(N\), and \(\mathsf b\) and its first two derivatives are \(O(\rho^3)\). These are the properties of \(b_N\) that were used in Step~3 of Section~\ref{ssec:perronproof}. So that proof, with \(\mathsf b\) in place of \(b_N\), gives with \eqref{eq:J0}
\begin{equation*}
 2\int_0^\infty e\,\mathsf b\,\dd x=-2S^{(-1)}(0)\,\frac{\mathsf b(0)}{\mathsf F'(0)}+o(1/N)=\frac{a_B}N\Bigl(\frac1{12}-\frac{\epsilon_n}4\Bigr)+o(1/N).
\end{equation*}
The terms with \(\epsilon_n\) cancel in the sum. With \(a_B\pi\sin\zeta=2\pi v\) we get
\begin{equation*}
 \mathcal E_{k}=N\Bigl(\frac{\cos\zeta}4-\pi\sin\zeta\int\xi\rho\,\dd x\Bigr)-\frac{2\pi v}N\Bigl(\frac1{12}-\frac{\theta k^2}{2\pi}\Bigr)+o(1/N).
\end{equation*}
This is \eqref{eq:Ek}, because \(\theta=\pi/(2K)\).

\emph{The infinite chain.} Let \(X\) be a function of finitely many arrows in one row. The trace formula shows that \(\langle X\rangle_N=\sum_\xi v_0(\xi)^2X(\xi)\) is the limit of the expectations of \(X\) on \(N\times M\) tori conditioned on \(k=0\), as \(M\to\infty\) through even numbers. By Lemma~\ref{lem:A3}(b),(c), in the axis case and after a rotation by a right angle, \(\langle X\rangle_N\to\Ppl(X)\) as \(N\to\infty\). So the \(S^z_j\) under \(\langle\cdot\rangle\) are the arrows in one row under \(\Ppl\). Let \(f_0,f_1,\dots\) be the consecutive faces of a row such that the arrow number \(j\) lies between \(f_{j-1}\) and \(f_j\). Up to one common sign
\begin{equation}\label{eq:Szh}
 S^z_j=\tfrac12\bigl(h(f_j)-h(f_{j-1})\bigr).
\end{equation}
The law of the increments of \(h\) under \(\Ppl\) is invariant under translations and under \(h\mapsto-h\). So \(\langle\Sigma_n\rangle=0\).

\emph{The variance of one increment.} Input \inp{P2} gives the moments of products of increments with disjoint pairs of points. We deduce the variance of a single increment. For a vector \(u\) in \(\Z^2\) let \(\mathsf V(u)=\Epl[(h(x+u)-h(x))^2]\), which does not depend on the face \(x\). Then \(\mathsf V(u)=\mathsf V(-u)\), and for faces \(x_1,y_1,x_2,y_2\)
\begin{equation}\label{eq:polar}
 2\Epl\bigl[(h(x_1)-h(y_1))(h(x_2)-h(y_2))\bigr]=\mathsf V(x_1-y_2)+\mathsf V(y_1-x_2)-\mathsf V(x_1-x_2)-\mathsf V(y_1-y_2).
\end{equation}
For \(u\ne0\) and \(R\ge1\) let \(\mathsf W_R(u)=\mathsf V(u_R)-\frac2{\pi\theta}\log|u|\) with \(u_R\in\Z^2\) at bounded distance from \(Ru\). Let \(w,w'\ne0\) with \(w\ne\pm w'\), and let \(w_R,w'_R\in\Z^2\) be any points at bounded distance from \(Rw\) and \(Rw'\). We choose \((w\pm w')_R=w_R\pm w'_R\) and use \inp{P2} with \(n=2\) and Corollary~\ref{cor:variance} for the faces \(x_1=w_R+w'_R\), \(y_1=w_R\), \(x_2=w'_R\), \(y_2=0\). With \eqref{eq:polar} this gives
\begin{equation*}
 \mathsf W_R(w+w')+\mathsf W_R(w-w')-2\mathsf W_R(w)\longrightarrow0\qquad(R\to\infty),
\end{equation*}
uniformly for \((w,w')\) in compact sets and in the choice of \(w_R,w'_R\). If we exchange \(w\) and \(w'\), the first two terms do not change, because \(\mathsf V\) is even. So \(\mathsf W_R(w)-\mathsf W_R(w')\to0\). If \(w\) is equal or close to \(\pm w'\), we compare both with a third vector. Hence
\begin{equation}\label{eq:Vratio}
 \mathsf V(u_R)-\mathsf V(u'_R)\longrightarrow\frac2{\pi\theta}\log\frac{|u|}{|u'|}\qquad(R\to\infty),
\end{equation}
uniformly for \(u,u'\) in a compact subset of \(\R^2\setminus\{0\}\). We apply this along the scales \(2^i\) and sum over \(i\). So \(\mathsf V(u)=(\frac2{\pi\theta}+o(1))\log|u|\) as \(|u|\to\infty\), and there is a constant \(C\) such that for \(u\in\Z^2\), \(1\le|u|\le AR\) and \(R\ge1\)
\begin{equation}\label{eq:Vdom}
 \bigl|\mathsf V(u)-\mathsf V(\lfloor R\rfloor e_1)\bigr|\le C\Bigl(1+\log A+\log^+\frac R{|u|}\Bigr).
\end{equation}
By \eqref{eq:Szh}, \(\langle\Sigma_n^2\rangle=\frac14\mathsf V(ne_1)\). As \(\frac1{2\pi\theta}=\frac K{\pi^2}\), this proves (b).

\emph{Proof of (c).} By \eqref{eq:Szh} and a summation by parts \(\sum_jg(j/R)S^z_j=\int h(Rx)\,\mu_R(\dd x)\), where \(\mu_R\) is a sum of point masses \(-\frac12(g(\frac{j+1}R)-g(\frac jR))\) at the points \(f_j/R\). It has integral zero, its masses are \(O(1/R)\), and it converges weakly to the measure \(\mu=-\frac12g'(x_1)\dd x_1\) on a line. Let \(\varrho_\epsilon\) be a smooth probability density with support in the disc of radius \(\epsilon\), and \(\mu^\epsilon=\mu*\varrho_\epsilon\). This is a smooth function with integral zero, and by \inp{P1} the variable \(\int h(Rx)\mu^\epsilon(x)\dd x\) converges in law, together with its second moment, to a centred Gaussian variable with variance \(-\frac1{\pi\theta}\iint\log|x-y|\,\mu^\epsilon(\dd x)\mu^\epsilon(\dd y)\).

Let \(m_R=\mu_R-\mu^\epsilon\dd x\). Its integral is zero. So
\begin{equation*}
 \Epl\Bigl[\Bigl(\int h(Rx)\,m_R(\dd x)\Bigr)^2\Bigr]=-\frac12\iint\Bigl(\mathsf V\bigl([Rx]-[Ry]\bigr)-\mathsf V(\lfloor R\rfloor e_1)\Bigr)m_R(\dd x)\,m_R(\dd y),
\end{equation*}
where \([\cdot]\) is the face that contains a point. The part of \(|m_R|\otimes|m_R|\) on pairs in the same face has mass \(O(1/R)\), and \(\mathsf V(\lfloor R\rfloor e_1)=O(\log R)\). On the other pairs we use \eqref{eq:Vratio} and the bound \eqref{eq:Vdom}, which is uniformly integrable because \(\int\log^+\frac1{|x-y|}\,|m_R|(\dd y)\) over \(|x-y|<\delta\), in the same discrete sense, tends to zero as \(\delta\to0\), uniformly in \(x\) and \(R\). So the right side converges to \(-\frac1{\pi\theta}\iint\log|x-y|\,m(\dd x)m(\dd y)\) with \(m=\mu-\mu^\epsilon\). The potential \(\int\log|x-y|\mu(\dd y)\) is continuous in the plane. So this limit tends to zero as \(\epsilon\to0\), and \(\iint\log|x-y|\mu^\epsilon(\dd x)\mu^\epsilon(\dd y)\) tends to the same integral for \(\mu\). Hence \(\sum_jg(j/R)S^z_j\) converges in law to a centred Gaussian variable, and its variance converges to
\begin{equation*}
 -\frac1{4\pi\theta}\iint g'(x)g'(y)\log|x-y|\,\dd x\,\dd y=\frac1{8\pi\theta}\iint\frac{(g(x)-g(y))^2}{(x-y)^2}\,\dd x\,\dd y .
\end{equation*}
As \(\frac1{8\pi\theta}=\frac K{4\pi^2}\), this is \eqref{eq:gvar}. \qed

\appendix

\section{Level lines}\label{app:dklm}

The appendices contain additional arguments for the inputs. We use the notation of Section~\ref{sec:inputs}, and we say in each case what is proved in the source and what is added here. All statements concern one fixed \(c\in[\sqrt3,2)\), and all constants depend on \(c\).

For a box \(Q\) let \(\mu_Q^\pm\) be the law \(\mu_D^\pm\) for the largest even domain \(D\) whose faces have their centres in \(Q\).

\subsection{The circuit estimate at fixed \texorpdfstring{\(c\)}{c}}\label{app:circuits}

The estimate \inp{R3} rests on \cite[Theorem~16.4, p.~68]{DKLM}, which is stated with a constant that does not depend on \(c\in[1,2]\). It is deduced there from \cite[Theorem~1.4, p.~6]{DKMO}, where the constant is allowed to depend on \(c\). We do not know whether it can be chosen uniformly, and we do not need this. As everything in this paper depends on the estimate, we write out the proof at fixed \(c\). It follows \cite[pp.~69--70]{DKLM}.

\begin{lemma}\label{lem:A1}
There is \(p=p(c)>0\) such that for all \(r\ge4\) and \(x\in\R^2\)
\begin{equation*}
 \mu^+_{Q_{2r}(x)}\bigl(\omega^-\text{ contains a circuit in }Q_{2r}(x)\setminus Q_r(x)\text{ around }Q_r(x)\bigr)\ge p,
\end{equation*}
and the same holds with \(+\) and \(-\) exchanged.
\end{lemma}

\begin{proof}
The exchange of signs is the flip of all even spins. By a translation that preserves the parity of the faces we may assume that \(|x|\le2\) in the sup norm. Let \(X\) be the event in the lemma.

\emph{Large \(r\).} Let \(n=\lceil r\rceil\). The layer \(\gamma_n\) of faces with centres at sup distance \(2n+\frac12\) from the origin consists of faces on or next to the boundary of the largest even domain in \(Q_{2n+2}(0)\). So \(|h|\le1\) on \(\gamma_n\) under \(\mu^+_{Q_{2n+2}(0)}\), where \(h=0\) on the boundary. Given \(h\) on \(\gamma_n\), the law of the heights inside is a six-vertex law with boundary values of absolute value at most one. By \cite[Theorem~1.4]{DKMO} with \(k=100\) and \(\ell=1\) there are \(p_0>0\) and \(n_0\) such that for \(n\ge n_0\), with probability at least \(p_0\), there is a circuit \(\Gamma\) of adjacent faces in \(Q_{2n}\setminus Q_n\) around \(Q_n\) on which \(h\ge100\).

On this event every path from \(\gamma_n\) to \(\Gamma\) meets an open edge of height \(24\), by Lemma~\ref{lem:ivt}. The open edges of height \(24\) do not meet \(\gamma_n\) and \(\Gamma\). So they contain a circuit \(U_1\) that separates \(\gamma_n\) from \(\Gamma\). In the same way there is a circuit \(U_2\) of open edges of height \(26\) between \(U_1\) and \(\Gamma\). As \(24\equiv0\) and \(26\equiv2\) modulo \(4\), \(U_1\subset\omega^+\) and \(U_2\subset\omega^-\).

Both circuits lie well inside the annulus \(Q_{2n}\setminus Q_n\). Let \(y\) be a face on one of them. If \(y\) has distance \(d\) from the complement of \(Q_{2n}\), a straight path of at most \(d+1\) steps leads from \(y\) to \(\gamma_n\). The height changes by one in each step, so \(24\le h(y)\le d+2\) and \(d\ge22\). If \(y\) has distance \(d\) from \(Q_n\), a path with one leg in each coordinate direction and at most \(2(d+1)\) steps leads from \(y\) to a face in \(Q_n\). It meets \(\Gamma\), so \(100\le26+2(d+1)\) and \(d\ge36\). Since \(r\le n<r+1\) and \(|x|\le2\), we have \(Q_{2n-4}\subset Q_{2r}(x)\) and \(Q_r(x)\subset Q_{n+2}\). So \(U_1\) and \(U_2\) lie in \(Q_{2r}(x)\setminus Q_r(x)\) and surround \(Q_r(x)\).

Let \(U\) be the outermost circuit in \(\omega^+\) in \(Q_{2r}(x)\setminus Q_r(x)\) around \(Q_r(x)\), and let \(D_U\) be the even domain bounded by it. The event \(\{U=u\}\) is the intersection of \(\{u\subset\omega^+\}\) with an event determined outside \(D_u\). On the event above, \(U_2\) lies inside \(U\). So the Markov property \inp{R1} gives
\begin{equation*}
 p_0\le\sum_u\mu^+_{Q_{2n+2}(0)}(U=u)\,\mu^+_{D_u}(X).
\end{equation*}
The event \(X\) is decreasing, and \(D_u\) is contained in the largest even domain in \(Q_{2r}(x)\). By \inp{R2} \(\mu^+_{D_u}(X)\le\mu^+_{Q_{2r}(x)}(X)\). So \(\mu^+_{Q_{2r}(x)}(X)\ge p_0\) for \(r\ge n_0\).

\emph{Bounded \(r\).} Let \(4\le r\le n_0\). On each side the annulus contains at least four layers of faces. The boundary of the largest even domain in \(Q_{2r}(x)\) uses the two outermost layers. The next two layers contain a circuit \(u\) of \(\ev\) around \(Q_r(x)\). Give the spin \(-\) to the faces of \(u\) and \(+\) to all other even faces, and open exactly the edges with equal end spins. This configuration has positive probability by \eqref{eq:positive}, and \(X\) holds. Up to translation there are finitely many pairs of a domain and a set of edges in the annulus. So the probabilities have a positive minimum.
\end{proof}

\begin{proof}[Proof of \inp{R3}]
Let \(B\) be the largest even domain in \(Q_{2r}(x)\), let \(X\) be the event for \(\omega^-\), and let first \(E\) be a lattice event as in \inp{R3}. The event \(E\cap\{\partial B\subset\omega^+\}\) has positive probability. Indeed take a configuration in \(E\), set all even spins in \(B\) to \(+\), open all edges of \(\ev\) in \(B\), and close the edges that join \(\partial B\) to faces outside \(B\). These edges and spins are not prescribed by \(E\). By \eqref{eq:positive} the result has positive weight, also on the torus. As \(X\) is decreasing and \(\{\partial B\subset\omega^+\}\) is increasing, \inp{R2}, \inp{R1} and Lemma~\ref{lem:A1} give
\begin{equation*}
 \mu(X\mid E)\ge\mu(X\mid E\cap\{\partial B\subset\omega^+\})=\mu^+_B(X)\ge p .
\end{equation*}
In finite volume a general event \(E\) is a disjoint union of lattice events. For \(\Ppl\) the inequality \(\Ppl(X\cap E)\ge p\Ppl(E)\) holds for local events by \inp{R4}, and for general events by a monotone class argument. The case of \(\omega^+\) is the same with the signs exchanged.
\end{proof}

\subsection{Positive association on the torus}\label{app:torusfkg}

For even domains positive association given a lattice event is \cite[Proposition~15.4, p.~62]{DKLM}. For the torus \cite[Lemma~18.5, p.~73]{DKLM} refers to another paper for details. The point that needs an argument is the number of odd fillings.

\begin{lemma}\label{lem:A2}
Let \(K\mapsto\mathsf f(K)\) be the number of connected components of the complement in the torus of a set \(K\) of edges of \(\ev\). For \((\sigma,\omega)\) in which open edges have equal end spins, the number of odd spin configurations \(s\) that are constant on the components of the complement of \(\omega\) and give periods \(W\in(8\Z)^2\) is
\begin{equation}\label{eq:count8}
 2^{\,\mathsf f(\omega^+)+\mathsf f(\omega^-)-1}.
\end{equation}
\end{lemma}

\begin{proof}
For a finite graph \(K\) on the torus \(\mathsf f(K)=1+b_1(K)-\rank(K)\). Here \(b_1\) is the first Betti number, and \(\rank(K)\) is the rank of the image of the first homology group of \(K\) in that of the torus. This is Euler's formula, or duality. The graphs \(\omega^+\) and \(\omega^-\) are disjoint, so \(b_1(\omega)=b_1(\omega^+)+b_1(\omega^-)\). If only one of them contains a non-contractible circuit, or none, then \(\rank(\omega)=\rank(\omega^+)+\rank(\omega^-)\). If both do, all non-contractible circuits are parallel, because circuits of different signs are disjoint. Then all three ranks are one. So
\begin{equation*}
 \mathsf f(\omega)=\mathsf f(\omega^+)+\mathsf f(\omega^-)-1+\kappa,
\end{equation*}
with \(\kappa=1\) if both contain non-contractible circuits, and \(\kappa=0\) otherwise. The number of \(s\) that are constant on the components is \(2^{\mathsf f(\omega)}\). In the notation of Lemma~\ref{lem:mod8} we have \(L>0\) if and only if \(\kappa=1\). By that lemma the condition \(W\in(8\Z)^2\) holds for all \(s\) if \(\kappa=0\) and for half of them if \(\kappa=1\). In both cases the number is \eqref{eq:count8}.
\end{proof}

By \eqref{eq:markweights} and Lemma~\ref{lem:A2}, \(\PP_8\) gives to a pair \((\sigma,\omega)\) in which open edges have equal end spins a probability proportional to
\begin{equation*}
 (c-1)^{\#\{\text{closed edges with equal end spins}\}}\ 2^{\mathsf f(\omega^+)}\,2^{\mathsf f(\omega^-)} .
\end{equation*}
This is the formula \cite[(261), p.~63]{DKLM} for the planar case, with \(\mathsf f\) counted on the torus. The rest of the proof on pages 63--64 there applies. In short, \(2^{\mathsf f(\omega^\pm)}\) is the number of functions with values \(\pm1\) on the odd faces that are constant on the components of the complement of \(\omega^\pm\). So the sum over \(\omega^\pm\) for given \(\sigma\) is the partition function of an Ising model on \(\od\), with couplings that depend on \(\sigma\) in a monotone way. The second Griffiths inequality holds on every finite graph and gives the lattice condition for \(\sigma\). Given \(\sigma\), the graphs \(\omega^+\) and \(\omega^-\) are independent, and each is dual to a random-cluster model with cluster weight \(2\), which is positively associated and monotone in its parameters. A condition on a lattice event only fixes some of the variables, because the end spins of the conditioned edges are also fixed. This proves \inp{R2} for \(\PP_8\). The proof does not use the shape of the torus.

\subsection{Tori of a fixed width}\label{app:cylinder}

The spectral representation behind input \inp H and the identity of the plane laws use one more fact. The plane law is the limit of the balanced laws on infinite cylinders, for cylinders in the direction of an axis and also in a diagonal direction. The case of the axis is \cite[Theorem~2.2, p.~8, and Lemma~18.7, p.~74]{DKLM}. The diagonal case is \cite[Theorem~6.3, p.~35]{ADHLM}, where the proof is said to be analogous. Three points are only sketched in print or not treated. They are the probability that the short period vanishes, the condition modulo \(8\) on the long period, and the diagonal torus. We give one proof for both cases.

Let \(\TT\) be the quotient of the plane by the lattice generated by
\begin{equation*}
 (0,L),\ (M,0)\quad\text{(axis case)}\qquad\text{or}\qquad(L,-L),\ (M,M)\quad\text{(diagonal case)},
\end{equation*}
where \(L\) and \(M\) are even. The first vector is the short direction. Let \(\mu_\TT\) be the law of the marked spins on \(\TT\) conditioned on both periods to be in \(8\Z\), and let \(\mathrm{Bal}\) be the event that the period along the first vector is zero.

\begin{lemma}\label{lem:A3}
Let \(X\) be a bounded function of \(h\) modulo \(4\) on finitely many faces.
\begin{enumerate}
\item[(a)] \(\mu_\TT(X)\to\Ppl(X)\) as \(\min(L,M)\to\infty\).
\item[(b)] For each large \(L\), \(\lim_{M\to\infty}\mu_\TT(X)=\lim_{M\to\infty}\PP_\TT(X\mid\mathrm{Bal})=:\mu_L(X)\). Here \(\PP_\TT\) is the law of the arrows without any condition on the periods, and \(h\) modulo \(4\) is defined from the arrows with a fair choice of one of the two lifts.
\item[(c)] \(\mu_L(X)\to\Ppl(X)\) as \(L\to\infty\).
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Every nonzero vector of the lattice has sup norm at least \(\min(L,M)\). So all boxes of side less than \(\min(L,M)\) embed into \(\TT\), and \inp{R1}--\inp{R3} hold for \(\mu_\TT\) by the proofs above. Let \(X\) be an increasing function of the even spins and edges in \(Q_\varrho\) with values in \([0,1]\), and let \(4\cdot2^m\varrho<\min(L,M)\). By \inp{R3}, applied from the outside to the inside, with probability at least \(1-(1-p)^m\) there is a circuit in \(\omega^+\) in \(Q_{2^m\varrho}\setminus Q_\varrho\) around \(Q_\varrho\). Given the outermost such circuit \(\partial D\), the law inside is \(\mu_D^+\), and \(\mu_D^+(X)\ge\Ppl(X)\) by \inp{R2} and \inp{R4}. So \(\mu_\TT(X)\ge\Ppl(X)-(1-p)^m\). With circuits in \(\omega^-\) we get \(\mu_\TT(X)\le\Ppl(X)+(1-p)^m\). Every local function of the even spins and edges is a difference of two increasing local functions. A function that also depends on the odd spins is averaged over them given \((\sigma,\omega)\). If a circuit of open edges surrounds its support, this average is a function of the configuration inside the circuit. So (a) holds for all \(X\).

(b) \emph{The short period.} For an edge \(e\) of \(\ev\) let \(D_e\) be an even domain of a fixed shape around \(e\) with boundary at distance two from \(e\). Let \(E\) be a lattice event of positive probability that prescribes only spins and edges at distance at least four from \(e\). By \inp{R2} and \inp{R1}
\begin{equation*}
 \mu_\TT(e\in\omega^+\mid E)\ge\mu_\TT(e\in\omega^+\mid E\cap\{\partial D_e\subset\omega^-\})=\mu^-_{D_e}(e\in\omega^+)=:\eta_0>0 .
\end{equation*}
The conditioning event has positive probability by \eqref{eq:positive}. For \(1\le i\le\lfloor M/10\rfloor-1\) let \(\gamma_i\) be a closed line of \(L\) edges of \(\ev\) in the short direction at the distance \(10i\) from a fixed line. In the axis case it is a zigzag line, in the diagonal case it is straight. Given the spins and edges on the lines \(\gamma_1,\dots,\gamma_{i-1}\), the \(L\) edges of \(\gamma_i\) are all in \(\omega^+\) with probability at least \(\eta_0^L\), by \inp{R2}. If \(\gamma_i\subset\omega^+\), then the height is constant on the even faces of \(\gamma_i\) and \(\mathrm{Bal}\) holds. So \(\mu_\TT(\mathrm{Bal})\ge1-(1-\eta_0^L)^{\lfloor M/10\rfloor-1}\to1\) as \(M\to\infty\).

\emph{The transfer matrix.} In the diagonal case a state is a pair \((\kappa,\epsilon)\) as in \cite[Section~6.3, pp.~32--33]{ADHLM}. Here \(\kappa\in\{0,2\}^{\Z/L\Z}\) are the values of \(h\) modulo \(4\) on a diagonal of even faces. The entry \(\epsilon_i\) describes the vertex between two consecutive faces of it. It is \(0\) if the edge of \(\ev\) at this vertex is open. Otherwise it is the common value modulo \(4\) of the two odd faces at this vertex. Let \(t\) be the symmetric transfer matrix from one even diagonal to the next one. In the axis case a state is the sequence \(\kappa\) of values of \(h\) modulo \(4\) on a column of faces, and we let \(t\) be the matrix for two steps, restricted to one of the two parity classes of columns. One step exchanges the two classes, so the matrix for one step has the eigenvalue \(-\lambda_0\) together with \(\lambda_0\). In both cases let \(t_0\) be the restriction of \(t\) to the states for which the height has period zero along the state. We claim that a power of \(t_0\) has only positive entries. Lift two states to heights on two lines. If the distance of the lines is larger than a constant that depends on \(L\), then these heights extend to the region between the lines, because a function with steps \(\pm1\) and the right parities extends if it is Lipschitz with constant one. Every height has positive weight, and in the diagonal case there are marks compatible with \(\epsilon\), because \(c>1\). This proves the claim. Let \(\lambda_0\) be the largest eigenvalue of \(t_0\), and \(v\) its positive unit eigenvector.

\emph{The long period.} On \(\mathrm{Bal}\) let \(G\) be the period along the second vector. For spins on \(\TT\) we have \(G\in4\Z\), and
\begin{equation*}
 \one\{G\in8\Z\}=\tfrac12\bigl(1+\ee^{\ii\pi G/4}\bigr).
\end{equation*}
Let \(t_1\) be the matrix obtained from \(t_0\) when each configuration of one step gets the additional factor \(\ee^{\ii\pi g/4}\), where \(g\) is the increase of the height at one marked face in this step. For \(M\) large, the weighted sum of \(X\) over the configurations in \(\mathrm{Bal}\) with \(G\in8\Z\) is
\begin{equation}\label{eq:twotraces}
 \tfrac12\Tr\bigl(o_X\,t_0^{\,n}\bigr)+\tfrac12\Tr\bigl(o_X'\,t_1^{\,n}\bigr),\qquad n\to\infty .
\end{equation}
Here \(o_X,o_X'\) are matrices for the rows that contain the support of \(X\), and \(n\) is the number of the remaining steps. The absolute values of the entries of \(t_1\) are at most the entries of \(t_0\). Consider the state with \(\kappa\equiv0\) (and \(\epsilon\equiv0\)) in the diagonal case, or any state in the axis case, and the state obtained from it by adding \(2\) to all heights. The transition between them occurs with \(g=2\) and with \(g=-2\), with equal weights. The two contributions to the entry of \(t_1\) cancel, because \(\ee^{\ii\pi/2}+\ee^{-\ii\pi/2}=0\). The entry of \(t_0\) is positive. So by Wielandt's theorem the spectral radius of \(t_1\) is less than \(\lambda_0\), and the second term in \eqref{eq:twotraces} is negligible. With the first part of the proof, \(\mu_\TT(X)\) converges to \(\langle v,o_Xv\rangle/\langle v,o_1v\rangle\), where \(o_1\) belongs to \(X=1\).

For the law \(\PP_\TT(\,\cdot\mid\mathrm{Bal})\) of the arrows the same computation applies without the condition on \(G\). A state lists the values modulo \(4\) with a fair lift. If \(G\equiv2\) modulo \(4\), the state after one turn is shifted by \(2\). So the weighted sum is \(\frac12\sum_{q\in\{0,1\}}\Tr(o_Xt_0^{\,n}\mathsf s^q)\), where \(\mathsf s\) adds \(2\) to all entries of a state. As \(\mathsf s\) commutes with \(t_0\), it fixes \(v\), and the limit is the same.

(c) follows from (a) and (b).
\end{proof}

We note a consequence. A rotation by a right angle about the centre of an even face maps even domains to even domains and preserves the weights. So \(\Ppl\) is invariant under it by \inp{R4}. By (b) and (c) in the axis case, the law of the arrows under \(\Ppl\) is the limit of the balanced laws on cylinders, which are invariant under all translations. Together this gives \cite[Theorem~2.2]{DKLM}, including the invariance of the limit under all symmetries of the square grid.

The spectral representation \cite[Proposition~6.2, p.~31]{ADHLM} follows from Lemma~\ref{lem:A3} by the computation on \cite[pp.~35--36]{ADHLM}. We use it in Appendix~\ref{app:h} in the following form.

\begin{proposition}[Spectral representation]\label{prop:spectralrep}
Let \(\ell\) be a line through centres of faces that is horizontal, vertical, or a diagonal line through centres of even faces. Let \(X\) and \(Y\) be bounded real functions of \(h\) modulo \(4\) on finitely many faces in the two closed half-planes bounded by \(\ell\). Let \(X^\dagger\) and \(Y^\dagger\) be the functions of the reflected height. Let \(\mathsf v\) be the vector \((\pm2,0),(0,\pm2)\) or \((\pm2,\pm2)\) that is orthogonal to \(\ell\) and points to the side of \(Y\), and let \(Y_n\) be the translate of \(Y\) by \(n\mathsf v\). There is a real finite measure \(\varpi_{X,Y}\) on \([0,1]\) with
\begin{equation}\label{eq:specrep}
 \Epl[XY_n]=\int_{[0,1]}\lambda^n\,\dd\varpi_{X,Y}(\lambda)\qquad(n\ge0),\qquad\|\varpi_{X,Y}\|^2\le\Epl[XX^\dagger]\,\Epl[YY^\dagger],
\end{equation}
where \(\|\cdot\|\) is the total variation. In particular \(\Epl[XX^\dagger]\ge0\).
\end{proposition}

The steps in the direction \(\mathsf v\) correspond to two steps in the axis case and to two even diagonals in the diagonal case. So only the square of a symmetric matrix occurs, which explains the interval \([0,1]\).

\section{Approximate independence}\label{app:q}

In this appendix we prove \cite[Lemma~4.4, p.~22]{ADHLM} for a fixed \(c\), in the following form. Input \inp Q is the case of two sets.

\begin{proposition}\label{prop:B}
For all \(\vartheta\in(0,1)\), \(B<\infty\) and \(n\ge2\) there are \(r_0,C<\infty\) such that for \(r\ge r_0\) the following holds. Let \(R_1,\dots,R_n\subset Q_{r/\vartheta}(0)\) be connected sets of faces of diameter at least \(\vartheta r\). Suppose that for each \(i\) there is a closed tube of quality \(\vartheta\) at scale \(r\) that separates \(R_i\) from all other \(R_j\). Let \(\xi_i\) be data for \(h\bmod 4\) on \(R_i\) with positive probability and oscillation at most \(B\), and let \(F_i=\{h\equiv\xi_i\text{ modulo }4\text{ on }R_i\}\). Then
\begin{equation}\label{eq:Qn}
 C^{-1}\prod_{i=1}^n\Ppl(F_i)\le\Ppl\Bigl(\bigcap_{i=1}^nF_i\Bigr)\le C\prod_{i=1}^n\Ppl(F_i) .
\end{equation}
\end{proposition}

The strategy is that of \cite[Sections~3 and~4]{ADHLM}. The differences are the following.

First, \cite[Proposition~3.3, p.~14]{ADHLM} states positive association of \((\omega^+,1-\omega^-)\) given \(h\) modulo \(4\) on a set \(V\) of even faces and the states of a set \(E\) of edges. For \(1\le c<2\) this requires that \(V\) contains the ends of the closed edges in \(E\), as in \cite[Definition~15.3, p.~62]{DKLM} and in \inp{R2}. A closed edge with unknown end spins has weight \(c-1<1\) for equal spins and \(1\) for different spins, so it favours different spins. For example, let \(D\) be the even domain whose even faces form a rectangle with \(4\times3\) vertices in the lattice \(\ev\). It has two interior even faces \(x,y\), which are joined by an edge \(e\). Let \(e_x\) and \(e_y\) be the edges from \(x\) and from \(y\) to the boundary that continue \(e\). A direct enumeration gives, with \(t=c-1\),
\begin{equation*}
 \Cov_{\mu_D^+(\cdot\mid e\text{ closed})}\bigl(\one\{e_x\in\omega^+\},\one\{e_y\in\omega^+\}\bigr)=\frac{-64-128t-32t^2+96t^3+92t^4+32t^5+4t^6}{Z_e^2},
\end{equation*}
where \(Z_e\) is the sum of the weights \eqref{eq:markweights} of the configurations with \(e\) closed. This is negative for \(0\le t<1\). We use positive association only in the form \inp{R2}.

Second, \cite[Proposition~3.5, p.~15]{ADHLM} on circuits in tubes is stated without a proof. It is Lemma~\ref{lem:B1} below. Third, in the proof of \cite[Lemma~3.8, pp.~16--19]{ADHLM} the comparison \cite[(42)--(43), p.~18]{ADHLM} is made for given heights on all sets, that is, for given height differences between the sets. The positive association of \(\omega^+\) is not available under such a condition. Also, the innermost and outermost circuits around several sets on p.~17 need not exist. We give a proof that conditions on \(h\) modulo \(4\) only, and that explores clusters instead of circuits (Lemma~\ref{lem:B2}). Fourth, in the last display of \cite[p.~25]{ADHLM} a factor that depends on the summation variables is missing. The comparison term by term is not affected (Section~\ref{app:Bend}). Similarly, in the identity \cite[(72), p.~24]{ADHLM} factors that depend on one path each are missing. They cancel in the ratio \cite[(73), p.~24]{ADHLM}.

\subsection{Circuits in tubes}

For a point \(z\) and \(\rho\ge4\) let \(X_z=X_z^\rho\) be the event that \(\omega^+\) contains a circuit in \(Q_{2\rho}(z)\setminus Q_\rho(z)\) around \(Q_\rho(z)\).

\begin{lemma}\label{lem:B1}
\begin{enumerate}
\item[(a)] Let \(\partial\) be a finite set of edges of \(\ev\) and \(z_1,\dots,z_m\) points. Then \(\Ppl(\bigcap_jX_{z_j}\mid\partial\subset\omega^+)\ge p^m\).
\item[(b)] Let \(P\) be a simple closed polygon, let \(z_1,\dots,z_m\in P\) be such that every point of \(P\) lies in some \(Q_\rho(z_j)\), and let \(V\) be a connected set inside \(P\) that does not meet \(\bigcup_jQ_{2\rho}(z_j)\). If a set of edges contains for each \(j\) a circuit in \(Q_{2\rho}(z_j)\setminus Q_\rho(z_j)\) around \(Q_\rho(z_j)\), then it contains a circuit around \(V\) in \(\bigcup_jQ_{2\rho}(z_j)\).
\item[(c)] If \(z'-z\) is \(\rho\) times a unit vector in a coordinate direction, a circuit as in \(X_z\) and a circuit as in \(X_{z'}\) intersect.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The event \(\{\partial\subset\omega^+\}\) prescribes the end spins, so it is an increasing lattice event. By \inp{R2} the probability is at least \(\Ppl(\bigcap_jX_{z_j})\ge\prod_j\Ppl(X_{z_j})\), and \inp{R3} applies.

(b) A path from \(V\) to infinity crosses \(P\) at a point of some \(Q_\rho(z_j)\). It starts outside \(Q_{2\rho}(z_j)\). So it meets the circuit with index \(j\). Hence \(V\) lies in a bounded component of the complement of the union of the circuits, and the outer boundary of this component contains a circuit around \(V\).

(c) Both circuits surround \(z\). If they do not intersect, one of them surrounds the other. But each contains a point on the ray from its centre away from the other centre, at distance larger than \(\rho\) from its centre. This point has distance larger than \(2\rho\) from the other centre and is not surrounded by the other circuit.
\end{proof}

\emph{Collars.} Let a closed tube of quality \(\vartheta\) at scale \(r\) be given, with polygon \(P\). Let \(s=\vartheta r/4\). As \(2s\) is less than half of the spacing \(2\vartheta r\) of the lattice of the centres, the points at sup distance \(d\in(0,2s]\) from \(P\) form two simple closed polygons, one on each side of \(P\). Let \(P_0=P\), let \(P_{-1},P_{-2}\) be the polygons at the distances \(s,2s\) inside \(P\), and \(P_1,P_2\) those at the distances \(s,2s\) outside. The \emph{collars}
\begin{equation*}
 U_i=\{z:\dist(z,P_i)\le s/3\},\qquad -2\le i\le2,
\end{equation*}
are disjoint annuli in the tube, and \(U_{i}\) lies inside \(U_{i+1}\). We say that a circuit in \(U_i\) is \emph{essential} if it surrounds the bounded component of the complement of \(U_i\). By Lemma~\ref{lem:B1}(b) with \(\rho=s/8\), \(U_i\) contains an essential circuit in \(\omega^+\) if the events \(X_z\) hold for all \(z\) in a suitable set of at most \(m(\vartheta)\) points of \(P_i\).

\subsection{Circuits given the data}\label{app:Bcirc}

Let \(\mathrm{Db}\) be the event that \(\omega^+\) contains an essential circuit in \(U_{-1}\) and one in \(U_1\).

\begin{lemma}\label{lem:B2}
Let a closed tube of quality \(\vartheta\) at scale \(r\) be given. Let \(I\) be a finite set of at most \(n\) indices, and let \(R_i,\xi_i,F_i\), \(i\in I\), be as in Proposition~\ref{prop:B}, except that we only assume that none of the sets \(R_i\) meets the tube. Then \(\Ppl(\mathrm{Db}\mid\bigcap_{i\in I}F_i)\ge a_0\) for \(r\ge r_0\), where \(a_0>0\) and \(r_0\) depend on \(\vartheta,B,n,c\) only.
\end{lemma}

\begin{proof}
For \(I=\emptyset\) this is Lemma~\ref{lem:B1}. Let \(I\ne\emptyset\), \(F=\bigcap_{i\in I}F_i\) and \(\mathcal R=\bigcup_{i\in I}R_i\). We may assume \(\vartheta r\ge128\). Fix a face \(o\in\mathcal R\), and normalise the height under \(\Ppl\) so that \(h(o)\in\{0,1,2,3\}\). Then \(h\) modulo \(4\) is the given function of the spins, and \(h\) itself is determined.

\emph{Step 1: exploration.} For an odd face \(u\) let \(\diamond_u\) be the closed square whose corners are the four even neighbours of \(u\). These squares are the faces of the planar graph \(\ev\). Let \(A\) be the set of all odd faces that can be joined to an odd face of \(\mathcal R\) by a path of edges \(e^*\) with \(e\notin\omega^+\). It is finite almost surely, because by \inp{R3} there are circuits in \(\omega^+\) around every box. Let \(O=\bigcup_{u\in A}\diamond_u\), and let \(\partial A\) be the set of edges \(e\) such that \(e^*\) has exactly one end in \(A\). Then \(\partial A\subset\omega^+\). Let \(\mathcal E\) be the \(\sigma\)-algebra generated by \(A\), the odd spins on \(A\), the even spins at the corners of the squares in \(O\), and the states of the edges \(e\) for which \(e^*\) has an end in \(A\). We call these edges, spins and faces \emph{explored}.

The event \(\{A=a\}\) depends only on the edges \(e\) for which \(e^*\) has an end in \(a\). Every \(R_i\) is connected and has at least two faces. So its odd faces are in \(A\), its even faces are corners of squares in \(O\), and \(F\in\mathcal E\). Every component of \(O\) contains one of the sets \(R_i\).

We claim that
\begin{equation}\label{eq:star}
\parbox{0.86\textwidth}{\emph{given \(\mathcal E\) with \(A=a\), the unexplored spins and edges have the same law as under \(\Ppl(\,\cdot\mid\partial a\subset\omega^+)\).}}
\end{equation}
Consider an even face \(x\) that is a corner of \(O\) and has an odd neighbour outside \(a\). The four odd neighbours of \(x\) are cyclically ordered, and two consecutive ones are the ends of an edge \(e^*\) for which \(e\) has the end \(x\). So one of the edges at \(x\) belongs to \(\partial a\), and \(\sigma(x)=+\). By \eqref{eq:markweights} the edges of \(\partial a\) have weight one for all values of the odd spins at the unexplored ends. So in a finite domain the weight of the unexplored part depends on the explored part only through \(a\), and it is the same as under the condition \(\partial a\subset\omega^+\). By \inp{R4} we can let the domain grow for fixed \(a\). This proves \eqref{eq:star}. Note that no height difference between the sets \(R_i\) has been prescribed.

\emph{Step 2: height differences.} Let \(\rho=\vartheta r/8\), and let \(z\) run through the points of \(\rho\Z^2\) in \(Q_{r/\vartheta+\rho}(0)\). Their number is bounded by a constant \(m_1(\vartheta)\). Suppose that all \(X_z\) occur, and let \(\mathcal U\) be the union of corresponding circuits. By Lemma~\ref{lem:B1}(c) \(\mathcal U\) is connected. It meets every \(R_i\). Indeed \(R_i\) contains a face in some \(Q_\rho(z)\), and as its diameter is at least \(8\rho\), it contains a face outside \(Q_{2\rho}(z)\). A path of adjacent faces from one to the other crosses the circuit, and this can only happen at an even face. So this even face lies in \(R_i\) and on \(\mathcal U\).

Let \(H\) be the event that the components of \(O\) are connected to each other by paths of unexplored edges in \(\omega^+\). On \(\bigcap_zX_z\) it occurs. To see this, follow \(\mathcal U\) from one component to another. Its edges either lie in \(O\) or are unexplored, because an edge \(e\) lies in \(O\) if \(e^*\) has an end in \(A\). For \(A=a\) the event \(H\) depends only on unexplored edges. By \eqref{eq:star} and Lemma~\ref{lem:B1}(a) \(\Ppl(H\mid\mathcal E)\ge p^{m_1}\).

We bound the oscillation of \(h\) on \(O\) if \(H\) occurs. Let \(u,u'\in A\) be the ends of \(e^*\) with \(e\notin\omega^+\). Then \(h(u)=h(u')\), or \(e\in\omega^-\) and \(h(u),h(u')\) are the two neighbours of a number in \(4\Z+2\). So on a cluster of odd faces the height takes values in \(\{4k+1,4k+3\}\) for one \(k\), and on the corners of its squares values in \([4k,4k+4]\). Every cluster in \(A\) contains an odd face of some \(R_i\). So
\begin{equation}\label{eq:near}
 \text{on each component \(K\) of }O:\quad h\text{ differs by at most \(3\) from a value of \(h\) on }K\cap\mathcal R .
\end{equation}
A component of \(O\) is a union of overlapping sets, each consisting of one \(R_i\) and the clusters that touch it, and \(h\) has oscillation at most \(B+6\) on each of these sets. The height is constant along paths in \(\omega^+\). So \(h\) has oscillation at most \(n(B+6)\) on \(O\) if \(H\) occurs. As \(h(o)\in\{0,1,2,3\}\), we get with \(C_1=n(B+6)+3\)
\begin{equation}\label{eq:offsets}
 \Ppl(|h|\le C_1\text{ on }\mathcal R\mid F)\ge p^{m_1} .
\end{equation}

\emph{Step 3: large heights.} Let \(C_2=C_1+4\). Let \(\mathcal H_+\) be the event that in \(U_{-2}\) and in \(U_2\) there are essential circuits of adjacent faces on which \(h\ge C_2\), and let \(\mathcal H_-\) be the same event with \(-h\ge C_2\). We claim that there are \(a_1>0\) and \(r_0\) such that for \(r\ge r_0\) and all heights \(\eta\) on \(\mathcal R\) with \(|\eta|\le C_1\)
\begin{equation}\label{eq:highcirc}
 \Ppl(\mathcal H_+\cup\mathcal H_-\mid h=\eta\text{ on }\mathcal R)\ge a_1 .
\end{equation}
Let \(D\) be a large even domain. Given \(h=\eta\) on \(\mathcal R\), the height under \(\mu_D^+\) is a mixture over \(m\in4\Z\) of the laws \(\nu_{\eta,m}\), where \(\nu_{\eta,m}\) is the six-vertex law on \(D\) with \(h=m\) on \(\partial D\) and \(h=\eta\) on \(\mathcal R\). By \inp{R4} it is enough to bound \(\nu_{\eta,m}(\mathcal H_+\cup\mathcal H_-)\) from below, uniformly in \(m\) and \(D\).

Heights with prescribed values on an arbitrary set of faces are positively associated and increase with the prescribed values \cite[Proposition~2.2, p.~11]{DKMO}. This is a consequence of \eqref{eq:absweight}, because the weight is a product of functions \(c^{-|h(x)-h(y)|/2}\) with \(c\ge1\). So \(\nu_{\eta,m}(\mathcal H_+)\ge\nu_{\eta,0}(\mathcal H_+)\) for \(m\ge0\), and by the symmetry \(h\mapsto-h\) \(\nu_{\eta,m}(\mathcal H_-)\ge\nu_{-\eta,0}(\mathcal H_+)\) for \(m\le0\). It remains to bound \(\nu_{\eta,0}(\mathcal H_+)\) for \(|\eta|\le C_1\).

Let \(\rho=s/8\), and choose at most \(m(\vartheta)\) points \(z\) on \(P_{-2}\) and \(P_2\), with spacing at most \(\rho\). For each of them choose a vertex \(z'\) of the grid at distance at most one, and let \(n_1=\lceil\rho\rceil+1\). If for each \(z\) there is a circuit of adjacent faces with \(h\ge C_2\) in \(Q_{2n_1}(z')\setminus Q_{n_1}(z')\) around \(Q_{n_1}(z')\), then \(\mathcal H_+\) occurs by the argument of Lemma~\ref{lem:B1}(b), since \(2n_1+2\le s/3\) for large \(r\). By positive association it suffices to bound the probability for one \(z\). Let \(\ell\in\{C_1,C_1+1\}\) be even. Adding \(\ell\) to all heights, we get the boundary data \(\eta+\ell\ge0\) on \(\mathcal R\) and \(\ell\geq0\) on \(\partial D\). Let \(\pi\) be the function with value \(0\) on even and \(1\) on odd faces. By monotonicity the probability is at least the probability of a circuit with \(h\ge C_2+\ell\) for the data \(\pi\) on \(\mathcal R\cup\partial D\).

Now we use \cite[Proposition~2.6, p.~12]{DKMO}. It holds for data on an arbitrary set of faces. It says that a lower bound for the probability of a circuit with large heights is obtained, up to a factor \(\frac12\), if one prescribes in addition the smallest possible heights \(\ge-1\) on a further set of faces. We choose for this set all faces outside \(Q_{2n_1}(z')\) and its boundary layer. These smallest heights are at least \(0\) on even and at least \(-1\) on odd faces. So by monotonicity the probability is at least \(\frac12\) of the probability of a circuit with \(h\ge C_2+\ell\) in the box \(Q_{2n_1}(z')\) with boundary values \(0\) and \(-1\). By \cite[Theorem~1.4, p.~6]{DKMO} this is bounded from below for large \(n_1\). (If the translation by \(z'\) exchanges even and odd faces, we first add one to all heights.) This proves \eqref{eq:highcirc}.

\emph{Step 4: free collars.} Let \(\mathcal G\in\mathcal E\) be the event that \(O\) does not meet \(U_{-1}\cup U_1\). Suppose that \(|h|\le C_1\) on \(\mathcal R\) and that \(\mathcal H_+\cup\mathcal H_-\) occurs. By \eqref{eq:near} \(|h|\le C_1+3<C_2\) at all faces of \(O\). A circuit of adjacent faces that meets the square \(\diamond_u\) contains \(u\) or a corner of the square. So \(O\) does not meet the two circuits with \(|h|\ge C_2\) in \(U_{-2}\) and \(U_2\). Each component of \(O\) contains a set \(R_i\), and \(R_i\) lies inside the tube polygon and does not meet the tube, or it lies outside. So each component of \(O\) is separated from \(U_{-1}\cup U_1\) by one of the two circuits, and \(\mathcal G\) occurs. By \eqref{eq:offsets} and \eqref{eq:highcirc}, \(\Ppl(\mathcal G\mid F)\ge a_1p^{m_1}\).

\emph{Step 5: end.} On \(\mathcal G\) all edges in \(U_{-1}\cup U_1\) are unexplored. By \eqref{eq:star} and Lemma~\ref{lem:B1}, \(\Ppl(\mathrm{Db}\mid\mathcal E)\ge p^{2m(\vartheta)}\) on \(\mathcal G\). As \(F\in\mathcal E\), the lemma holds with \(a_0=a_1p^{m_1+2m(\vartheta)}\).
\end{proof}

\subsection{Exchange in annuli}\label{app:Bend}

\begin{proof}[Proof of Proposition~\ref{prop:B}]
We use induction on \(n\). The case \(n=1\) is trivial. Take the tube that separates \(R_1\) from the other sets. We assume that \(R_1\) lies inside the polygon. The other case is the same with the two sides exchanged. Let \(F_{\mathrm{in}}=F_1\) and \(F_{\mathrm{out}}=\bigcap_{i\ge2}F_i\). We first work under \(\mu_D^+\) for a large even domain \(D\).

If \(\mathrm{Db}\) occurs, let \(\Gamma\) be the innermost essential circuit in \(\omega^+\) in \(U_{-1}\), and let \(\Gamma'\) be the outermost one in \(U_1\). The event \(\{\Gamma=\gamma\}\) is determined by the edges on and inside \(\gamma\), and \(\{\Gamma'=\gamma'\}\) by the edges on and outside \(\gamma'\). For an even domain \(D_\gamma\) bounded by \(\gamma\) let \(Z(\gamma)\) be the sum of the weights \eqref{eq:markweights} of all marked spins in \(D_\gamma\) with \(\gamma\subset\omega^+\), and let \(Z(\gamma,\gamma')\) be the sum of the weights in the annulus between \(\gamma\) and \(\gamma'\) with \(\gamma\cup\gamma'\subset\omega^+\). The edges of \(\gamma\) and \(\gamma'\) have weight one, so
\begin{equation*}
 \mu_D^+(\Gamma=\gamma,\Gamma'=\gamma',F_{\mathrm{in}},F_{\mathrm{out}})=Z(\partial D)^{-1}\,I(\gamma,F_{\mathrm{in}})\,Z(\gamma,\gamma')\,J(\gamma',F_{\mathrm{out}}),
\end{equation*}
where \(I(\gamma,F_{\mathrm{in}})\) is the sum of the weights inside \(\gamma\) of the configurations for which \(\gamma\) is the innermost circuit and \(F_{\mathrm{in}}\) holds. The factor \(J(\gamma',F_{\mathrm{out}})\) is defined in the same way for the outside of \(\gamma'\) in \(D\). We write \(I(\gamma)\) and \(J(\gamma')\) for the sums without the conditions on the data. Hence
\begin{equation}\label{eq:swap4}
 \frac{\mu_D^+(\mathrm{Db}\cap F_{\mathrm{in}}\cap F_{\mathrm{out}})\,\mu_D^+(\mathrm{Db})}{\mu_D^+(\mathrm{Db}\cap F_{\mathrm{in}})\,\mu_D^+(\mathrm{Db}\cap F_{\mathrm{out}})}
 =\frac{\sum w\,Z(\gamma,\gamma')\,Z(\beta,\beta')}{\sum w\,Z(\gamma,\beta')\,Z(\beta,\gamma')}.
\end{equation}
Here \(w=I(\gamma,F_{\mathrm{in}})I(\beta)J(\gamma',F_{\mathrm{out}})J(\beta')\), and both sums are over all \(\gamma,\beta\) in \(U_{-1}\) and \(\gamma',\beta'\) in \(U_1\). In the printed formula \(I\) and \(J\) are replaced by probabilities. These differ from \(I\) and \(J\) by the factors \(Z\) of the complementary regions, which depend on \(\gamma,\gamma',\beta,\beta'\). With \(I\) and \(J\) the formula is exact, and we can compare the two sums term by term.

We claim that with \(q=p^{m(\vartheta)}\)
\begin{equation}\label{eq:four}
 q^2\le\frac{Z(\gamma,\gamma')\,Z(\beta,\beta')}{Z(\gamma,\beta')\,Z(\beta,\gamma')}\le q^{-2}.
\end{equation}
This is \cite[Lemma~4.5, p.~22]{ADHLM}, and we recall the proof. We have \(Z(\gamma,\gamma')Z(\gamma)=Z(\gamma')\,\mu^+_{D_{\gamma'}}(\gamma\subset\omega^+)\), so the ratio is
\begin{equation*}
 \frac{\mu^+_{D_{\gamma'}}(\gamma\subset\omega^+)\,\mu^+_{D_{\beta'}}(\beta\subset\omega^+)}{\mu^+_{D_{\beta'}}(\gamma\subset\omega^+)\,\mu^+_{D_{\gamma'}}(\beta\subset\omega^+)} .
\end{equation*}
Let \(D_0\) be the largest even domain bounded by an essential circuit in \(U_0\). It exists, because the union of two such domains is again surrounded by such a circuit. It contains \(D_\gamma\) and is contained in \(D_{\gamma'}\). By \inp{R2} and \inp{R4}
\begin{equation*}
 \Ppl(\gamma\subset\omega^+)\le\mu^+_{D_{\gamma'}}(\gamma\subset\omega^+)\le\mu^+_{D_0}(\gamma\subset\omega^+).
\end{equation*}
With probability at least \(q\) there is an essential circuit in \(\omega^+\) in \(U_0\) under \(\Ppl\). Given the outermost one, which bounds an even domain \(D'\subset D_0\), the event \(\gamma\subset\omega^+\) has probability \(\mu^+_{D'}(\gamma\subset\omega^+)\ge\mu^+_{D_0}(\gamma\subset\omega^+)\). So \(\Ppl(\gamma\subset\omega^+)\ge q\,\mu^+_{D_0}(\gamma\subset\omega^+)\). The same holds for \(\beta'\) in place of \(\gamma'\) and for \(\beta\) in place of \(\gamma\). This gives \eqref{eq:four}.

So the left side of \eqref{eq:swap4} lies in \([q^2,q^{-2}]\). Let \(D\uparrow\Z^2\). By Lemma~\ref{lem:B2} the event \(\mathrm{Db}\) has conditional probability at least \(a_0\) given each of the events \(F_{\mathrm{in}}\cap F_{\mathrm{out}}\), \(F_{\mathrm{in}}\), \(F_{\mathrm{out}}\) and without condition. If one of the first three events had probability zero, the corresponding statement would be empty. But \(\Ppl(F_{\mathrm{in}})>0\) by assumption, \(\Ppl(F_{\mathrm{out}})>0\) by the induction hypothesis, and then \(\Ppl(F_{\mathrm{in}}\cap F_{\mathrm{out}})>0\) by \eqref{eq:swap4}. So
\begin{equation*}
 a_0^2q^2\le\frac{\Ppl(F_{\mathrm{in}}\cap F_{\mathrm{out}})}{\Ppl(F_{\mathrm{in}})\,\Ppl(F_{\mathrm{out}})}\le a_0^{-2}q^{-2},
\end{equation*}
and the induction hypothesis for \(R_2,\dots,R_n\) completes the proof.
\end{proof}

\section{Approximate harmonicity}\label{app:h}

In this appendix we prove input \inp H at a fixed \(c\in[\sqrt3,2)\). The strategy is that of \cite[Sections~5, 7 and~8.1]{ADHLM}. Several steps there need an additional argument, and these steps are spread over the proof. So we go through the whole proof and only quote what we use without change. The main points at which the text below differs from \cite{ADHLM} are the following.
\begin{itemize}
\item In the proof of \cite[Lemma~7.4, p.~40]{ADHLM} a second moment is needed under a condition on the heights on several separate sets. The cited \cite[Lemma~4.1, p.~21]{ADHLM} does not contain this case. We prove it in Section~\ref{app:Ccond}.
\item The proof of \cite[Lemma~5.3, pp.~27--28]{ADHLM} uses a domain whose boundary consists of four arcs with alternating signs. There the inside is not independent of the outside. We compare the possible connections outside in Lemma~\ref{lem:quad}.
\item The harmonicity statement \cite[(113), p.~37]{ADHLM} is quoted from a result about continuum limits. We derive it from \inp{P2}.
\item In the last step on \cite[p.~42]{ADHLM} the product of two bounds is \(M\) and not \(\epsilon\), in the notation there. We use two different constants.
\item We prove convergence in \(L^q\) and for a \(\sigma\)-algebra that contains all heights outside the box (Section~\ref{app:Cend}). The paper \cite{ADHLM} states \cite[(29), p.~13]{ADHLM} without a proof.
\end{itemize}

\emph{Units.} Let \(\delta=1/R\). In this appendix lengths are measured in units of \(R\), so faces have side \(\delta\), and we consider \(\delta\to0\). By translation invariance we take \(x\) to be the face at the origin. We write \(\Lambda_s\) for the set of faces in \([-s,s]^2\) and \(\mathsf D=D_Rh(x)\). It depends on the heights in \(\Lambda_{1+\delta}\). Let \(\mathsf D_2\) be the conditional mean of \(\mathsf D\) under \(\Ppl\) given \(h\) modulo \(4\) outside \(\Lambda_2\). By Section~\ref{ssec:gibbs} it is a function of the differences of \(h\) on the boundary layer of \(\Lambda_2\). For \(\eta\in(0,\frac1{10})\) let
\begin{equation}\label{eq:rects}
\begin{aligned}
 R_1&=[2+\eta,4-\eta]\times[-4,4],&R_2&=[-2+\eta,2-\eta]\times[2+\eta,4],\\
 R_3&=[-4+\eta,-2-\eta]\times[-4,4],&R_4&=[-2+\eta,2-\eta]\times[-4,-2-\eta],
\end{aligned}
\end{equation}
see Figure~\ref{fig:rects}, and let \(R_i^+\) be the rectangle \(R_i\) enlarged by \(\eta/10\) on each side.

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=0.55]
 \fill[black!12] (-4,-4) rectangle (4,4);
 \fill[white] (-3.7,-3.7) rectangle (3.7,3.7);
 \draw[black!55] (-4,-4) rectangle (4,4);
 \foreach \a/\b/\c/\d in {2.3/-4/3.7/4,-3.7/-4/-2.3/4,-1.7/2.3/1.7/4,-1.7/-4/1.7/-2.3}{\fill[pluscol!14] (\a,\b) rectangle (\c,\d);\draw[pluscol,thick] (\a,\b) rectangle (\c,\d);}
 \draw[black,thick] (-2,-2) rectangle (2,2);
 \draw[black!70] (0,0) circle (1);
 \fill (0,0) circle (0.06);
 \node at (0,-1.5) {\(\Lambda_2\)};
 \node[pluscol] at (3,0) {\(R_1\)}; \node[pluscol] at (0,3.1) {\(R_2\)}; \node[pluscol] at (-3,0) {\(R_3\)}; \node[pluscol] at (0,-3.1) {\(R_4\)};
 \draw[minuscol,very thick] (1.4,2.75) rectangle (2.6,3.45);
 \draw[minuscol,-{Stealth}] (2.65,3.1) .. controls (5,3.4) and (6,2.5) .. (7.6,1.2);
 \begin{scope}[xshift=11cm]
 \draw[black!60] (-2,-4) rectangle (2,4);
 \foreach \x in {-1,0,1}{\draw[black!30,dashed] (\x,-4)--(\x,4);}
 \foreach \y in {-1.33,1.33}{\draw[black!30,dashed] (-2,\y)--(2,\y);}
 \draw[pluscol,very thick] (-1.5,-4) .. controls (-1.2,-2.5) and (-1.8,-1) .. (-1.45,0) .. controls (-1.15,1.5) and (-1.7,2.5) .. (-1.4,4);
 \draw[pluscol,thick] (-2,0.6) .. controls (-1.8,0.9) and (-1.6,0.5) .. (-1.38,0.7);
 \draw[pluscol,very thick] (1.5,-4) .. controls (1.2,-2.5) and (1.75,-1) .. (1.45,0) .. controls (1.2,1.5) and (1.7,2.5) .. (1.45,4);
 \draw[pluscol,thick] (2,-0.5) .. controls (1.8,-0.2) and (1.6,-0.7) .. (1.56,-0.45);
 \draw[pluscol,thick] (-1.42,2.6) .. controls (-0.5,3.1) and (0.5,2.2) .. (1.5,2.7);
 \draw[pluscol,thick] (-1.5,-2.6) .. controls (-0.5,-2.1) and (0.5,-3) .. (1.4,-2.6);
 \node[pluscol] at (0,3.15) {\(\Gamma_{\mathrm{out}}\)}; \node[pluscol] at (0,-3.2) {\(\Gamma_{\mathrm{in}}\)};
 \node[pluscol] at (-0.95,-0.7) {\(\gamma_L\)}; \node[pluscol] at (0.95,-0.7) {\(\gamma_R\)};
 \node at (0,0.4) {\(Q\)};
 \node[right] at (2.1,2.7) {\(T^3\)}; \node[right] at (2.1,0) {\(T^2\)}; \node[right] at (2.1,-2.7) {\(T^1\)};
 \end{scope}
\end{tikzpicture}
\caption{Left: the box \(\Lambda_2\), the circle in \(\mathsf D\), the rectangles \(R_i\) and the ring next to the boundary of \(\Lambda_4\). Right: a tube between \(R_2\) and \(R_1\) (not to scale) with the paths in \(\omega^+\) used in the exchange.}
\label{fig:rects}
\end{figure}

\subsection{Moments under conditions on several sets}\label{app:Ccond}

\begin{lemma}\label{lem:C1}
Let \(B_1,\dots,B_n\) be finite connected sets, each with at least two faces, and let \(\zeta_j\) be data for \(h\) modulo \(4\) on \(B_j\) with oscillation at most \(b\). Suppose that \(E=\bigcap_j\{h\equiv\zeta_j\text{ on }B_j\}\) has positive probability.
\begin{enumerate}
\item[(a)] For every \(\eta\in(0,1)\) there are \(C,a>0\), which depend on \(\eta,n,b\) only, with \(\Ppl(\cD_\eta(Q)\ge t\mid E)\le C\ee^{-at}\) for all boxes \(Q\) and all \(t\ge0\).
\item[(b)] Suppose that no \(B_j\) meets \(\Lambda_2\). Then \(\Epl[|\mathsf D_2|^q\mid E]\le C_{q,n,b}\) for all \(q<\infty\) and all \(\delta\le1\).
\end{enumerate}
The case \(n=0\), in which there is no condition, is included.
\end{lemma}

\begin{proof}
(a) Let \(\mathcal R=\bigcup_jB_j\), and define \(A\), \(O\) and \(\mathcal E\) as in Step~1 of the proof of Lemma~\ref{lem:B2}. Then \(E\in\mathcal E\), and \eqref{eq:star} holds. By \eqref{eq:near} the heights on a component of \(O\) lie in an interval that has length at most \(b+6\) times the number of the sets \(B_j\) in this component. So the heights on \(O\) lie in the union \(\mathcal J\) of at most \(n\) intervals with total length at most \(n(b+6)\). An open edge whose height is not in \(\mathcal J\) is unexplored.

We follow the proof of Proposition~\ref{prop:gap}, but in Steps~1 and~2 we use only the even heights \(\kappa\notin\mathcal J\) between \(\max_Bh\) and \(\min_Ah\). There are at least \(t/2-C\) of them, with \(C=C(n,b)\). In Step~2 we find a \(z\) and at least \((t/2-C)/J_0\) values of this kind for which there is a path from \(S_z(d)\) to the boundary of \(S_z(3d)\). Let \(\kappa_\pm\) be the largest and the smallest of these values. In Step~3 we get for every even \(\kappa\) between \(\kappa_-\) and \(\kappa_+\) a path \(\Gamma\) of height \(\kappa\), and these paths are ordered. The even numbers between \(\kappa_-\) and \(\kappa_+\) that are not in \(\mathcal J\) form at most \(n+1\) blocks of consecutive even numbers. One block has at least \(J=((t/2-C)/J_0-2)/(n+1)\) elements. The corresponding paths are alternating and consist of unexplored edges. By Step~4 one of at most \(4J_0\) rectangles has \(J/5-1\) alternating ordered crossings that consist of unexplored edges. By \eqref{eq:star} the conditional probability of this given \(\mathcal E\) with \(A=a\) is at most the probability of \(\cX\ge J/5-1\) under \(\Ppl(\,\cdot\mid\partial a\subset\omega^+)\). As \(\{\partial a\subset\omega^+\}\) is a plus event, Lemma~\ref{lem:cross} gives a bound that does not depend on \(a\).

(b) The event \(E\) is determined by \(h\) modulo \(4\) outside \(\Lambda_2\). So for sets \(\Lambda\subset\Lambda_2\) the conditional laws in Section~\ref{ssec:gibbs} are the same for \(\Ppl(\,\cdot\mid E)\) and for \(\Ppl\). The proofs of Lemmas~\ref{lem:ref}, \ref{lem:collar} and~\ref{lem:center} use only these conditional laws and Proposition~\ref{prop:gap}. By (a) they hold for \(\Ppl(\,\cdot\mid E)\), for boxes \(Q_{2s}(y)\subset\Lambda_2\), with constants that depend on \(n\) and \(b\). Now the proof of Corollary~\ref{cor:defectbound}, with \(\Lambda_2\) in place of \(Q\) and with boxes \(Q_{2s}(y)\) of side at least \(1\) for the faces \(y\) in \(\Lambda_{1+\delta}\), gives (b).
\end{proof}

\subsection{Conditioning on four separate sets}\label{app:Cfour}

\begin{proposition}\label{prop:C2}
Let \(\eta\in(0,\frac1{10})\), \(b<\infty\) and \(\epsilon>0\). There is \(\delta_0>0\) such that for \(\delta<\delta_0\) the following holds. Let \(A_i\subset R_i^+\), \(i\le4\), be connected sets of faces of diameter at least \(1\), and let \(\zeta_i\) be data on \(A_i\) of positive probability with oscillation at most \(b\). Then
\begin{equation*}
 \bigl|\Epl\bigl[\mathsf D\ \big|\ h\equiv\zeta_i\text{ on }A_i,\ i\le4\bigr]\bigr|\le\epsilon .
\end{equation*}
\end{proposition}

This is \cite[Theorem~2.2, p.~11]{ADHLM}. We write \(\mathsf v\) for one of the vectors \((\pm2,0)\), \((0,\pm2)\), \((\pm2,\pm2)\). For \(z=(z_1,\dots,z_4)\) with \(z_i\in2\delta\Z^2\) let \(E_i(z)\) be the event that the translate of \(h\) by \(-z_i\) agrees with \(\zeta_i\) on \(A_i\). It is an event on the set \(A_i+z_i\), and by translation invariance \(\Ppl(E_i(z))=\Ppl(E_i(0))\). Let \(E(z)=\bigcap_iE_i(z)\). We consider only bounded \(z\), \(|z|\le200\), for which the rectangles \(R_i^++z_i\) have mutual distance at least \(\eta/2\) and distance at least \(\eta/2\) from \(\Lambda_2\). By Proposition~\ref{prop:B}
\begin{equation}\label{eq:Ez}
 C^{-1}\prod_i\Ppl(E_i(0))\le\Ppl(E(z))\le C\prod_i\Ppl(E_i(0)),
\end{equation}
with \(C=C(\eta,b)\). In particular \(\Ppl(E(z))>0\). Similar bounds hold for the sets \(A_i+z_i\) together with their reflections in a line \(\ell\), if all sets have distance at least \(\eta/8\) from \(\ell\).

\begin{lemma}[Last position]\label{lem:C3}
Suppose that a horizontal line has distance at least \(\eta/4\) from \(\Lambda_2\) and from all \(R_i^++z_i\), that \(\Lambda_2\) lies above it, and the rectangles below it. Then \(|\Epl[\mathsf D\mid E(z)]|\le\varepsilon(\delta)\), where \(\varepsilon(\delta)\to0\) as \(\delta\to0\), uniformly in \(A_i\), \(\zeta_i\) with the given \(\eta,b\), and in \(z\).
\end{lemma}

\begin{proof}
Move the line by at most \(\delta\) to a line \(\ell\) through centres of faces. By \eqref{eq:specrep} with \(X=\mathsf D\), \(Y=\one_{E(z)}\) and \(n=0\),
\begin{equation*}
 \Epl[\mathsf D\,\one_{E(z)}]^2\le\Epl[\mathsf D\mathsf D^\dagger]\ \Ppl(E(z)\cap E(z)^\dagger)\le C\,\Epl[\mathsf D\mathsf D^\dagger]\ \Ppl(E(z))^2 .
\end{equation*}
The second inequality is Proposition~\ref{prop:B} for eight sets and \eqref{eq:Ez}. It remains to show that \(\Epl[\mathsf D\mathsf D^\dagger]\to0\) uniformly in \(\ell\). Let \(0^\dagger\) and \(w^\dagger\) be the reflections of \(0\) and \(w\). By \eqref{eq:defect}, \(\Epl[\mathsf D\mathsf D^\dagger]\) is the average over \(v,w\) in the unit circle of
\begin{equation*}
 \Epl\bigl[(h_\delta(0)-h_\delta(v))\,(h_\delta(0^\dagger)-h_\delta(w^\dagger))\bigr],
\end{equation*}
up to changes of the arguments by at most \(\delta\). The points \(0,v\) are at distance at least \(\eta/4\) from \(\ell\) on one side, and \(0^\dagger,w^\dagger\) on the other side. So all tuples stay in one compact set of tuples that is allowed in \inp{P2}. Hence this expectation is \(K(0,0^\dagger)-K(0,w^\dagger)-K(v,0^\dagger)+K(v,w^\dagger)+o(1)\), uniformly in \(v,w,\ell\). The functions \(K(\cdot,0^\dagger)\) and \(K(\cdot,w^\dagger)\) are harmonic near the closed unit disc. So the average over \(v\) is \(o(1)\).
\end{proof}

The value of \(\sigma^2\) plays no role here, because \(\sigma^2\) is a common factor of the four terms.

\begin{lemma}[One push]\label{lem:C4}
Let \(I\subset\{1,2,3,4\}\), and let \(L\) be a line orthogonal to \(\mathsf v\). Suppose that \(\Lambda_2\) and the \(R_i^++z_i\) with \(i\notin I\) lie on the negative side of \(L\), the \(R_i^++z_i\) with \(i\in I\) lie on the positive side, the side to which \(\mathsf v\) points, and all these sets have distance at least \(\eta/4\) from \(L\). Let \(z+\lambda\mathsf v_I\) be the position in which \(z_i\) is replaced by \(z_i+\lambda\mathsf v\) for \(i\in I\). Let \(0<\lambda_-<\lambda_+\le100\). For every \(\epsilon>0\) there are \(\epsilon',\delta_0>0\), which depend on \(\epsilon,\eta,b,\lambda_\pm\) only, such that for \(\delta<\delta_0\)
\begin{equation*}
 \sup_{\lambda\in[\lambda_-,\lambda_+]\cap\delta\Z}\bigl|\Epl[\mathsf D\mid E(z+\lambda\mathsf v_I)]\bigr|\le\epsilon'\quad\text{implies}\quad\bigl|\Epl[\mathsf D\mid E(z)]\bigr|\le\epsilon .
\end{equation*}
\end{lemma}

\begin{proof}
Move \(L\) by at most \(2\delta\) to a line as in Proposition~\ref{prop:spectralrep}. The distances below change by at most \(2\delta\). Let \(E_+(z)=\bigcap_{i\in I}E_i(z)\) and \(E_-=\bigcap_{i\notin I}E_i(z)\). Let \(s=\delta\lfloor\eta/(40\delta)\rfloor\). The translation by \(-s\mathsf v\) moves the sets with \(i\in I\) by less than \(\eta/10\), so they stay on the positive side of \(L\) at distance at least \(\eta/8\). For \(\lambda\in\delta\Z\), \(\lambda\ge-s\), the event \(E(z+\lambda\mathsf v_I)\) is determined outside \(\Lambda_2\). So we may replace \(\mathsf D\) by \(\mathsf D_2\), and by \eqref{eq:specrep} with \(X=\mathsf D_2\one_{E_-}\), \(Y=\one_{E_+(z-s\mathsf v_I)}\) and \(n=(\lambda+s)/\delta\)
\begin{equation}\label{eq:pushrep}
 \Epl[\mathsf D\,\one_{E(z+\lambda\mathsf v_I)}]=\int_{[0,1]}t^{(\lambda+s)/\delta}\,\dd\varpi(t),\qquad\|\varpi\|^2\le\Epl[XX^\dagger]\,\Epl[YY^\dagger].
\end{equation}
It is important here that \(\Lambda_2\), and not only the support of \(\mathsf D\), lies on the negative side of \(L\), because \(\mathsf D_2\) depends on the heights next to \(\Lambda_2\).

By Proposition~\ref{prop:B}, \(\Epl[YY^\dagger]\le C\prod_{i\in I}\Ppl(E_i(0))^2\). By the inequality of Cauchy and Schwarz and the symmetry under reflection,
\begin{equation*}
 \Epl[XX^\dagger]\le\Ppl(E_-\cap E_-^\dagger)\ \Epl\bigl[\mathsf D_2^2\mid E_-\cap E_-^\dagger\bigr]\le C\prod_{i\notin I}\Ppl(E_i(0))^2 .
\end{equation*}
We used Proposition~\ref{prop:B} for the first factor and Lemma~\ref{lem:C1}(b) for the second one. The condition is on at most eight sets, none of which meets \(\Lambda_2\). With \eqref{eq:Ez} we get \(\|\varpi\|\le C\,\Ppl(E(z))\). So
\begin{equation*}
 \phi(\lambda)=\Ppl(E(z))^{-1}\int_{[0,1]}t^{(\lambda+s)/\delta}\,\dd\varpi(t)
\end{equation*}
is holomorphic for \(\operatorname{Re}\lambda>-s\) and bounded by a constant \(C(\eta,b)\). For \(\lambda\in\delta\Z\) with \(0\le\lambda\le\lambda_+\) it equals \(\Epl[\mathsf D\mid E(z+\lambda\mathsf v_I)]\) times \(\Ppl(E(z+\lambda\mathsf v_I))/\Ppl(E(z))\), and the last ratio is between two positive constants by \eqref{eq:Ez}.

Suppose that the lemma is false. Then there are \(\epsilon>0\), \(\delta_j\to0\) and data \(z,A_i,\zeta_i,L\) for each \(j\), with the same \(I\) and \(\mathsf v\), such that the corresponding functions \(\phi_j\) satisfy \(\sup_{[\lambda_-,\lambda_+]\cap\delta_j\Z}|\phi_j|\to0\) and \(|\phi_j(0)|\ge\epsilon\). By Montel's theorem a subsequence converges locally uniformly on \(\{\operatorname{Re}\lambda>-\eta/50\}\). The limit vanishes on \([\lambda_-,\lambda_+]\), hence everywhere. This contradicts \(|\phi_j(0)|\ge\epsilon\).
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:C2}]
We move the rectangles by eight successive pushes to a position as in Lemma~\ref{lem:C3}. Table~\ref{tab:push} gives the rectangle that is pushed, the vector \(\mathsf v\), the size \(\lambda^{(j)}\), the resulting position of the rectangle for the value \(\lambda^{(j)}\), and the linear form whose level line is the separating line \(L\). The numbers are for \(\eta=0\). In each row the value of the form on the pushed rectangle before the push is larger than on \(\Lambda_2\) and on all other rectangles. For the pushes \(1,2,5\) and for the final horizontal line \(y=-2-\eta/2\) the gap is at least \(2\cdot\frac{9\eta}{20}\) with the rectangles \(R_i^+\). For the other pushes it is at least \(1\). So the conditions of Lemma~\ref{lem:C4} hold, also if each \(\lambda^{(j)}\) is replaced by a number \(\lambda_j\) with \(|\lambda_j-\lambda^{(j)}|\le\frac1{100}\). In all positions the rectangles have mutual distance at least \(\eta/2\).

Given \(\epsilon\), Lemma~\ref{lem:C4} with \(\lambda_\pm=\lambda^{(1)}\pm\frac1{100}\) gives \(\epsilon_1\). Applying it to the second push with \(\epsilon_1\) in place of \(\epsilon\) gives \(\epsilon_2\), and so on up to \(\epsilon_8\). These numbers do not depend on the positions. By Lemma~\ref{lem:C3} the conditional mean of \(\mathsf D\) is at most \(\epsilon_8\) in all final positions, for small \(\delta\). Going back through the eight steps gives the bound \(\epsilon\) for \(z=0\).
\end{proof}

\begin{table}[t]
\centering\small
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}clccccc@{}}
\toprule
\(j\)&set&\(\mathsf v\)&\(\lambda^{(j)}\)&position after the push&form&values: set / others\\
\midrule
1&\(R_3\)&\((-2,0)\)&5&\([-14,-12]\times[-4,4]\)&\(-x\)&\(\ge2\) / \(\le2\)\\
2&\(R_1\)&\((2,0)\)&5&\([12,14]\times[-4,4]\)&\(x\)&\(\ge2\) / \(\le2\)\\
3&\(R_3\)&\((-2,-2)\)&5&\([-24,-22]\times[-14,-6]\)&\(-x-y\)&\(\ge8\) / \(\le6\)\\
4&\(R_1\)&\((2,-2)\)&5&\([22,24]\times[-14,-6]\)&\(x-y\)&\(\ge8\) / \(\le6\)\\
5&\(R_2\)&\((0,2)\)&10&\([-2,2]\times[22,24]\)&\(y\)&\(\ge2\) / \(\le2\)\\
6&\(R_2\)&\((2,2)\)&14&\([26,30]\times[50,52]\)&\(x+y\)&\(\ge20\) / \(\le18\)\\
7&\(R_2\)&\((2,0)\)&34&\([94,98]\times[50,52]\)&\(x\)&\(\ge26\) / \(\le24\)\\
8&\(R_2\)&\((2,-2)\)&30&\([154,158]\times[-10,-8]\)&\(x-y\)&\(\ge42\) / \(\le38\)\\
\bottomrule
\end{tabular}
\caption{The eight pushes, for \(\eta=0\). At the end all rectangles lie in \(\{y\le-2\}\).}
\label{tab:push}
\end{table}

\subsection{Four alternating arcs}\label{app:Cquad}

Let \(P\) be the closed region bounded by a self-avoiding circuit of \(\ev\) that consists of four paths \(\gamma_1,t,\gamma_2,u\) in this cyclic order and of four edges \(f_1,\dots,f_4\) that join \(\gamma_1\) to \(t\), \(t\) to \(\gamma_2\), \(\gamma_2\) to \(u\) and \(u\) to \(\gamma_1\). Suppose that \(\gamma_1\cup\gamma_2\subset\omega^+\) and \(t\cup u\subset\omega^-\). Then the edges \(f_i\) are closed.

\begin{lemma}\label{lem:quad}
Let \(\mu=\mu_D^+\) for a large even domain \(D\), and let \(\mathcal O\) be the even spins and the edges outside \(P\), with \(\gamma_1\cup\gamma_2\subset\omega^+\) and \(t\cup u\subset\omega^-\). Let \(X\) be an event that is determined by the even spins and the edges in \(P\), and that is contained in the event that \(\gamma_1\) and \(\gamma_2\) are connected in \(P\) by \(\omega^+\). Then \(\mu(X\mid\mathcal O)\ge\nu_P(X)\), where \(\nu_P(X)\) is the value of \(\mu(X\mid\mathcal O)\) if \(t\) and \(u\) are connected outside \(P\) by \(\omega^-\). It is the same for all such \(\mathcal O\).
\end{lemma}

\begin{proof}
By \eqref{eq:markweights} the odd spins have to be constant on the components of the complement of \(\omega\) and are free otherwise. The inside and the outside of \(P\) are coupled only through the four closed edges \(f_i\), which are crossed by the components. The components inside \(P\) that contain a crossing point with some \(f_i\) define a partition \(\pi\) of \(\{1,2,3,4\}\), and the components outside define a partition \(\pi'\). The number of components of the complement of \(\omega\) is a function of the inside plus a function of the outside plus the number \(|\pi\vee\pi'|\) of blocks of the join. So the sum over the odd spins gives a factor \(2^{|\pi\vee\pi'|}\), and all other factors depend only on the inside or only on the outside.

Let \(K\) be the component of \(\omega\cap P\) that contains \(t\). If it does not contain \(u\), a path along its boundary joins the crossing points of \(f_1\) and \(f_2\) inside \(P\) without meeting \(\omega\). The same holds for the other three arcs. Therefore \(\pi=\{12\mid34\}\) if \(\gamma_1\) and \(\gamma_2\) are connected inside, \(\pi=\{14\mid23\}\) if \(t\) and \(u\) are connected inside, and \(\pi=\{1234\}\) if neither holds. Both cannot hold. The same is true for \(\pi'\), for connections outside. Let \(a,b,g\) be the sums of the inner weights, without the factor \(2^{|\pi\vee\pi'|}\), in the three cases, and let \(a_X\le a\) be the part of \(X\). Then
\begin{equation*}
 \mu(X\mid\mathcal O)=\frac{4a_X}{4a+2b+2g},\qquad\frac{2a_X}{2a+4b+2g},\qquad\frac{2a_X}{2a+2b+2g}
\end{equation*}
if \(\pi'\) is \(\{12\mid34\}\), \(\{14\mid23\}\), \(\{1234\}\), respectively. The second value is the smallest one.
\end{proof}

\subsection{Strong mixing}\label{app:Cmix}

Let \(R_i^{\mathrm{in}}\) be the set of faces in \(R_i\) at distance at least \(\eta\) from the complement of \(R_i\). As in \cite[Sections~3.5 and~5]{ADHLM} we explore in \(R_i\setminus R_i^{\mathrm{in}}\) all interfaces between \(\omega^+\) and its dual that start on the boundary of \(R_i^{\mathrm{in}}\), up to their first exit from \(R_i\setminus R_i^{\mathrm{in}}\). For the edges next to these interfaces we reveal whether they belong to \(\omega^+\), and for the faces next to them \(h\) modulo \(4\). Let \(\mathsf F_i\) be the 8-connected component of the complement of the explored faces and of \(R_i^{\mathrm{in}}\) that contains \(\Lambda_2\). Let \(\mathcal D\) consist of the sets \(\mathsf F_1,\dots,\mathsf F_4\), of \(h\) modulo \(4\) on their complements, and of the edges of \(\omega^+\) in the complements. Here an edge of \(\ev\) is said to be in the complement of \(\mathsf F_i\) if its two ends and at least one of the two odd faces next to it are in the complement. This includes all edges of \(\omega^+\) next to the explored interfaces. Let \(\mathcal U=\Lambda_4\setminus\Lambda_{4-\eta}\), and let \(\mathcal E_\eta\) consist of \(\mathcal D\) and of \(h\) modulo \(4\) on \(\mathcal U\). Both are determined outside \(\Lambda_{2+\eta/2}\).

\begin{proposition}\label{prop:C5}
For every \(\epsilon\in(0,1)\) there are \(\eta,\delta_0>0\) and, for \(\delta<\delta_0\), a set of values of \(\mathcal E_\eta\), called successful, with \(\Ppl(\mathcal E_\eta\text{ is successful})\ge1-\epsilon\) and the following property. For a successful value, the conditional laws of \(h\) modulo \(4\) on \(\Lambda_{2+\eta/2}\) given \(\mathcal E_\eta\) and given \(\mathcal D\) differ by at most \(\epsilon\) in total variation.
\end{proposition}

This is \cite[Proposition~5.1, p.~26]{ADHLM}. We divide the proof into four steps.

\emph{Step 1: tubes.} Consider the corridor \([2-2\eta,2+2\eta]\times[2+2\eta,4-\eta]\) between \(R_2\) and \(R_1\), and its three images under reflections in the coordinate axes. For \(\bar\tau\ge1\) we put in each corridor \(m_\eta\ge a/(\bar\tau\eta)\) rectangles, called tubes, of width \(4\eta\) and height \(6\bar\tau\eta\), at mutual distance at least \(\eta\). Let \(T\) be a tube in the first corridor. We cut it into four vertical strips \(T_1,\dots,T_4\) of width \(\eta\), from left to right, and into three horizontal slabs \(T^1,T^2,T^3\) of height \(2\bar\tau\eta\), from below. Then \(T_1\subset R_2\setminus R_2^{\mathrm{in}}\), and the left side of \(T_1\) lies on the boundary of \(R_2^{\mathrm{in}}\). Similarly \(T_4\subset R_1\setminus R_1^{\mathrm{in}}\), and its right side lies on the boundary of \(R_1^{\mathrm{in}}\). The tube is \emph{susceptible} if \(T_1\) contains a component of \(\omega^+\cap T_1\) that meets the top, the bottom and the left side of \(T_1\), and if \(T_4\) contains a component that meets the top, the bottom and the right side of \(T_4\). Then let \(\gamma_L\) be the left-most path in \(\omega^+\cap T_1\) from the bottom to the top, and \(\gamma_R\) the right-most one in \(T_4\). A susceptible tube is \emph{compatible} if \(\omega^+\) contains paths from \(\gamma_L\) to \(\gamma_R\) in \(T^1\) and in \(T^3\).

\begin{lemma}\label{lem:C6}
There are \(q,a>0\), which depend on \(c\) only, such that the following holds for \(\bar\tau\ge1\), \(\eta<\frac1{10}\) and small \(\delta\).
\begin{enumerate}
\item[(a)] Given all spins and edges in the other tubes, \(T\) is susceptible with probability at least \(q^{\bar\tau}\).
\item[(b)] Given that \(T\) is susceptible, given all spins and edges in \(T\) on or to the left of \(\gamma_L\) and on or to the right of \(\gamma_R\), and given any spins and edges outside \(T\), \(T\) is compatible with probability at least \(1-2(1-q)^{a\bar\tau}\).
\end{enumerate}
\end{lemma}

\begin{proof}
(a) A condition on all spins and edges in finitely many tubes is a lattice event. Put \(\rho=\eta/8\), and let \(z\) run with spacing \(\rho/2\) through the vertical middle lines of \(T_1\) and \(T_4\), extended by \(\eta/4\) at both ends, and through a horizontal segment from each of them to the left side of \(T_1\) and to the right side of \(T_4\). There are at most \(C\bar\tau\) points. The boxes \(Q_{2\rho}(z)\) do not meet the other tubes. By \inp{R2} and \inp{R3} there are circuits in \(\omega^+\) in all \(Q_{2\rho}(z)\setminus Q_\rho(z)\) around \(Q_\rho(z)\), with probability at least \(p^{C\bar\tau}\). As in the last part of the proof of Lemma~\ref{lem:cross}, they contain the required components.

(b) Let \(\mathcal A\) be the lattice event of the condition. Let \(t\) and \(u\) be paths of \(\ev\) that lead inside \(T\) from a neighbour of \(\gamma_L\) to a neighbour of \(\gamma_R\), at distance about \(\eta\) from the bottom and from the top of \(T\). Together with the parts \(\gamma_L',\gamma_R'\) of \(\gamma_L,\gamma_R\) between them and with four edges they bound a region \(P\) as in Lemma~\ref{lem:quad}. Let \(\pi\) be a path of \(\ev\) that starts at \(t\), leaves \(T\) through the part of the bottom that belongs to \(T_2\cup T_3\), goes around \(T\) at distance at least \(\eta\), enters \(T\) through the top, and ends at \(u\). Let \(X\) be the event that \(\omega^+\) contains paths from \(\gamma_L'\) to \(\gamma_R'\) in \(P\cap T^1\) and in \(P\cap T^3\). It is increasing, and \(\{t\cup u\subset\omega^-\}\) is decreasing. By \inp{R2} and Lemma~\ref{lem:quad}
\begin{equation*}
 \Ppl(X\mid\mathcal A)\ge\Ppl(X\mid\mathcal A,\ t\cup u\subset\omega^-)\ge\nu_P(X)=\Ppl\bigl(X\mid\gamma_L'\cup\gamma_R'\subset\omega^+,\ t\cup u\cup\pi\subset\omega^-\bigr).
\end{equation*}
Lemma~\ref{lem:quad} was stated for \(\mu_D^+\) and for a complete configuration outside \(P\). We average over the configurations outside that are compatible with \(\mathcal A\), and let \(D\uparrow\Z^2\).

Let \(Y\) be the event that \(\omega^+\) contains a path from the left to the right side of \(T\) in \(T^1\) and one in \(T^3\), both between \(t\) and \(u\) and at distance at least \(\eta/2\) from \(t\cup u\). Such a path contains a path from \(\gamma_L\) to \(\gamma_R\), because \(\gamma_L\) and \(\gamma_R\) cross \(T\) vertically. So \(Y\cap\{\gamma_L'\cup\gamma_R'\subset\omega^+\}\subset X\). Both events are increasing, and by \inp{R2}
\begin{equation*}
 \nu_P(X)\ge\Ppl\bigl(Y\mid t\cup u\cup\pi\subset\omega^-\bigr).
\end{equation*}
In \(T^1\) and in \(T^3\) there are at least \(a\bar\tau\) disjoint horizontal blocks of width \(4\eta\) and height \(\eta\) between \(t\) and \(u\), at distance at least \(\eta/2\) from \(t\cup u\). In each of them a chain of boundedly many circuits around boxes of side \(\eta/8\) along the middle line, extended by \(\eta/4\) at both ends, gives a path from left to right. By \inp{R2} and \inp{R3} this has probability at least a constant \(q\), given the configuration in the other blocks and given \(t\cup u\cup\pi\subset\omega^-\). So the last probability is at least \(1-2(1-q)^{a\bar\tau}\).
\end{proof}

\emph{Step 2: the good event.} Let \(H\) be the event that every corridor contains a susceptible tube, and that in every corridor the susceptible tube with the largest distance from \(\Lambda_2\), denoted by \(T_*\), is compatible. The event that a given tube is \(T_*\) is determined by the spins and edges in the other tubes and, in the tube itself, on the outer sides of \(\gamma_L\) and \(\gamma_R\). So by Lemma~\ref{lem:C6}
\begin{equation*}
 \Ppl(H^c)\le4(1-q^{\bar\tau})^{m_\eta}+8(1-q)^{a\bar\tau}.
\end{equation*}
Given \(\epsilon\), we choose first \(\bar\tau\) large and then \(\eta\) small, so that \(\Ppl(H^c)\le\epsilon^2\). By Markov's inequality, with probability at least \(1-2\epsilon\) the value of \(\mathcal E_\eta\) is such that
\begin{equation}\label{eq:goodH}
 \Ppl(H\mid\mathcal E_\eta)\ge1-\epsilon\qquad\text{and}\qquad\Ppl(H\mid\mathcal D)\ge1-\epsilon .
\end{equation}
These are the successful values.

\emph{Step 3: the tubes are determined by \(\mathcal D\).} We claim that the set of susceptible tubes, and for these \(\gamma_L\) and \(\gamma_R\), are functions of \(\mathcal D\). It suffices to consider \(T_1\) for a tube in the first corridor. Suppose that \(T_1\) contains a component as in the definition.

First, every edge \(e\) of \(\gamma_L\) lies next to an explored interface. As \(\gamma_L\) is the left-most path, the odd face to the left of \(e\) is connected to the left side of \(T_1\) by a path in \(T_1\) that does not cross \(\omega^+\). Let \(\mathcal K^*\) be the dual cluster of this face in \(R_2\setminus R_2^{\mathrm{in}}\), and \(\mathcal K\) the cluster of \(\gamma_L\) in \(\omega^+\) in the same region. Both touch the boundary of \(R_2^{\mathrm{in}}\). Consider the interface between \(\mathcal K\) and \(\mathcal K^*\) that passes through \(e\). If it were a closed curve, or a curve with both ends on the outer boundary, it would separate one of the two clusters from the boundary of \(R_2^{\mathrm{in}}\). So it has an end on this boundary, and it is explored.

Second, the explored edges contain a path in \(T_1\) from the left side to \(\gamma_L\). Let \(y\) be the highest point of the left side that is connected to \(\gamma_L\) in \(\omega^+\cap T_1\). Consider the interface that starts on the left side immediately above \(y\), with \(\omega^+\) below it. Follow it until it touches \(\gamma_L\) or leaves \(T_1\). As long as it stays in \(T_1\), the edges of \(\omega^+\) next to it are connected to \(y\) in \(T_1\). It cannot return to the left side above \(y\), by the choice of \(y\). If it returned to the left side below \(y\), or left \(T_1\) through the bottom, it would separate \(y\) from \(\gamma_L\) in \(T_1\). If it left through the top, there would be a path in \(\omega^+\cap T_1\) from the bottom to the top that is not to the right of \(\gamma_L\) and different from it. So it touches \(\gamma_L\), and the edges of \(\omega^+\) next to it give the path.

So \(T_1\) contains a component as in the definition if and only if the explored edges of \(\omega^+\) in \(T_1\) contain one, and \(\gamma_L\) is the left-most path in the explored edges. This proves the claim. In particular the tubes \(T_*\) and the paths \(\gamma_L,\gamma_R\) in them are the same for the conditions on \(\mathcal E_\eta\) and on \(\mathcal D\).

\emph{Step 4: exchange.} Suppose that \(H\) occurs. In each \(T_*\) let \(\Gamma_{\mathrm{in}}\) be the path from \(\gamma_L\) to \(\gamma_R\) in \(\omega^+\) in the slab closest to \(\Lambda_2\) that is closest to \(\Lambda_2\), and let \(\Gamma_{\mathrm{out}}\) be the corresponding path in the third slab that is farthest from \(\Lambda_2\). Let \(Q_*\) be the even domain bounded by \(\Gamma_{\mathrm{in}}\), \(\Gamma_{\mathrm{out}}\) and by parts of \(\gamma_L\) and \(\gamma_R\). Its boundary lies in \(\omega^+\). The explored interfaces start outside \(Q_*\) and cannot cross \(\omega^+\). So no face in the interior of \(Q_*\) is explored. Two odd faces in the interior of \(Q_*\) are joined by steps across interior edges, that is, between faces that share a corner. Steps across an edge of \(\Gamma_{\mathrm{in}}\) in \(T_2\cup T_3\) lead on to faces that are not in any \(R_i\). So the interior of \(Q_*\) is contained in all \(\mathsf F_i\). Both odd faces next to an interior edge of \(Q_*\) are in the interior, so \(\mathcal D\) does not contain the state of such an edge, even if its two ends lie on \(\gamma_L\). So a change of the configuration in the interior of \(Q_*\) does not change \(\mathcal D\).

Let \(\mathfrak i\) be the marked configuration in the part of \(\bigcap_i\mathsf F_i\) that is separated from infinity by the four paths \(\Gamma_{\mathrm{in}}\), including these paths. It contains \(\Lambda_{2+\eta/2}\). Let \(\mathfrak o\) be the marked configuration in the part on the other side of the four paths \(\Gamma_{\mathrm{out}}\), including these paths and \(\mathcal U\). The event that \(\Gamma_{\mathrm{in}}\) is a given path depends only on \(\mathfrak i\), and the event that \(\Gamma_{\mathrm{out}}\) is a given path depends only on \(\mathfrak o\). As \(\Gamma_{\mathrm{in}}\) and \(\Gamma_{\mathrm{out}}\) lie in different slabs, every \(\mathfrak i\) can be combined with every \(\mathfrak o\). The two parts and the domains \(Q_*\) touch each other only along edges of \(\omega^+\) and along the set described by \(\mathcal D\). Edges in \(\omega^+\) have weight one for all odd spins next to them. So for a given value of \(\mathcal D\)
\begin{equation}\label{eq:kernel}
 \Ppl(\mathfrak i\mid\mathfrak o,\mathcal D,H)=\frac{w(\mathfrak i)\prod_*Z(Q_*(\mathfrak i,\mathfrak o))}{\sum_{\mathfrak i'}w(\mathfrak i')\prod_*Z(Q_*(\mathfrak i',\mathfrak o))},
\end{equation}
where \(w(\mathfrak i)\) is a weight, \(Z(Q)\) is the sum of the weights in \(Q\) with \(\partial Q\subset\omega^+\), and the product is over the four corridors. As the heights on \(\mathcal U\) are part of \(\mathfrak o\), \eqref{eq:kernel} is also the conditional law of \(\mathfrak i\) given \(\mathfrak o\), \(\mathcal E_\eta\) and \(H\). We write \(\mathsf k(\mathfrak i\mid\mathfrak o)\) for it.

By \cite[Lemma~4.6, p.~24]{ADHLM}, for each corridor
\begin{equation*}
 \mathsf q^{2}\le\frac{Z(Q_*(\mathfrak i,\mathfrak o))\,Z(Q_*(\mathfrak i',\mathfrak o'))}{Z(Q_*(\mathfrak i,\mathfrak o'))\,Z(Q_*(\mathfrak i',\mathfrak o))}\le\mathsf q^{-2},
\end{equation*}
where \(\mathsf q\) is the \(\Ppl\)-probability that \(\omega^+\) contains a path from \(\gamma_L\) to \(\gamma_R\) in the region between the two paths \(\Gamma_{\mathrm{in}}\) and the two paths \(\Gamma_{\mathrm{out}}\) of \(\mathfrak i,\mathfrak i',\mathfrak o,\mathfrak o'\). This region contains the part of the middle slab \(T^2\) between \(\gamma_L\) and \(\gamma_R\). So \(\mathsf q\) is at least the probability that \(\omega^+\) contains a path from the left to the right side of \(T_*\) in \(T^2\). By \inp{R3} in disjoint blocks, as above, \(\mathsf q\ge1-(1-q)^{a\bar\tau}\). We choose \(\bar\tau\) so large that \(\mathsf q^8\ge1-\epsilon\). Then \(\mathsf k(\mathfrak i\mid\mathfrak o)\,\mathsf k(\mathfrak i'\mid\mathfrak o')\ge(1-\epsilon)\,\mathsf k(\mathfrak i\mid\mathfrak o')\,\mathsf k(\mathfrak i'\mid\mathfrak o)\). Summing over \(\mathfrak i'\) and over \(\mathfrak i\) in a set \(\mathcal F\) we get \(\mathsf k(\mathcal F\mid\mathfrak o)\ge(1-\epsilon)\,\mathsf k(\mathcal F\mid\mathfrak o')\) for all \(\mathfrak o,\mathfrak o'\).

The conditional laws of \(\mathfrak i\) given \(\mathcal E_\eta\) and \(H\), and given \(\mathcal D\) and \(H\), are averages of \(\mathsf k(\,\cdot\mid\mathfrak o)\) over \(\mathfrak o\). So they differ by at most \(\epsilon\) in total variation. For a successful value, \eqref{eq:goodH} shows that the condition \(H\) changes each of the two laws by at most \(\epsilon\). So the laws of \(h\) modulo \(4\) on \(\Lambda_{2+\eta/2}\) given \(\mathcal E_\eta\) and given \(\mathcal D\) differ by at most \(3\epsilon\). As \(\epsilon\) is arbitrary, Proposition~\ref{prop:C5} follows. \qed

\subsection{Proof of input \texorpdfstring{\inp H}{(H)}}\label{app:Cend}

Fix \(\epsilon\in(0,1)\). By Lemma~\ref{lem:C1}(b) with \(n=0\) there is a constant \(C_0\ge1\), which depends on \(c\) only, with \(\Epl[\mathsf D_2^2]\le C_0\). Put
\begin{equation}\label{eq:twoconst}
 K=C_0/\epsilon,\qquad\epsilon'=\epsilon^3/C_0 .
\end{equation}
Let \(\eta\) be as in Proposition~\ref{prop:C5} for \(\epsilon'\) in place of \(\epsilon\). The constant \(K\) does not depend on \(\eta\), so there is no circle in this choice.

\emph{Oscillation.} We show that there is \(b=b(\eta,\epsilon)\) such that with probability at least \(1-\epsilon\) the oscillation of \(h\) on the faces next to the boundary of \(\mathsf F_i\) is at most \(b\), for all \(i\). The boundary of \(\mathsf F_i\) consists of pieces of clusters of \(\omega^+\) and of dual clusters. If there is more than one piece, or if one piece meets both boundaries of \(R_i\setminus R_i^{\mathrm{in}}\), each of these clusters connects the two boundaries of \(R_i\setminus R_i^{\mathrm{in}}\). On a cluster of \(\omega^+\) the height is constant, and on the squares around a dual cluster it takes values in an interval of length \(4\). So if the oscillation exceeds \(b\), there are two paths of adjacent faces in \(R_i\) with diameter at least \(\eta/2\), whose heights differ by at least \(b-20\). Hence \(\cD_{\eta/20}(\Lambda_5)\ge b-20\), and Proposition~\ref{prop:gap} applies. In the remaining case there is only one cluster, and the oscillation is at most \(20\).

\emph{Successful values.} We call a value of \(\mathcal E_\eta\) \emph{good} if it is successful in Proposition~\ref{prop:C5}, the oscillations are at most \(b\), and
\begin{equation*}
 \Epl[\mathsf D_2^2\mid\mathcal E_\eta]\le K,\qquad\Epl[\mathsf D_2^2\mid\mathcal D]\le K .
\end{equation*}
By Markov's inequality each of the last two conditions fails with probability at most \(C_0/K=\epsilon\). So \(\mathcal E_\eta\) is good with probability at least \(1-4\epsilon\).

\emph{The mean given \(\mathcal D\).} We claim that \(|\Epl[\mathsf D\mid\mathcal D]|\le\epsilon\) for good values and small \(\delta\). Let \(S_i\) be the complement of \(\mathsf F_i\) together with all faces that share at least a corner with it. The set \(S_i\) is connected and contained in \(R_i^+\). For an edge \(e\) in the complement of \(\mathsf F_i\) all four faces at the vertex on \(e\) belong to \(S_i\). So given \(h\) modulo \(4\) on \(S_i\), the state of \(e\) is independent of the heights elsewhere. Hence \(\Epl[\mathsf D\mid\mathcal D]\) is an average of the conditional means of \(\mathsf D\) given \(h\) modulo \(4\) on \(\bigcup_iS_i\).

The sets \(S_i\) can be large, and their oscillation need not be bounded. So we pass to their boundaries. Let \(W_i\) be the \(8\)-connected component of the complement of \(S_i\) that contains all faces outside \(R_i^+\), and let \(A_i\) be the set of the faces that are not in \(W_i\) and share at least a corner with a face of \(W_i\). Then \(A_i\subset S_i\), because a face of another \(8\)-connected component of the complement of \(S_i\) does not share a corner with \(W_i\). The complement of \(W_i\) is the union of \(S_i\) and of these other components, and it is connected. By the argument with the boundary line in the proof of Lemma~\ref{lem:collar}, \(A_i\) is connected. It surrounds \(R_i^{\mathrm{in}}\), so its diameter is at least \(1\). Each face of \(A_i\) is at most two steps away from the boundary of \(\mathsf F_i\), so the oscillation of \(h\) on \(A_i\) is at most \(b+8\). A vertex that touches a face of \(W_i\) touches only faces of \(W_i\cup A_i\). So given \(h\) modulo \(4\) on \(\bigcup_iA_i\), the heights in \(\bigcap_iW_i\) are independent of the other heights on \(\bigcup_iS_i\). It follows that \(\Epl[\mathsf D\mid\mathcal D]\) is an average of conditional means as in Proposition~\ref{prop:C2}, with \(b+8\) in place of \(b\). This proves the claim.

\emph{The mean given \(\mathcal E_\eta\).} Let \(Z=\Epl[\mathsf D\mid\mathcal E_\eta]\). As \(\mathcal E_\eta\) and \(\mathcal D\) are determined outside \(\Lambda_{2+\eta/2}\), we have \(Z=\Epl[\mathsf D_2\mid\mathcal E_\eta]\) and \(\Epl[\mathsf D\mid\mathcal D]=\Epl[\mathsf D_2\mid\mathcal D]\), and \(\mathsf D_2\) is a function of \(h\) modulo \(4\) on \(\Lambda_{2+\eta/2}\). Consider a good value, and couple the two conditional laws of \(h\) modulo \(4\) on \(\Lambda_{2+\eta/2}\) such that the two samples differ with probability at most \(\epsilon'\). By the inequality of Cauchy and Schwarz
\begin{equation*}
 \bigl|Z-\Epl[\mathsf D_2\mid\mathcal D]\bigr|\le2(\epsilon'K)^{1/2}=2\epsilon .
\end{equation*}
So \(|Z|\le3\epsilon\) for good values. Let \(q<\infty\). By Lemma~\ref{lem:C1}(b) with \(n=0\), \(\Epl|Z|^{2q}\le\Epl|\mathsf D_2|^{2q}\le C_{2q}\). So
\begin{equation}\label{eq:Zq}
 \Epl|Z|^q\le(3\epsilon)^q+(4\epsilon)^{1/2}C_{2q}^{1/2}\qquad\text{for }\delta<\delta_0(\epsilon).
\end{equation}

\emph{The heights outside.} Let \(Q\) and \(\cG\) be as in \inp H. In the present units \(Q\) is \(\Lambda_4\) with sides moved inwards by at most \(C\delta\). For small \(\delta\) this is less than \(\eta/2\), so all faces outside \(Q\) belong to \(\mathcal U\) or lie outside \(\Lambda_4\). The marks are functions of the heights and of independent variables \(\xi_e\), one for each edge of \(\ev\). Given the heights on \(\mathcal U\), the heights in \(\Lambda_{4-\eta}\) and all variables \(\xi_e\) are independent of the heights outside \(\Lambda_4\), by Section~\ref{ssec:gibbs}. The variables \(\mathcal E_\eta\) and \(\mathsf D\) are functions of the heights in \(\Lambda_4\) and of the \(\xi_e\), and \(\mathcal E_\eta\) contains the heights on \(\mathcal U\) modulo \(4\). So given \(\mathcal E_\eta\), \(\mathsf D\) is independent of the differences of heights outside \(\Lambda_{4-\eta}\). Hence \(\Epl[\mathsf D\mid\mathcal E_\eta,\cG]=Z\) and \(\Epl[\mathsf D\mid\cG]=\Epl[Z\mid\cG]\). By Jensen's inequality \(\Epl|\Epl[\mathsf D\mid\cG]|^q\le\Epl|Z|^q\). As \(\epsilon\) in \eqref{eq:Zq} is arbitrary, this tends to zero as \(\delta\to0\). This is \inp H. \qed

\section{The Gaussian limit in the plane}\label{app:oai}

Input \inp P is \cite[Propositions~7.3 and~7.5]{OAI225}. We checked, with AI assistance, these propositions and the parts of \cite{OAI225} on which they depend, for \(\sqrt3\le c<2\). In this appendix we record the points at which we use an argument that is not in the printed proof, or that we give in a more explicit form. The parameter \(\lambda\) of \cite{OAI225} is \(\lambda=\arccos(c^2/2-1)=\zeta\in(0,\frac\pi3]\).

\paragraph{The identity of the plane laws.} For \(\lambda\le\frac\pi2\) the state in \cite{OAI225} is constructed from the sectors with \(\frac N2-\lfloor N^\varepsilon\rfloor\) up arrows in a row of length \(N\), where \(\varepsilon>0\) is fixed and small as in the proof of \cite[Lemma~3.3]{OAI225}. The proof of \cite[Proposition~4.3, pp.~36--39]{OAI225} shows that the limit state minimizes the free energy per vertex among all translation-invariant laws. It then uses the characterization of the plane law as the only minimizer. This characterization is stated without proof in a remark in \cite[after (6), p.~8]{DKLM}. For \(1<c\le2\) it is proved in \cite[Corollary~1.3, p.~4]{Pei}, and the conclusion that the two laws are equal is \cite[Corollary~1.6, p.~5]{Pei}. This corollary assumes two properties of the state in \cite{OAI225}. The first is that the state exists as a limit. This is \cite[Proposition~3.6 and Lemma~4.2]{OAI225}, with Lemma~\ref{lem:nearbalanced} below for the nearly balanced sequence. The second is the minimality that we have just recalled. The law used in \cite{ADHLM} is the one of \cite[Sections~14--17]{DKLM}, and \cite[Proposition~7.3, p.~30]{Pei} compares the conventions for the heights. So all three plane laws are \(\Ppl\).

This has two consequences. By \cite[Theorem~2.2, p.~8]{DKLM} the plane law is invariant under the automorphisms of \(\Z^2\). So both choices of the time axis in \cite[Section~7]{OAI225} describe the same law. The plane law is also invariant under the reversal of all arrows. This gives the vanishing of the first moments in the proof of \cite[Proposition~7.5]{OAI225}.

\paragraph{The nearly balanced sequence.} The proof of \cite[Lemma~3.2, p.~22]{OAI225} treats the case of regular filling and the case \(\lambda>\frac\pi2\). The sequence of sectors that is used for \(\lambda\le\frac\pi2\) is covered by the argument for regular filling. We write this out in Lemma~\ref{lem:nearbalanced}. In the notation of \cite{OAI225}, let \(L\) be the length of a row, let \(y_1<\dots<y_n\) be the roots, \(\xi\) the counting function, \(\ell_j=1/\xi'(y_j)\) and \(\nu_L=\sum_j\ell_j\delta_{y_j}\). The kernel \(\mathsf K\) is even, smooth and nonnegative for \(\lambda\le\frac\pi2\), it decays exponentially together with its derivatives, and \(\int\mathsf K=h_0\) with \(h_0=1-\frac{2\lambda}\pi<1\). The function \(\mathsf R_0\) is the kernel of \(\mathsf K*(1+\mathsf K*)^{-1}\). The \(\chi_-,\chi_0,\chi_+\) are the partition of unity of \cite[Lemma~3.2]{OAI225}, and \(D^\bullet=\chi_\bullet(\nu_L-\dd u)\).

\begin{lemma}\label{lem:nearbalanced}
Let \(0<\lambda\le\frac\pi2\) and let \(n=\frac L2-\lfloor L^\varepsilon\rfloor\) with \(\varepsilon\) as above. Then there are \(C,L_0<\infty\) and \(a>0\), depending on \(\lambda\), such that for \(L\ge L_0\) the matrix \((\mathsf K\ell)_{ij}=\mathsf K(y_i-y_j)\ell_j\) satisfies
\begin{equation}\label{eq:Kinverse}
 \|(1+\mathsf K\ell)^{-1}\|_{\infty\to\infty}\le C,
\end{equation}
also after conjugation with \(\ee^{ay_i}\) or \(\ee^{-ay_i}\), and
\begin{equation}\label{eq:mixedbound}
 \bigl\|\bigl(1+\mathsf R_0*(D^0+D^+)\bigr)u\bigr\|_\infty\ge\tfrac1C\|u\|_\infty
\end{equation}
for all bounded continuous \(u\).
\end{lemma}

\begin{proof}
Let \([-Q,Q]\) be the interval of \cite[Lemma~3.1(2), p.~17]{OAI225}. Let \(m_L=Lr(Q)\). It is at least a positive power of \(L\). By this lemma \(\xi'=Lr_Q+O(1)\) on the interval between the two outer half levels of \(\xi\). The ends of this interval have distance \(O(1/m_L)\) from \(\pm Q\), and \(Lr_Q\ge am_L\) on it, because \(r\) decreases in \(|u|\). So the cell \(I_j=\{|\xi-\xi(y_j)|\le\frac12\}\) of every root has a length \(\Delta_j\le C/m_L\), including the first and the last one. The logarithmic derivative of \(\xi'\) is bounded. Hence \(|\ell_j-\Delta_j|\le C\Delta_j^2\). For every \(u\)
\begin{equation*}
 \Bigl|\sum_j\mathsf K(u-y_j)\ell_j-\int_{\bigcup I_j}\mathsf K(u-v)\dd v\Bigr|\le\frac C{m_L}\sum_j\Delta_j\sup_{v\in I_j}(\mathsf K+|\mathsf K'|)(u-v)\le\frac{C}{m_L},
\end{equation*}
by the exponential decay of \(\mathsf K\) and \(\mathsf K'\). So the row sums of \(\mathsf K\ell\) are at most \(h_0+C/m_L\), and \eqref{eq:Kinverse} follows for large \(L\) from the Neumann series. The conjugation changes a row sum by at most \(\sup_i\sum_j\mathsf K(y_i-y_j)\ell_j|\ee^{\pm a(y_i-y_j)}-1|\le Ca\).

Let \(\tilde\nu=\chi_-\dd u+(1-\chi_-)\nu_L\). The same estimate with the Lipschitz factor \(1-\chi_-\) gives \(\sup_u\int\mathsf K(u-v)\,\tilde\nu(\dd v)\le h_0+C/m_L\). By \cite[(3.16), p.~23]{OAI225}
\begin{equation*}
 (1+\mathsf K*)\bigl(1+\mathsf R_0*(D^0+D^+)\bigr)u=u+\mathsf K*(\tilde\nu u).
\end{equation*}
So \((1+h_0)\|(1+\mathsf R_0*(D^0+D^+))u\|_\infty\ge(1-h_0-C/m_L)\|u\|_\infty\).
\end{proof}

In the same way \cite[Lemma~3.4, p.~27]{OAI225} holds for this sequence. One places the two transitions of the partition of unity at a bounded distance inside \([-Q,Q]\), as for regular filling. The last root has distance \(O(1/m_L)\) from \(Q\), and the density \(\xi'\) of the roots is at least \(am_L\) in the whole interval. These are the two properties that the proof uses.

\paragraph{Three details in \cite[Section~7]{OAI225}.}
\emph{The exchange operator.} In the proof of \cite[Lemma~7.1, p.~71]{OAI225} let \(U\) be the operator that exchanges two neighbouring spins if they are different, and is zero if they are equal. It is self-adjoint with \(\|U\|\le1\), and \(U^2\) is the projection on the states with different spins. So it is a partial isometry, not an involution. The estimate that is used holds: if \(V\ge0\) commutes with \(U\), then \(|\langle\Omega,UV\Omega\rangle|=|\langle V^{1/2}\Omega,UV^{1/2}\Omega\rangle|\le\langle\Omega,V\Omega\rangle\).

\emph{The simplified hypothesis.} If \(g\) is supported on an interval of length \(AR\) with \(|g_l|\le A\) and \(|g_{l+1}-g_l|\le A/R\), then the hypotheses \cite[(7.2)]{OAI225} hold with \(A\) replaced by a larger constant that depends only on \(A\).

\emph{Reflected factors.} In the proof of \cite[Lemma~7.4, pp.~73--75]{OAI225} the norms of the vectors on the two sides of the selected factor are expectations of products of the factors \(A_i\) and of their reflections in a line. The hypothesis of the lemma bounds the moments of the \(A_i\). The moments of the reflected factors are the same, because the plane law is invariant under reflections up to the sign of the height, which does not change \(|A_i|\).

\paragraph{The constant is positive and finite.} The limit in \cite[Section~7]{OAI225} has the covariance \(-2\kappa\log|x-y|\), where \(\kappa=\nu(1)\) is the total mass of the measure \(\nu\) in \cite[(4.10), p.~39]{OAI225}. So \(\sigma^2=4\pi\kappa\) in \inp P. By \cite[Lemma~4.4]{OAI225}, \(\kappa<\infty\). Moreover \(\mu=\dd s\,\nu\) in the notation there. By \cite[(4.33), p.~45]{OAI225} the integral of \(|1-f(\ii)|^2\) with respect to \(\mu\) is the squared norm of the vector \(Z_0\Omega\), which is \(1\) because the spin \(Z_0\) has the values \(\pm1\). So \(\mu\ne0\), \(\nu\ne0\) and \(\kappa>0\). The value of \(\kappa\) is quoted in \cite[Section~8]{OAI225} from \cite[Theorems~4.3 and~4.4]{DKLM}. We do not use it.

\bigskip
\noindent\textbf{Use of AI.} Anthropic's Claude developed the proofs, checked the inputs described above, searched the literature and prepared the manuscript under the author's direction. Separate Claude runs checked some of the main arguments without access to the earlier work. Exact computations on small domains and numerical solutions of the Bethe equations tested some of the finite formulas. These checks are not a substitute for review by a human referee.

\end{document}